\documentclass[10pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,bm,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage{relsize,soul}
\usepackage{graphicx,booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\makeatletter
\@ifclassloaded{revtex4-2}{\@ifpackageloaded{aliasctr}{}{}}{}
\makeatother

\makeatletter
\@ifpackageloaded{theorem}{\@ifpackageloaded{cleveref}{\RequirePackage{etoolbox}
    \AtBeginDocument{\patchcmd{\@thm}{\refstepcounter}{\Hy@theorem@refstepcounter}{}{
        \ifpatchable{\@thm}{\Hy@theorem@refstepcounter}{}{\PackageError{paper-hyperlinks}{Could not defer theorem link targets}{Check the theorem, cleveref and hyperref package versions.}}}}}{}}{}
\makeatother

\makeatletter

\providecommand{\EE}{}\renewcommand{\EE}{\mathbb{E}}

\providecommand{\RR}{}\renewcommand{\RR}{\mathbb{R}}

\providecommand{\bra}{}\renewcommand{\bra}[1]{\langle#1\rvert}
\providecommand{\ket}{}\renewcommand{\ket}[1]{\lvert#1\rangle}

\newtoks\paper@measure@tokens
\newtoks\paper@native@tokens
\newtoks\paper@op@tokens
\newbox\paper@measurebox
\newbox\paper@nativebox
\newcount\paper@opaque@depth
\newif\ifpaper@scan@usefloor
\newif\ifpaper@scan@native

\def\paper@append#1#2{#1\expandafter{\the#1#2}}
\def\paper@both#1{\paper@append\paper@measure@tokens{#1}\paper@append\paper@native@tokens{#1}}

\def\paper@flatten@init#1{\paper@measure@tokens={}\paper@native@tokens={}\paper@op@tokens={}\paper@opaque@depth=0\relax
  \paper@scan@usefloorfalse\paper@scan@nativefalse
  \paper@scan#1\paper@end@scan}
\def\paper@scan{\futurelet\paper@next\paper@dispatch}
\def\paper@dispatch{\ifx\paper@next\paper@end@scan \let\paper@action\paper@finish
  \else\ifx\paper@next\bgroup \let\paper@action\paper@group
  \else\ifx\paper@next\@sptoken \let\paper@action\paper@space
  \else \let\paper@action\paper@token
  \fi\fi\fi\paper@action}
\def\paper@end@scan{\paper@end@scan}
\def\paper@finish\paper@end@scan{\ifpaper@scan@native
    \paper@measure@tokens=\paper@native@tokens
    \paper@scan@usefloorfalse
  \fi}
\def\paper@group#1{\paper@both{{#1}}\paper@scan}
\def\paper@define@space{\def\paper@space}
\expandafter\paper@define@space\space{\paper@both{ }\paper@scan}

\def\paper@token#1{\ifcsname paper@scan@\string#1\endcsname
    \csname paper@scan@\string#1\endcsname{#1}\else
    \paper@both{#1}\fi
  \paper@resume}
\def\paper@resume{\let\paper@action\paper@continuation
  \let\paper@continuation\paper@scan\paper@action}
\let\paper@continuation\paper@scan
\def\paper@handler#1#2{\expandafter\let\csname paper@scan@\string#1\endcsname#2}
\def\paper@open@opaque#1{\advance\paper@opaque@depth by 1 \paper@both{#1}}
\def\paper@close@opaque#1{\advance\paper@opaque@depth by -1 \paper@both{#1}}
\paper@handler\begin\paper@open@opaque
\paper@handler\end\paper@close@opaque
\paper@handler\left\paper@open@opaque
\paper@handler\right\paper@close@opaque

\def\paper@cell#1{\ifnum\paper@opaque@depth>0 \paper@both{#1}\else\paper@both{{}}\fi}
\paper@handler&\paper@cell
\def\paper@row#1{\ifnum\paper@opaque@depth>0 \paper@both{#1}\else
    \paper@both{{}}\let\paper@continuation\paper@row@options
  \fi}
\def\paper@row@options{\@ifstar{\paper@row@length}{\paper@row@length}}
\def\paper@row@length{\@ifnextchar[{\paper@row@skip}{\paper@scan}}
\def\paper@row@skip[#1]{\paper@scan}
\paper@handler\\\paper@row

\def\paper@bigop#1{\ifnum\paper@opaque@depth>0 \paper@both{#1}\else
    \paper@record@op{#1}\fi}
\def\paper@record@op#1{\paper@append\paper@native@tokens{#1}\paper@append\paper@measure@tokens{#1\nolimits}\paper@append\paper@op@tokens{#1\nolimits}\paper@scan@usefloortrue\let\paper@continuation\paper@limits@check}
\def\paper@limits@check{\@ifnextchar\limits{\paper@save@policy}{\@ifnextchar\nolimits{\paper@save@policy}{\@ifnextchar\displaylimits{\paper@save@policy}{\paper@scan}}}}
\def\paper@save@policy#1{\paper@append\paper@native@tokens{#1}\paper@scan}
\def\paper@register@ops#1{\ifx#1\paper@end@scan \let\paper@action\relax
  \else \paper@handler#1\paper@bigop \let\paper@action\paper@register@ops
  \fi\paper@action}
\paper@register@ops\sum\prod\coprod\bigcup\bigcap\bigsqcup\bigvee\bigwedge
  \bigodot\bigotimes\bigoplus\biguplus\int\oint\lim\limsup\liminf\sup\inf\max\min\paper@end@scan
\def\paper@named@op#1{\ifnum\paper@opaque@depth>0 \paper@both{#1}\else
    \let\paper@continuation\paper@named@check
  \fi}
\def\paper@named@check{\@ifstar{\paper@named@star}{\paper@both{\operatorname}\paper@scan}}
\def\paper@named@star#1{\paper@record@op{\operatorname*{#1}}\paper@resume}
\paper@handler\operatorname\paper@named@op
\def\paper@fraction#1{\ifnum\paper@opaque@depth=0 \paper@scan@nativetrue\fi\paper@both{#1}}
\paper@handler\over\paper@fraction
\paper@handler\atop\paper@fraction
\paper@handler\above\paper@fraction
\paper@handler\choose\paper@fraction
\paper@handler\brack\paper@fraction
\paper@handler\brace\paper@fraction

\def\paper@measure@setup{\let\label\@gobble
  \def\write##1##2{}\def\protected@write##1##2##3{}}
\def\paper@radius#1#2{\ifx#1\scriptstyle \dimen@ii=\fontdimen22\scriptfont2
  \else\ifx#1\scriptscriptstyle \dimen@ii=\fontdimen22\scriptscriptfont2
  \else \dimen@ii=\fontdimen22\textfont2
  \fi\fi
  \dimen@=\dimexpr\ht#2-\dimen@ii\relax
  \dimen@ii=\dimexpr\dp#2+\dimen@ii\relax
  \ifdim\dimen@ii>\dimen@ \dimen@=\dimen@ii\fi}
\def\paper@native@radius{\dimen@ii=\dimexpr\dimen@-\delimitershortfall/2\relax
  \divide\dimen@ by 500 \multiply\dimen@ by \delimiterfactor
  \divide\dimen@ by 2
  \ifdim\dimen@ii>\dimen@ \dimen@=\dimen@ii\fi}
\def\paper@measure@style#1#2#3{\ifnum#2=1000
    \setbox\paper@measurebox=\hbox{$\m@th#1\the\paper@native@tokens$}\paper@radius#1\paper@measurebox
    \paper@native@radius
  \else
    \setbox\paper@measurebox=\hbox{$\m@th#1\the\paper@measure@tokens$}\paper@radius#1\paper@measurebox
    \dimen@=\dimexpr\dimen@*#2/1000\relax
    \ifpaper@scan@usefloor
      \edef\paper@family@radius{\the\dimen@}\setbox\paper@nativebox=\hbox{$\m@th#1\the\paper@op@tokens$}\paper@radius#1\paper@nativebox \paper@native@radius
      \ifdim\paper@family@radius>\dimen@ \dimen@=\paper@family@radius\relax\fi
    \fi
  \fi
  \edef#3{\the\dimen@}}

\def\paper@open#1{\csname paper@open@#1\endcsname}
\def\paper@close#1{\csname paper@close@#1\endcsname}
\def\paper@open@abs{\lvert}
\def\paper@close@abs{\rvert}
\def\paper@open@norm{\lVert}
\def\paper@close@norm{\rVert}
\def\paper@open@ceil{\lceil}
\def\paper@close@ceil{\rceil}
\def\paper@open@floor{\lfloor}
\def\paper@close@floor{\rfloor}
\def\paper@open@set{\lbrace}
\def\paper@close@set{\rbrace}
\def\paper@open@paren{(}
\def\paper@close@paren{)}
\def\paper@open@square{[}
\def\paper@close@square{]}

\def\paper@pair@leftliteral#1#2#3{\mathopen{\hbox{\begingroup
\delimiterfactor=1000\relax
\delimitershortfall=0pt\relax
$\m@th#1\left\paper@open{#3}\vcenter{\hbox{\vrule height #2 depth #2 width 0pt}}\right.\kern-\nulldelimiterspace$\endgroup}}}
\def\paper@pair@rightliteral#1#2#3{\mathclose{\hbox{\begingroup
\delimiterfactor=1000\relax
\delimitershortfall=0pt\relax
$\m@th#1\kern-\nulldelimiterspace\left.\vcenter{\hbox{\vrule height #2 depth #2 width 0pt}}\right\paper@close{#3}$\endgroup}}}
\def\paper@pair@barliteral#1#2{\mathord{\hbox{\begingroup
\delimiterfactor=1000\relax
\delimitershortfall=0pt\relax
$\m@th#1\kern-\nulldelimiterspace\left.\vcenter{\hbox{\vrule height #2 depth #2 width 0pt}}\right\vert$\endgroup}}}
\def\paper@pair@leftstyles#1#2#3#4#5{\mathchoice
    {\paper@pair@leftliteral\displaystyle{#2}{#1}}{\paper@pair@leftliteral\textstyle{#3}{#1}}{\paper@pair@leftliteral\scriptstyle{#4}{#1}}{\paper@pair@leftliteral\scriptscriptstyle{#5}{#1}}}
\def\paper@pair@rightstyles#1#2#3#4#5{\mathchoice
    {\paper@pair@rightliteral\displaystyle{#2}{#1}}{\paper@pair@rightliteral\textstyle{#3}{#1}}{\paper@pair@rightliteral\scriptstyle{#4}{#1}}{\paper@pair@rightliteral\scriptscriptstyle{#5}{#1}}}
\def\paper@pair@barstyles#1#2#3#4{\mathchoice
    {\paper@pair@barliteral\displaystyle{#1}}{\paper@pair@barliteral\textstyle{#2}}{\paper@pair@barliteral\scriptstyle{#3}}{\paper@pair@barliteral\scriptscriptstyle{#4}}}
\def\paper@pair@manual#1#2#3{\mathopen{#2{\paper@open{#1}}}#3\mathclose{#2{\paper@close{#1}}}}
\def\paper@pair@emit#1#2#3#4#5#6{\paper@pair@leftstyles{#1}{#2}{#3}{#4}{#5}#6\paper@pair@rightstyles{#1}{#2}{#3}{#4}{#5}}
\def\paper@pair@prepare#1#2#3#4#5{\mathopen{\paper@measure@setup
  \paper@flatten@init{#4}\paper@measure@style\displaystyle{#3}\paper@style@display
  \paper@measure@style\textstyle{#3}\paper@style@text
  \paper@measure@style\scriptstyle{#3}\paper@style@script
  \paper@measure@style\scriptscriptstyle{#3}\paper@style@scriptscript
  \edef\paper@next{\noexpand#1\unexpanded{{#2}}{\paper@style@display}{\paper@style@text}{\paper@style@script}{\paper@style@scriptscript}\unexpanded{#5}}\expandafter}\paper@next
}
\def\paper@pair@auto#1#2#3#4{\paper@pair@prepare\paper@pair@emit{#1}{#2}{#3}{{#4}}}
\def\paper@pair@full#1#2{\paper@pair@prepare\paper@pair@emit{#1}{1000}{#2}{{#2}}}
\def\paper@pair@choose#1#2#3#4#5{\IfNoValueTF{#4}{\IfBooleanTF{#3}{\paper@pair@full{#1}{#5}}{\paper@pair@auto{#1}{#2}{#5}{#5}}}{\paper@pair@manual{#1}{#4}{#5}}}

\def\paper@set@inside{\mathchoice{\mkern1mu}{\mkern0.5mu}{\mkern0.5mu}{\mkern0.5mu}}
\def\paper@set@colon{\mathchoice{\mkern5mu\mathord{:}\mkern5mu}{\mathord{:}\mkern3mu}{\mathord{:}\mkern3mu}{\mathord{:}\mkern3mu}}
\def\paper@set@auto#1{\paper@pair@auto{set}{700}{#1}{\paper@set@inside#1\paper@set@inside}}
\def\paper@set@full#1{\paper@pair@prepare\paper@pair@emit{set}{1000}{#1}{{\paper@set@inside#1\paper@set@inside}}}
\def\paper@set@manual#1#2{\paper@pair@manual{set}{#1}{\paper@set@inside#2\paper@set@inside}}
\def\paper@setcond@auto#1#2{\paper@pair@prepare\paper@pair@emit{set}{700}{#1\mathord{}\mathrel{:}\mathord{}#2}{{\paper@set@inside#1\paper@set@colon#2\paper@set@inside}}}
\def\paper@setcond@full#1#2{\paper@pair@prepare\paper@pair@emit{set}{1000}{#1\mathord{}\mathrel{:}\mathord{}#2}{{\paper@set@inside#1\paper@set@colon#2\paper@set@inside}}}
\def\paper@setcond@manual#1#2#3{\paper@pair@manual{set}{#1}{\paper@set@inside#2\paper@set@colon#3\paper@set@inside}}

\def\paper@expect@barspace{\mathchoice{\mkern3mu}{\mkern1mu}{\mkern1mu}{\mkern1mu}}
\def\paper@expectcond@emit#1#2#3#4#5#6#7{\paper@pair@leftstyles{#1}{#2}{#3}{#4}{#5}#6\paper@expect@barspace\paper@pair@barstyles{#2}{#3}{#4}{#5}\paper@expect@barspace#7\paper@pair@rightstyles{#1}{#2}{#3}{#4}{#5}}
\def\paper@expectcond@auto#1#2{\paper@pair@prepare\paper@expectcond@emit{square}{700}{#1\mathord{}#2}{{#1}{#2}}}
\def\paper@expectcond@full#1#2{\paper@pair@prepare\paper@expectcond@emit{square}{1000}{#1\mathord{}#2}{{#1}{#2}}}
\def\paper@expectcond@manual#1#2#3{\mathopen{#1{\paper@open{square}}}#2\paper@expect@barspace\mathord{#1\vert}\paper@expect@barspace#3\mathclose{#1{\paper@close{square}}}}

\providecommand{\abs}{}
\RenewDocumentCommand{\abs}{s o m}{\paper@pair@choose{abs}{500}{#1}{#2}{#3}}
\providecommand{\norm}{}
\RenewDocumentCommand{\norm}{s o m}{\paper@pair@choose{norm}{500}{#1}{#2}{#3}}
\providecommand{\ceil}{}
\RenewDocumentCommand{\ceil}{s o m}{\paper@pair@choose{ceil}{700}{#1}{#2}{#3}}
\providecommand{\floor}{}
\RenewDocumentCommand{\floor}{s o m}{\paper@pair@choose{floor}{700}{#1}{#2}{#3}}
\providecommand{\paren}{}
\RenewDocumentCommand{\paren}{s o m}{\paper@pair@choose{paren}{500}{#1}{#2}{#3}}
\providecommand{\bracket}{}
\RenewDocumentCommand{\bracket}{s o m}{\paper@pair@choose{square}{700}{#1}{#2}{#3}}
\providecommand{\set}{}
\RenewDocumentCommand{\set}{s o m}{\IfNoValueTF{#2}{\IfBooleanTF{#1}{\paper@set@full{#3}}{\paper@set@auto{#3}}}{\paper@set@manual{#2}{#3}}}
\providecommand{\setcond}{}
\RenewDocumentCommand{\setcond}{s o m m}{\IfNoValueTF{#2}{\IfBooleanTF{#1}{\paper@setcond@full{#3}{#4}}{\paper@setcond@auto{#3}{#4}}}{\paper@setcond@manual{#2}{#3}{#4}}}

\providecommand{\tr}{}\renewcommand{\tr}{\operatorname{Tr}}
\def\paper@index#1{\if\relax\detokenize{#1}\relax\else_{#1}\fi}
\providecommand{\trace}{}
\RenewDocumentCommand{\trace}{s O{} o m}{\tr\paper@index{#2}\paper@pair@choose{square}{700}{#1}{#3}{#4}}
\providecommand{\prob}{}
\RenewDocumentCommand{\prob}{s o m}{\operatorname{Pr}\mkern1mu\paper@pair@choose{paren}{500}{#1}{#2}{#3}}
\providecommand{\expect}{}
\RenewDocumentCommand{\expect}{s O{} o m}{\mathbb{E}\paper@index{#2}\paper@pair@choose{square}{700}{#1}{#3}{#4}}
\providecommand{\expectcond}{}
\RenewDocumentCommand{\expectcond}{s O{} o m m}{\mathbb{E}\paper@index{#2}\IfNoValueTF{#3}
    {\IfBooleanTF{#1}{\paper@expectcond@full{#4}{#5}}{\paper@expectcond@auto{#4}{#5}}}
    {\paper@expectcond@manual{#3}{#4}{#5}}}
\providecommand{\BigO}{}
\RenewDocumentCommand{\BigO}{s o m}{\mathcal{O}\paper@pair@choose{paren}{500}{#1}{#2}{#3}}
\providecommand{\BigTO}{}
\RenewDocumentCommand{\BigTO}{s o m}{\widetilde{\mathcal{O}}\paper@pair@choose{paren}{500}{#1}{#2}{#3}}
\providecommand{\BigOmega}{}
\RenewDocumentCommand{\BigOmega}{s o m}{\Omega\paper@pair@choose{paren}{500}{#1}{#2}{#3}}
\providecommand{\BigTheta}{}
\RenewDocumentCommand{\BigTheta}{s o m}{\Theta\paper@pair@choose{paren}{500}{#1}{#2}{#3}}
\providecommand{\poly}{}\renewcommand{\poly}{\operatorname{poly}}
\providecommand{\polylog}{}\renewcommand{\polylog}{\operatorname{polylog}}

\providecommand{\ddx}{}
\RenewDocumentCommand{\ddx}{o m}{\IfNoValueTF{#1}{\frac{\mathrm{d}}{\mathrm{d}#2}}{\frac{\mathrm{d}^{#1}}{\mathrm{d}#2^{#1}}}}

\makeatother

\makeatletter
\@ifclassloaded{article}{\if@twocolumn
    \usepackage[a4paper,margin=20mm,bottom=30mm]{geometry}
  \else
    \usepackage[letterpaper,scale=0.70,vmarginratio=2:3]{geometry}
    \usepackage{caption}
    \captionsetup[figure]{font=small,skip=3pt}
    \captionsetup[table]{font=small,position=top,skip=5pt}

    \renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{.8ex \@plus .3ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}

    \clubpenalty=5000
    \widowpenalty=5000
    \displaywidowpenalty=5000

  \fi
  \usepackage{authblk}
  \usepackage{lmodern,microtype}
  \usepackage{amsthm}
  \newtheorem{theorem}{Theorem}
  \newtheorem*{generalreturns}{Theorem~\ref{thm:cuts}}
  \newtheorem{lemma}[theorem]{Lemma}
  \newtheorem{proposition}[theorem]{Proposition}
  \newtheorem{corollary}[theorem]{Corollary}
  \theoremstyle{definition}
  
  \theoremstyle{plain}
}{}
\makeatother

\allowdisplaybreaks[2]
\renewcommand{\tr}{\operatorname{tr}}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\dG}{\mathrm d\Gamma}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\Hs}{\mathrm{HS}}

\newcommand{\wt}{\widetilde O}

\definecolor{navy}{HTML}{1D3345}
\definecolor{steel}{HTML}{245987}
\definecolor{sea}{HTML}{147771}
\definecolor{ochre}{HTML}{A85222}

\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}{}{}
\makeatother
\title{Near-cubic quantum simulation of many-electron \\Coulomb dynamics}
\author[1,2]{Mingrui Jing\thanks{Contact: \href{mailto:mingruij0031@gmail.com}{\texttt{mingruij0031@gmail.com}}}}
\author[1,2]{Lei Zhang}
\author[1,2]{Hongshun Yao}
\author[1,2]{Zetong Li}
\author[1,2]{Xin Wang}
\affil[1]{{\small\,QudeLeap Research, Shanghai 200030, China}}
\affil[2]{{\small\,The Hong Kong University of Science and Technology (Guangzhou), Guangzhou 511453, China}}
\date{24 December 2026}
\hypersetup{
  pdftitle={Near-cubic quantum simulation of many-electron Coulomb dynamics},
  pdfauthor={Mingrui Jing, Lei Zhang, Hongshun Yao, Zetong Li, Xin Wang}
}

\ifdefined\hypersetup
\hypersetup{pdfcreator={},pdfproducer={}}
\else
\ifdefined{/Creator () /Producer ()}\fi
\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\maketitle

\begin{abstract}
How many gates suffice to simulate the Coulomb dynamics of $n$ electrons at high spatial resolution? Integrating rapidly oscillating interactions over time gives a gate bound polylogarithmic in the size of the plane-wave basis. For fixed nuclei and evolution time $T\ge1$, we retain this dependence and improve the bound from $\wt(Tn^5)$ to $\wt(Tn^3)$. At fixed momentum cutoff the bound is $\wt(Tn^2)$. The number and total charge of the nuclei may grow linearly with $n$.
Even when two collisions restore the initial momenta, a large intermediate kinetic energy gap suppresses their joint contribution. Our first-quantized circuit exploits this phase cancellation. We coherently combine the evolutions of small groups so that many interactions share one scan of the registers. The circuit needs no quantum random access memory. For fermionic inputs, we use antisymmetry to reduce the extra workspace to polylogarithmic size.
At high cutoff we prove a cubic lower bound when the original registers must hold the evolved state at intervals of $1/n^2$. We assume at most half filling and small fixed error for every fermionic input. The optimal cost of a single final state remains open.
Grouping also gives nearly linear gate counts for certain fully connected spin systems at fixed time. Under regularity and localization assumptions, the near-cubic bound extends to spatially antisymmetric states of neutral molecules. Given fresh trial states with at least a known constant weight in the discrete ground space, we estimate the ground-state energy to accuracy $\eps$ using $\wt(n^3/\eps)$ gates.
\end{abstract}

\section{Introduction}\label{sec:intro}

Real-time dynamics and energy estimation are closely related problems in quantum chemistry. When an electron is suddenly removed from a molecule, electron correlation alone can cause the resulting hole to migrate across the molecule, even with the nuclei held fixed~\cite{cederbaum1999ultrafast,kuleff2014ultrafast}. To follow this motion, one can evolve the remaining electrons and measure the charge density at a later time~\cite{babbush2023quantum}. Quantum phase estimation uses controlled versions of the same evolution to extract molecular energies from a trial state~\cite{cleve1998quantum,aspuruguzik2005simulated}.

The cost of both calculations depends on how the electrons are represented~\cite{abrams1997simulation}. In second quantization, the circuit acts on orbital occupations. Berry et al.~\cite{berry2019qubitization} used low-rank factorization and Lee et al.~\cite{lee2021even} used tensor hypercontraction to reduce the cost of encoding two-electron integrals. Both groups estimated the resources needed to simulate the iron--molybdenum cofactor of nitrogenase. In first quantization, each electron has its own register. Kassal et al.~\cite{kassal2008polynomial} used this approach to propagate electrons and nuclei on a spatial grid. Eklund et al.~\cite{eklund2026end} analyzed the full cost of computing reaction yields, including state preparation and measurement.

Here we study the cost of evolving $n$ electrons for time $T$ with the nuclei fixed. The circuit must work coherently on any supplied state in a basis of $M$ plane waves. Each momentum register needs only $O(\log M)$ qubits, but enlarging the basis allows more momentum transfers between each pair of electrons.

Using the interaction picture of Low and Wiebe~\cite{low2018hamiltonian}, Babbush et al.~\cite{babbush2019quantum} obtained a gate count sublinear in $M$. Su et al.~\cite{su2021fault} gave detailed fault-tolerant circuits. At fixed density, the cell volume $\ell^3$ scales as $n$ and the momentum cutoff $\Lambda$ as $(M/n)^{1/3}$. For each of the $\Theta(n^2)$ electron pairs, the sum of the absolute Coulomb weights grows linearly with $\Lambda$. A serial scan to locate a pair costs $\wt(n)$ gates, giving $\wt(Tn^3\Lambda)$ gates for $T\ge1$. The tilde hides polylogarithmic factors.

\Needspace{13\baselineskip}
Fang~\cite{fang2026quantum} reduced the dependence on $M$ to polylogarithmic factors by encoding the time integral of the interaction. For a transfer with a large kinetic energy gap, contributions at different times largely cancel. The leading term in the normalization bound for the integral scales as $n^2$ times the square root of the interval length~\cite[Eq.~(3)]{fang2026quantum}. Keeping this term of constant order takes $\wt(n^4)$ steps per unit time. Scanning costs $\wt(n)$ gates per step, for a total of $\wt(Tn^5)$~\cite[Eqs.~(5)--(6)]{fang2026quantum}.

\begin{center}
\emph{Can we achieve near-cubic scaling in the number of electrons\\
while retaining polylogarithmic dependence on the basis size?}
\end{center}

For $T\ge1$, we obtain a gate bound of $\wt(Tn^3)$ at high cutoff and $\wt(Tn^2)$ at fixed cutoff, without quantum random access memory (QRAM). We exploit phase cancellation across successive collisions and let many interactions share one scan of the registers (Fig.~\ref{fig:two-color-pair}).

\begin{figure}[htbp]
\centering
\scalebox{0.95}{\includegraphics{figs/code_two-color-pair.pdf}
}
\caption{\textbf{Two collisions of the same electron pair.}
\textbf{(a)}~A transfer $\nu$ raises the kinetic energy by $E$. The return at $t>u$ restores the initial momenta. Time ordering supplies one inverse gap for both collisions.
\textbf{(b)}~Sorting by color lets the circuit evolve disjoint groups in one scan. Black dots mark the pair in (a). Its collisions are retained or discarded together, which biases the second-order term.}
\label{fig:two-color-pair}
\end{figure}

A wave packet concentrated near a collision can spread rapidly under free evolution. This observation underlies both the randomized product formula of Fang and Yoon~\cite{fang2026tackling} and Fang's circuit for the time integral~\cite{fang2026quantum}. What happens when a second collision undoes the first, as in Fig.~\ref{fig:two-color-pair}(a)? The net energy change is zero, yet a large intermediate energy gap makes the phase oscillate rapidly as the time between collisions varies. Integrating over that time gives one inverse energy gap for the two collisions together. We exploit this cancellation by a change of frame related to the Schrieffer--Wolff transformation~\cite{bravyi2011schrieffer}. We select transitions by their energy differences, so both endpoints may have high kinetic energy.

At high cutoff, a direct implementation in this frame would still cost $\wt(Tn^4)$ gates because each call scans all the electron registers. Random batch methods for quantum dynamics~\cite{golse2021random} suggest a way to share these scans. We prepare a superposition of colorings of the electrons. In each coloring only electrons of the same color interact. In Fig.~\ref{fig:two-color-pair}(b), a single color match admits both collisions. Weighting each collision by the inverse probability of a match would count the same constraint twice. Following the idea of multiproduct formulas~\cite{low2019well}, we correct this bias by coherently combining evolutions with different numbers of colors. Packing the active groups together lets us share scans even when restoring the work qubits.

The change of frame can generate a three-body interaction from two collisions that share just one electron. We therefore develop the grouping algorithm for time-dependent many-body interactions. Theorem~\ref{thm:tree} specifies the required bounds on their weights, the data available locally and the cost of simulating small groups. The algorithm also gives nearly linear gate counts at fixed time for certain fully connected spin systems (Appendix~\ref{appendix:spin}).

\paragraph{Workspace from antisymmetry.}
First-quantized algorithms use antisymmetrization circuits to prepare fermionic states~\cite{abrams1997simulation,berry2018improved}. We use the antisymmetry of the input state to reduce the workspace during evolution. A reversible change of basis isolates the exchange sign of each idle pair on a single qubit. This gives us one clean work qubit per pair, even when the pair is entangled with the active group (Section~\ref{sec:space}).

Table~\ref{tab:prior} compares the gate and workspace costs. Grouping saves a factor of $n$ over direct scans up to logarithms, even at fixed cutoff where the original interaction picture suffices. For fermionic inputs, we attain this gate bound with only polylogarithmic extra space. Theorem~\ref{thm:main} also applies away from fixed density.

\begin{table}[htbp]
\centering\small
\caption{\textbf{First-quantized plane-wave simulation.} We assume fixed nuclei, fixed density, $T\ge1$ and no QRAM. The fixed and high cutoff columns give gate bounds for $\Lambda=\Theta(1)$ and $\Lambda\ge n$, respectively. We exclude state preparation and readout. Work qubits exclude the input. The first two rows use serial schedules. We use $O$, $\Omega$ and $\Theta$ for upper, lower and tight asymptotic bounds, respectively. A tilde suppresses factors polylogarithmic in $n$, $M$, $1+T$ and $1/\eps$ for error $\eps$. Thus $\wt(1)$ allows polylogarithmic workspace.}
\label{tab:prior}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
\textbf{Algorithm} & \textbf{Fixed cutoff} & \textbf{High cutoff} & \textbf{Work qubits}\\
\midrule
Interaction picture~\cite{babbush2019quantum,su2021fault} & $\wt(Tn^3)$ & $\wt(Tn^3\Lambda)$ & $\wt(1)$\\
Integrated interactions~\cite{fang2026quantum} & $\wt(Tn^5)$ & $\wt(Tn^5)$ & $\wt(1)$\\
\midrule
\textbf{This work} (direct scans) & $\wt(Tn^3)$ & $\wt(Tn^4)$ & $\wt(1)$\\
\textbf{This work} (coherent grouping) & $\wt(Tn^2)$ & $\wt(Tn^3)$ & $\wt(n)$\\
\textbf{This work} (fermionic inputs) & $\wt(Tn^2)$ & $\wt(Tn^3)$ & $\wt(1)$\\
\bottomrule
\end{tabular*}
\end{table}
\subsection{Problem setup}\label{sec:use}

We use atomic units and a periodic cube of side $\ell\ge1$. For an integer $m\ge1$, each electron record holds a momentum $p_i\in[-m,m]^3\cap\mathbb Z^3$ and one of $g$ spin labels, with $g$ fixed. Thus $M=(2m+1)^3$, $\Lambda=m/\ell$ and there are $gM$ spin orbitals.

For $\nu\in\mathbb Z^3$, $S_i(\nu)$ shifts $p_i$ to $p_i+\nu$ and gives zero outside the retained momentum cube. Write $|\nu|$ for the Euclidean norm and $\|\nu\|_\infty$ for the largest absolute component. Fixed nucleus $a$ has charge $Z_a>0$ and fractional position $y_a$. The kinetic energy $A$ and Coulomb interaction $V$ give the finite Hamiltonian
\begin{align}
 H&=A+V,\qquad A=\frac{2\pi^2}{\ell^2}\sum_i |p_i|^2,\nonumber\\*
 V&=\sum_{0<\|\nu\|_\infty\le 2m}\frac{1}{\pi\ell|\nu|^2}
 \left[\sum_{i<j}S_i(\nu)S_j(-\nu)
 -\sum_{i,a} Z_a e^{-2\pi\ii\nu\cdot y_a}S_i(\nu)\right].\label{eq:H}
\end{align}
We omit the zero Fourier mode. Two retained momenta differ by at most $2m$ in each coordinate. The first term in $V$ transfers momentum between electrons and the second couples electrons to the nuclei. We allow $O(n)$ sources of total charge $Z=\sum_a Z_a=O(n)$, including coincident sources. A known finite nuclear repulsion energy can be added separately.

\paragraph{One final state.}
A valid labelled input $\psi$ is any unit vector in the span of the allowed configurations. Fermionic inputs change sign under exchange of any two complete records. We also consider antisymmetry only within specified disjoint pairs.

In phase estimation, the idle and evolving branches must retain the correct relative phase. For time $T\ge0$ and error $0<\eps<1/2$, we require a circuit $\mathcal C$ with work qubits initialized in $\ket0$ such that
\begin{equation}
 \sup_{\psi}\|\mathcal C\ket{0,\psi}-\ket0 e^{-\ii TH}\psi\|\le\eps
 \label{eq:task}
\end{equation}
in vector norm on the specified sector. Both maps act as the identity on any reference system.

We count one- and two-qubit logical gates with unrestricted connectivity, including controls, inverses and access to classical constants. We exclude preparation and readout, assume no QRAM and count only work qubits beyond the input. We write $\polylog x$ for a polynomial in $\log x$ whose degree may vary between bounds. Each scalar parameter must be supplied or computable to the required precision at polylogarithmic cost. For a \emph{uniform} circuit, a classical algorithm generates the gates in polylogarithmic time per gate and polylogarithmic space beyond the source list (Appendix~\ref{appendix:overview}).

A \emph{direct scan} traverses the records for one call. The \emph{full-table circuit} stores data for many groups to share a scan. For fermionic inputs, we can instead process one outer group at a time using clean qubits extracted from idle pairs.

Dividing a generator by a positive constant and stretching time by the same factor preserves the evolution. We call the length of the rescaled interval the \emph{normalized duration}.

\Needspace{16\baselineskip}
\subsection{Main results}\label{sec:overview}

\pdfbookmark[3]{Evolution to one final time}{final-time}
\begin{theorem}[Final-time simulation]\label{thm:main}
For $H$ in \eqref{eq:H}, $T\ge0$ and $0<\eps<1/2$, we construct uniform circuits for $e^{-\ii TH}$ satisfying \eqref{eq:task}. On arbitrary valid labelled inputs the gate count is
\[
 \begin{cases}
 O\!\left([n+Tn^2\min\{n,\Lambda\}]\,\polylog\dfrac{nM(1+T)}{\eps}\right)
   & \text{for the full-table circuit},\\[8pt]
 O\!\left([n^2+Tn^3\min\{n,\Lambda\}]\,\polylog\dfrac{nM(1+T)}{\eps}\right)
   & \text{for direct scans}.
 \end{cases}
\]
The respective workspace bounds are $O\bigl(n\polylog(nM(1+T)/\eps)\bigr)$ and $O\bigl(\polylog(nM(1+T)/\eps)\bigr)$ qubits. For fermionic inputs we attain the first gate bound with the smaller workspace. Antisymmetry within $\Omega(n)$ specified disjoint pairs suffices.
\end{theorem}

The cutoff determines which frame we use. For $\Lambda\le n$ the original interaction picture suffices. For $\Lambda>n$ a change of frame limits the normalized duration to $\wt(1+Tn^2)$ even as the cutoff grows. In either case, coherent grouping reduces the gate cost per unit of normalized time to $\wt(n)$. Combining the two bounds gives
\begin{equation}\label{eq:gate-factors}
 \underbrace{\wt(1+Tn\min\{n,\Lambda\})}_{\text{setup and normalized duration}}
 \ \times\ \underbrace{\wt(n)}_{\text{gates per unit}}
 =\wt(n+Tn^2\min\{n,\Lambda\}).
\end{equation}
At fixed cutoff the saving comes entirely from grouping. With enough unused binary codes we can also extract clean qubits without antisymmetry (Appendix~\ref{sec:radix}). Appendix~\ref{appendix:overview} outlines the proof of Theorem~\ref{thm:main}. Appendix~\ref{sec:main-proof} gives the full proof and the parallel depth of the full-table circuit.

Consider now a short evolution of duration $1/n^2$ at high cutoff. The normalized duration is $\wt(1)$, yet a direct implementation scans the records for each of $\wt(n)$ calls. Sharing scans reduces the gate bound from $\wt(n^2)$ to $\wt(n)$.

\Needspace{13\baselineskip}
\pdfbookmark[3]{Prescribed returns}{prescribed-returns}
\paragraph{Intermediate outputs.}
Can a single circuit use fewer gates on average by sharing work across successive intervals of length $1/n^2$? After each interval, the original registers must hold the evolved state in a fixed choice of physical or interaction picture. A single unitary circuit must meet this requirement without intermediate measurements or fresh inputs. We measure error in trace distance on the original registers, which may remain entangled with the work qubits.

\begin{theorem}[Prescribed returns at high cutoff]\label{thm:cuts}
Suppose $\Lambda\ge n$, $n$ is sufficiently large, $n\le gM/2$ and $Tn^2$ is a positive integer. A single circuit must return the evolved state at intervals of $1/n^2$ up to time $T$, within trace distance $\eps$ for every pure fermionic input. For sufficiently small fixed $\eps>0$, $\Omega(Tn^3)$ gates are necessary and $O\bigl(Tn^3\polylog(nM(1+T))\bigr)$ gates suffice.
\end{theorem}

The joint reduced state of untouched records cannot change during an interval. Appendix~\ref{sec:lower} uses this observation to prove the lower bound and gives the general result for other spacings. The optimal cost of a single final state remains open.

The two molecular applications in Section~\ref{sec:whole} need only final states. A spreading wave packet may require a large cell, while a nuclear cusp produces an algebraically decaying Fourier tail~\cite{dupuy2019discretization}. The wave function and the energy can converge at different rates~\cite{berry2026basis}. In both cases, the estimates of Fang and Zhang~\cite[Corollaries~17 and~19]{fang2026spatial} allow a basis size polynomial in $1/\eps$. Such refinement costs only logarithmic factors in Theorem~\ref{thm:main}. We now explain the two factors in~\eqref{eq:gate-factors}.
\Needspace{15\baselineskip}
\section{Key ideas behind the simulation algorithm}\label{sec:algorithm}

The two factors in \eqref{eq:gate-factors} reflect different properties of the Hamiltonian. We use kinetic energy differences to control the normalized duration of the evolution. To reduce the gate count per unit of normalized time, we exploit how the interaction strength is distributed among sets of electrons. We then show how fermionic antisymmetry reduces the number of extra qubits.

\subsection{Sharing energy denominators across collisions}\label{sec:physics}

In Fig.~\ref{fig:two-color-pair}(a) the kinetic energy, measured from its initial value, follows $0\to E\to0$. Take $E\ge1$ and choose $h$ so that $Eh=2\pi$. The phase factor of each transition integrates to zero over $[0,h]$. Multiplying the two integrals would therefore miss the return altogether. In the Dyson series the first collision must precede the second, giving
\[
 \int_0^h\!\dd t\int_0^t\!\dd u\,e^{-\ii E(t-u)}
 =\frac{1}{\ii E}\int_0^h(1-e^{-\ii Et})\,\dd t=\frac{h}{\ii E}.
\]
The two collisions share a single energy denominator. To see how this affects the gate count, recall that a block encoding is a unitary whose matrix element between zero signal states is the operator divided by its normalization. The normalizations multiply when we compose two blocks. We can therefore afford a factor of $\wt(\sqrt E)$ per collision if the ordered integral supplies $1/E$.

\paragraph{Counting transfers in an energy window.}
For a specified pair, retain only transfers with kinetic energy change at most $E$ in magnitude, where $E\ge1$. In a shell $R\le\|\nu\|_\infty<2R$ there are $O(R^3)$ candidates of weight at most $1/(\pi\ell R^2)$ by \eqref{eq:H}. If we prepare all candidates before testing the energy, the normalization still counts the full shell. We use the energy constraint to generate a shorter list.

For fixed input momenta, the squared length of the output relative momentum lies in an interval of width $O(\ell^2 E)$ in lattice units. Suppose the output radius is at least $R$. Choose the largest output component in magnitude and fix its sign. There are $O(R^2)$ choices of the two transverse transfers. Along the chosen axis the squared length changes by $\Omega(R)$ per lattice step, leaving $O(1+\ell^2 E/R)$ candidates. Subdividing smaller output radii into dyadic shells gives the same overall bound of $\wt(R^2+\ell^2 E R)$ candidates (Appendix~\ref{sec:window}).

At each endpoint we use the shorter of the two lists. Both preparations erase the enumeration address and leave matching labels for the same transfer, each supplying a square root of its weight. Their overlap realizes the block. Up to constants and logarithms the normalization is bounded by
\[
 \frac{\min\{R^3,R^2+\ell^2 E R\}}{\ell R^2}
 =\min\left\{\frac R\ell,\frac1\ell+\frac{\ell E}{R}\right\}
 \le 2\sqrt E .
\]
The full list suffices below $R=\ell\sqrt E$ and the restricted list above it. Summing over shells costs only a logarithm. The factor $1/E$ in the ordered integral offsets the product $\wt(E)$ of the two normalizations.

\paragraph{The same return in a rotated frame.}
On a longer path the energy denominators depend on the intermediate configurations. To account for them without evaluating an ordered integral for each path, we rotate the Hamiltonian as we turn on $V$. Let $A_i$ and $A_j$ be the kinetic energies of configurations $i$ and $j$. Choose a scale $D\ge1$. For $|A_j-A_i|>D^2$, take $(K_1)_{ji}=V_{ji}/(A_j-A_i)$ as the first term of the rotation generator. Set it to zero for $|A_j-A_i|\le D^2$. The signed gap makes $K_1$ anti-Hermitian. On the large-gap entries $[A,K_1]_{ji}=V_{ji}$, so $V+[K_1,A]$ vanishes there.

\Needspace{8\baselineskip}
Consider the return $i\to j\to i$ with $A_j-A_i=E>D^2$. As the coupling $z$ in $A+zV$ increases, this path contributes through $z[K_1,V]_{ii}$ to the derivative of the rotated Hamiltonian. Integration from $z=0$ to $1$ gives the second-order term
\[
 \frac{(K_1)_{ij}V_{ji}-V_{ij}(K_1)_{ji}}{2}
 =-\frac{|V_{ij}|^2}{E}.
\]
Evolution for time $h$ gives $\ii h|V_{ij}|^2/E$, in agreement with the ordered integral at $Eh=2\pi$ after including $(-\ii)^2|V_{ij}|^2$. The choice of $h$ only simplified the example. The rotation works for any duration. At each order we divide the large-gap entries by their signed gaps and retain the small-gap entries, as in \eqref{eq:chain} and \eqref{eq:tel}.

\paragraph{Longer paths.}
Consider three collisions that restore the initial kinetic energy. Let the absolute gaps from that energy after the first and second collisions lie in $(r_1,2r_1]$ and $(r_2,2r_2]$, where $r_i=D^2u_i$ and $u_i\ge1$. The first and last collisions cost at most $\wt(D\sqrt{u_1})$ and $\wt(D\sqrt{u_2})$ in normalization. The middle collision connects the two intermediate energies. Their difference is at most $2(r_1+r_2)$ even if they lie on opposite sides of the initial energy. Since $\max(u_1,u_2)\le u_1u_2$, its window costs at most $\wt(D\sqrt{u_1u_2})$. Including both inverse gaps gives, up to constants and logarithms,
\[
 \frac{D\sqrt{u_1}\,\cdot D\sqrt{u_1u_2}\,\cdot D\sqrt{u_2}}{r_1r_2}=\frac1D .
\]
Each denominator supplies one square root to each adjacent collision. Lemma~\ref{lem:path} extends this estimate to all retained orders, including paths with a small nonzero final gap.

\paragraph{Choosing the energy scale.}
Split each nuclear charge into parts of weight at most one. Counting each part as a source gives $N=\Theta(n)$ electron and source records in $s=2N$ slots including padding. The \emph{support} of a term consists of the records it involves, including any source it uses. Interactions on disjoint supports commute. In a nonzero nested commutator each new collision can therefore add at most one record, so a term on $v$ records requires at least $v-1$ collisions.

Let $J$ be the precision parameter of Appendix~\ref{appendix:overview}, logarithmic in $n$, $M$, $1+T$ and $1/\eps$. After we divide the retained interaction by $D^2$, Lemma~\ref{lem:path} bounds its order-$k$ normalization on a fixed support by $(D_0/D)^k$, with $D_0=\poly(J)$. This includes all choices of collisions on that support. The rotation generator satisfies the same bound. Taking $D$ to be a sufficiently large constant times $ND_0$ gives, for a fixed $0<\xi\le1/256$,
\[
 \sum_{k\ge v-1}(D_0/D)^k\le s^{1-v}\xi^{v-2},
 \qquad
 \sum_{v\ge2}s^v\,s^{1-v}\xi^{v-2}\le\frac{s}{1-\xi}.
\]
The second estimate sums over at most $s^v$ supports of each size. We will need the first estimate as well. It tells us how much we can amplify a term when we keep only interactions within smaller groups.

For $\Lambda>n$ we rotate into this frame, simulate the retained interaction in the interaction picture of $A$, restore the kinetic phase and rotate back. The two rotations take one normalized time unit each and the central evolution takes $TD^2=\wt(Tn^2)$ units. For $\Lambda\le n$ the original interaction has weight $O(\Lambda)$ per pair. Dividing by $N\Lambda$ times a suitable polynomial in $J$ gives the same support bound with duration $\wt(Tn\Lambda)$. Including setup gives the first factor in \eqref{eq:gate-factors} (Appendix~\ref{sec:leaf}, Eq.~\eqref{eq:tau}).

A linear total normalization still leaves $\wt(N)$ calls per normalized unit. Scanning the array at every call raises the cost per unit to $\wt(N^2)$ gates. How can we save the extra factor of $N$?

\Needspace{11\baselineskip}
\subsection{Coherent grouping of many-body interactions}\label{sec:color}

\paragraph{Simulating small groups of records.}
Suppose the interactions were confined to disjoint groups of $u$ records. Direct scans would cost $\wt(u^2)$ gates per group per normalized unit, or $\wt(Nu)$ in all. For $u=\poly(J)$ this is nearly linear in $N$. How can we use small groups when every electron interacts with every other electron?

The grouping algorithm applies to time-dependent generators even in the absence of kinetic and Coulomb terms. Let the expansion order $Q=\Theta(J)$ be a power of four. Each term acts on $2\le v\le Q+1$ records. On each support the terms must sum to a Hermitian operator with block normalization at most $s^{1-v}\xi^{v-2}$ for $0<\xi\le1/256$, as in \eqref{eq:dense}. All local data and constants travel with the records. For groups of $\poly(J)$ records we require a uniform circuit for controlled evolution in either direction, including the rescalings below, with joint error $2^{-\Omega(Q)}$ on the state and clean registers using $\poly(J)$ gates and work qubits.

The spin Hamiltonian $(2N)^{-1}\sum_{i<j}X_i Z_j$ illustrates the scope of the algorithm. Terms sharing a spin need not commute, yet each pair has weight $1/s$ and a small group can enumerate its pairs. Efficiently computable real coefficients of magnitude at most one are also allowed (Appendix~\ref{appendix:spin}).

\paragraph{Why averaging the interactions is insufficient.}
Assign each record one of $b$ colors independently and uniformly. Keep the coloring fixed for a short step and retain only interactions whose records all have the same color. Different colors now evolve independently. A term on $v$ records survives with probability $b^{1-v}$. Multiplying it by $b^{v-1}$ restores its mean and gives precisely the normalization bound for an array of width $s/b$,
\[
 b^{v-1}s^{1-v}\xi^{v-2}=(s/b)^{1-v}\xi^{v-2}.
\]
We can thus repeat the construction inside a group. The difficulty is that the propagator contains ordered products of interactions whose color constraints may be correlated.

Consider a collision of records 1 and 4 followed by one of 4 and 2. The two color matches are independent, so the mean multiplier is $b^2/b^2=1$. For two collisions of 1 and 4, as in Fig.~\ref{fig:two-color-pair}(b), it is $b^2/b=b$. Even three distinct pairs can give the same bias. After $(1,4)$ and $(4,2)$, a collision of $(2,1)$ closes a triangle and requires no further match. Its inclusion brings the multiplier to $b^3/b^2=b$.

In a connected graph of $k$ pair interactions on $v$ records, a spanning tree imposes $v-1$ independent matches. Each remaining edge closes a cycle and contributes a factor of $b$, giving $b^{k-v+1}$ in all. For many-body interactions each support imposes a set of pairwise matches, so the mean multiplier is still a polynomial in $b$. Averaging leaves the operator order intact.

\paragraph{Extrapolation in the number of colors.}
Let $A_b$ be the mean propagator over a normalized step of length $h$. With one color we recover the desired evolution $U$. The combination $(3A_2-A_4)/2$ preserves constants and sends $b$ to $(3\cdot2-4)/2=1$, correcting both the repeated edge and the triangle. Three occurrences of the same edge give $b^2$, which it sends to $-2$. How many powers of $b$ must we correct?

Expanding around the uncolored evolution subtracts one from each random multiplier. For the two-collision paths above, the mean products of these centered multipliers are $0$ for distinct pairs and $b-1$ for the repeated pair. If one interaction shares at most one record with the others, averaging over its remaining colors gives zero. In a surviving product of $k$ pair interactions each record must occur at least twice, so the number $v$ of distinct records satisfies $v\le k$. For each pattern the $s^{-k}$ from the pair weights offsets the sum over at most $s^v$ assignments, since $s^{v-k}\le1$.

\Needspace{4\baselineskip}
For larger supports the powers of $\xi$ help control the number of patterns. Draw an edge from each interaction to every record it acts on. The number of independent cycles in this graph bounds the polynomial degree. Each surviving component contains at least two interactions. At orders below $Q$, counting one cycle per component therefore contributes at most $Q/2$ to the degree.

We discard patterns with more than a constant times $Q$ additional independent cycles in total. The remaining polynomials have degree $O(Q)$, so $O(Q)$ color counts suffice to evaluate them exactly at one color. Lemma~\ref{lem:color} bounds the discarded terms and the unexpanded remainder at order $Q$ separately, giving a block error at most $4\cdot16^{-Q}$ for a sufficiently short step.

Why not divide the array into small groups in a single step? If $b_*$ is the largest color count, the estimate in Lemma~\ref{lem:color} allows a normalized step $h$ of order $\sqrt{Q/b_*}$. Taking $b_*$ nearly linear in $N$ would force us to use many more steps to obtain this guarantee. We instead partition recursively, using $b_*=\Theta(Q^4)$ and a common step of order $Q^{-3/2}$ at every level. All descendants simulate the same time interval.

\Needspace{9\baselineskip}
\paragraph{Coherent recovery of the evolution.}
Random batches can approximate a one-particle marginal~\cite{golse2021random}, and random compilation can approximate an average channel~\cite{campbell2019random}. Extrapolating measurements from separate runs gives observable estimates~\cite{watson2024randomly,watson2025exponentially}. For the joint state in \eqref{eq:task} we need the linear combination of propagators at the amplitude level, as in multiproduct formulas~\cite{low2019well}.

Let $d_j$ be the weights for extrapolation from color counts $b_j$ to one. A unitary $W$ encodes the scaled sum $aX$ in its zero signal block, where
\[
 X=\sum_j d_j A_{b_j},\qquad \frac12\le a\le\frac{1}{\sum_j|d_j|}.
\]
Prepare $j$ in superposition with probability $a|d_j|$ and apply the sign of $d_j$ as a phase. Coherently choose a coloring, sort by color, evolve the disjoint groups and undo the sort and preparation. Two identity branches of opposite sign cancel any unused probability. This implements the average without measurement. Appendix~\ref{appendix:couple} bounds the error from using a finite seed.

For $(3A_2-A_4)/2$ the absolute weights sum to two, forcing $a=1/2$. One step of oblivious amplitude amplification~\cite{berry2015simulating} uses $W,W^\dagger,W$ in succession~\cite[Eq.~(53)]{fang2026quantum}. If every call scans the full array, a tree of depth $d$ incurs a factor of $3^d$. We can avoid this cost if only a small fraction of groups participate in the inverse call and about half participate in each forward call.

We first make $a$ close to one. Choose the first color count $b_0$ well below the others and let $b_j$ grow quadratically in $j$ for $j\ge1$. Then $d_0$ is close to one and each later weight contains the small factor $(1-b_0)/(b_j-b_0)$. Lemma~\ref{lem:color} bounds the remaining product and gives $\sum_j|d_j|\le1+1/(4Q)$ for the nodes used here. We can therefore take $a=Q/(Q+1)$.

\begin{figure}[htbp]
\centering
\includegraphics{figs/code_recovery.pdf}
\caption{\textbf{Coherent recovery of a single group.} Each control selects the active label $c$. The two reflections act on the label and signal registers. The zero bras denote the matrix element in \eqref{eq:cubic}. Neither register is measured.}
\label{fig:recovery}
\end{figure}

\Needspace{5\baselineskip}
Figure~\ref{fig:recovery} shows how we use this freedom. The input embedding $I_{\rm in}$ and the output embedding $B$ each assign probability $1/(2a)$ to the active label $c$, on which the controlled call applies $W$. The idle labels are orthogonal, so only the active parts contribute to the overlap after the first call. This gives $aX/(2a)=X/2$ for every allowed $a$.

The first reflection flips the sign on the output subspace. The circuit then applies the inverse call, reflects about the input subspace and calls $W$ once more. Undoing the output preparation gives the block $P(X)=X(3I-X^\dagger X)/2$.

Suppose first that $X$ is unitary. Then $P(X)=X$, so the state before the final undo is $BX\ket\psi$. Both forward calls are active with probability $1/(2a)$ since the calls preserve the label. The first reflection subtracts $BX\ket\psi$ from the state after the first call. On the active label these two vectors have squared norms $1/(2a)$ and inner product $1/2$. The squared norm left for the inverse call is $1/a-1=1/Q$. The three active fractions in \eqref{eq:fractions} sum to
\[
 \frac{Q+1}{2Q}+\frac1Q+\frac{Q+1}{2Q}=1+\frac2Q .
\]
Lemma~\ref{prop:three} bounds both the change in activation probabilities and the joint state error when $X$ only approximates a unitary.

\Needspace{9\baselineskip}
\paragraph{Gate complexity of recursive grouping.}
A controlled gate still counts even if its control is rarely active. To save gates, we reversibly pack the active groups into an array of fixed capacity, run a circuit sized for that array and undo the permutation. We compute the required width coherently and bypass the call on branches that exceed capacity.

Two kinds of overflow can occur. A color may receive too many records at a split, or too many groups may be active during recovery. Padding the groups controls the first event (Appendix~\ref{sec:tree}). For the second, let $S$ be the width of the current array. We reserve the full width in each call for the first three levels. Thereafter each group still to be split has width at most $S/Q^3$. By bounding the exponential moment of the active width, Lemma~\ref{lem:capacity} shows that adding $S/Q$ slots per call to the ideal active width makes the overflow error exponentially small in $Q$, even for entangled groups. For a fixed round of the uncapped circuit, Lemma~\ref{lem:overflow} in Appendix~\ref{appendix:finite} gives the exact worst-case overflow probability.

Write $S_j$ for the capacity of call $j$ and $G_d(S)$ for the gate count with $d$ levels remaining. Sorting and routing cost $\poly(J)$ gates per slot. Including the three margins and rounding to whole slots, we obtain below the first three levels
\[
 G_d(S)\le S\poly(J)+\sum_{j=1}^3G_{d-1}(S_j),
 \qquad \sum_{j=1}^3 S_j\le(1+6/Q)S .
\]
The first three levels cost at most a factor of $27$ in total width. Since $d=O(J)$ and $Q=\Theta(J)$, the subsequent factor $(1+6/Q)^d$ stays bounded. Thus every level has total width $O(N)$. The leaves have $\poly(J)$ slots each and can be simulated directly. Summing over levels gives $O(N\poly(J))$ gates per step. The three calls still run in sequence, so the width estimate does not give the same saving in depth.

The common step size requires $O((1+\tau)Q^{3/2})$ steps for normalized duration $\tau$. For $\log(2N+\tau)=O(J)$, Theorem~\ref{thm:tree} bounds the accumulated error by $2^{-\Omega(Q)}$ with $O(N(1+\tau)\poly(J))$ gates and $O(N\poly(J))$ work qubits. Appendix~\ref{sec:leaf} verifies the hypotheses for the Coulomb generators. Taking $N=\Theta(n)$ gives the second factor in \eqref{eq:gate-factors}.

\Needspace{10\baselineskip}
\subsection{Workspace reduction via fermionic antisymmetry}\label{sec:space}

The full table in Section~\ref{sec:color} holds many groups at once. If we process the outer colors in sequence, the table need only hold the active group. For fermionic inputs, we can extract one clean qubit from each idle pair of electron registers. To see why, consider two distinct momentum and spin records $x,y$. Within the span of the two orderings the antisymmetric subspace is one-dimensional, with basis vector
\[
 \frac{\ket{x,y}-\ket{y,x}}{\sqrt2}.
\]
Even when the unordered pair is entangled with the rest of the system, antisymmetry fixes the relative sign of the two orderings. If we can make exchange act as a bit flip on a single wire, that wire must factor out in the state $\ket{-}$.

Figure~\ref{fig:borrow} gives such a change of basis. Replace $y$ by $d=x\oplus y$. Equal records have zero amplitude, so $d\ne0$ even if the momenta coincide. Exchange now leaves $d$ invariant and acts on $x$ by XOR with $d$. Choose a set bit $j$ of $d$ and add $x_j$ into each other $x_i$ with $d_i=1$. Exchange flips only $x_j$. Move this bit to a fixed wire, uncompute the pivot using $d$ and apply a Hadamard followed by a bit flip to obtain $\ket0$. We complete the circuit reversibly on $d=0$.

\begin{figure}[htbp]
\centering
\includegraphics{figs/code_borrow.pdf}
\caption{\textbf{Extracting a clean qubit from an antisymmetric pair.} The circuit is shown on the branch $d=11$ for two-bit records. The first two gates compute $d$. With pivot $j=1$, the third makes the second wire invariant under exchange. In the full circuit $d$ controls the pivot and additions coherently.}
\label{fig:borrow}
\end{figure}

A pair active in one color may be idle in the next. Can we still extract a clean qubit from it? An interaction involving just one member of the pair need not commute with their exchange. We keep the two records together in the outer partition. Exchanging them then maps each interaction to one with the same color test and weight. Their sum commutes with exchange, so each complete ideal color evolution and its inverse preserve the negative exchange eigenspace. Interactions within a packed pair survive every split with unit multiplier (Appendix~\ref{sec:radix}). We undo each extraction before using the records again.

It suffices to have $\Omega(n)$ specified disjoint antisymmetric pairs. With $b$ outer colors we cap each group at $O(n/b)$ records. Its table needs $O((n/b)\poly(J))$ qubits. We choose the number of outer colors large enough for this table to fit in the $\Omega(n)$ qubits available from idle pairs, while keeping $b$ polynomial in $J$. For this single outer partition we make three full calls with $a=1/2$. Inside each color we use the recursive algorithm of Section~\ref{sec:color} with $a=Q/(Q+1)$. Appendix~\ref{sec:routing} gives the common step size, routing procedure and overflow bounds. For $n=\poly(J)$ we use direct scans.

\Needspace{7\baselineskip}
\paragraph{Total cost.}
Processing the outer colors in sequence costs a full scan for each color. There are only $\poly(J)$ such scans per normalized unit, so the cost remains $\wt(n)$ gates. With the duration in Section~\ref{sec:physics} this gives $\wt(n+Tn^2\min\{n,\Lambda\})$ gates and $\poly(J)$ extra qubits for fermions. Direct scans attain this workspace on arbitrary labelled inputs at an extra factor of $n$ in the gate bound.

Appendix~\ref{sec:main-proof} proves Theorem~\ref{thm:main}, allowing $\eps/4$ each for rounding, frame truncation, simulation and gate synthesis. We bound the error of each call after the preceding ideal color evolutions, which preserve pair antisymmetry.
\Needspace{14\baselineskip}
\section{Electronic dynamics and ground-state energy estimation}\label{sec:whole}

To reduce the influence of periodic images on an isolated molecule, we can enlarge the simulation cell. Doubling its side length $\ell$ at fixed momentum cutoff $\Lambda=m/\ell$ doubles $m$. For large $m$ this increases the number of plane waves $M=(2m+1)^3$ nearly eightfold.

Consider a neutral molecule with fixed nuclei in a bounded region, subject to the source and precision assumptions of Section~\ref{sec:use}. We first take spatially antisymmetric wave functions ($g=1$). Under the conditions below, the estimates of Fang and Zhang~\cite[Corollaries~17 and~19]{fang2026spatial} let us control the cell and basis errors with $\log M=O(\log(nT/\eps))$ for dynamics and $\log M=O(\log(n/\eps))$ for energy estimation. Once $\Lambda$ reaches $n$, the factor $\min\{n,\Lambda\}$ in Theorem~\ref{thm:main} stops growing. Further refinement affects the near-cubic gate bound only through logarithms.

\paragraph{Electronic dynamics.}
For $T\ge1$, suppose the initial wave function $\psi_0$ satisfies $\|\psi_0\|_{H^2}=O(1)$ and $\||x|\psi_0\|_2=O(n^{3/2})$, where $x$ collects the electron coordinates. Given the normalized plane-wave projection of the localized input, we approximate the whole-space wave function at time $T$ to $L^2$ error $\eps$ using $O(Tn^3\polylog(nT/\eps))$ gates (Corollary~\ref{cor:whole}, Appendix~\ref{sec:localized-dynamics}).

To follow charge redistribution, one can measure the fraction of electrons in a given region. The simulation contributes at most $\eps$ to the error in its mean. Sampling adds a separate statistical error.

\paragraph{Ground-state energy estimation.}
Assume $\||x|\phi\|_2=O(\sqrt n)$ for both the whole-space and periodic ground states $\phi$, uniformly at the chosen cell sizes. The spatial estimate limits the energy bias to $\eps/2$ but gives no lower bound on the overlap of the ground states. Each run requires a fresh fermionic trial state with weight at least a known positive constant in the discrete ground space.

In phase estimation~\cite{cleve1998quantum}, energies $\eps$ apart accumulate a phase difference of one radian in time $1/\eps$. The constant correction to the periodic potential also shifts the phase relative to the idle branch. We include this shift and use \eqref{eq:task} to bound the joint error. For discrete energy error $\eps/2$ the gate count per run is
\[
 \underbrace{\wt(n^3)}_{\text{gates per unit time}}
 \ \times\ \underbrace{O(1/\eps)}_{\text{total evolution time}}
 =\wt(n^3/\eps).
\]
This includes setup for the logarithmically many controlled evolutions (Appendix~\ref{sec:controlled-energy}). Taking the minimum of a constant number of independent estimates gives additive error $\eps$ with probability at least $2/3$ without a spectral gap assumption.

For both tasks in Table~\ref{tab:molecular}, the leading power of $n$ at fixed whole-space accuracy falls from five in Fang's algorithm~\cite[Table~2]{fang2026quantum} to four with direct scans and three with coherent grouping.

\begin{table}[htbp]
\centering\small
\caption{\textbf{Whole-space gate bounds for neutral molecules with fixed nuclei.} Corollary~\ref{cor:whole} includes the cell and basis errors. We assume $T\ge1$ for dynamics and constant discrete ground-space weight and success probability for energy estimation. We exclude input preparation and measurements of other observables. Both of our circuits use polylogarithmic workspace. The grouped circuit extracts clean qubits from idle pairs. A tilde suppresses polylogarithms.}
\label{tab:molecular}
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
& & \multicolumn{2}{c}{\textbf{This work}}\\
\cmidrule(l){3-4}
\textbf{Task} & Fang~\cite{fang2026quantum} & Direct scans & Coherent grouping\\
\midrule
Dynamics ($L^2$ error $\eps$) & $\wt(Tn^5)$ & $\wt(Tn^4)$ & $\bm{\wt(Tn^3)}$\\
Ground-state energy (additive error $\eps$) & $\wt(n^5/\eps)$ & $\wt(n^4/\eps)$ & $\bm{\wt(n^3/\eps)}$\\
\bottomrule
\end{tabular*}
\end{table}

\Needspace{6\baselineskip}
Appendix~\ref{appendix:molecules} allows nuclear configurations of radius $O(n^{1/3})$ under the stated moment bounds. For spin-independent interactions the dynamics bound extends to fixed $g$, including $g=2$. The energy bound holds with spin given fresh normalized projections of a regular, localized continuum trial with constant ground-space weight. Bounding the joint error over the clock superposition avoids assuming localization of the periodic ground state (Appendix~\ref{appendix:qpe}).

For energy estimation alone, Fang and Tong~\cite[Theorems~1 and~2]{fang2026how} exploit the low-energy spectrum to obtain smaller powers of $n$ for neutral systems with bounded nuclear charges and well-separated nuclei. Our gain comes from faster controlled evolution, which also applies to highly excited states.
\Needspace{10\baselineskip}
\section{Discussion and outlook}\label{sec:discussion}\label{sec:comparison}

In both molecular applications, the required spatial accuracy determines how far the plane-wave basis must extend in momentum space. For each electron pair, the sum of the absolute Coulomb weights grows linearly with the momentum cutoff. Two collisions that restore the initial momenta illustrate what this sum misses. A large intermediate kinetic energy gap makes the phase oscillate rapidly with the time between collisions, suppressing their joint contribution. Our change of frame exploits this cancellation. Once the cutoff reaches $n$, further increases affect the gate bound only through logarithms (Appendix~\ref{appendix:comparison}).

The argument for sharing scans makes no use of the Coulomb potential. Theorem~\ref{thm:tree} applies to time-dependent many-body interactions satisfying the weight bound in \eqref{eq:dense}, provided the local data travel with the records and small groups can be simulated efficiently. In the spin model of Appendix~\ref{appendix:spin}, every pair of spins can interact, yet the gate count at fixed time is nearly linear in the number $N$ of spins. Each coupling is efficiently computable and bounded in magnitude by $1/(2N)$. The sum of the coupling magnitudes at each site is thus at most $1/2$. For nonuniform couplings, it would be useful to replace the bound on each pair by a bound on this sum.

The asymptotic bounds leave open when grouping saves gates over direct scans. In the four-electron example of Appendix~\ref{sec:triples}, the frame truncation error dominates the grouping error at full coupling. Improving the extrapolation alone would therefore have little effect. The recursive circuit can pack recovery calls only if it reaches a fourth split (Appendix~\ref{sec:thresholds}). A comparison at the same physical accuracy must include the costs of routing and recovery (Table~\ref{tab:operation-costs}).

For energy estimation, preparing a trial state with appreciable ground-space weight may still dominate the cost. Extending our algorithm to coupled electron-nuclear dynamics, as treated by Fang~\cite[Sec.~A.8]{fang2026quantum}, would require controlling nuclear recoil in the intermediate energy gaps.

Neither molecular application requires the circuit to return the state at intermediate times. Suppose instead that the original registers must hold the evolved state at intervals of $1/n^2$. Any registers left untouched during an interval retain their joint reduced state. At high cutoff and at most half filling, Theorem~\ref{thm:cuts} shows that a circuit accurate to sufficiently small fixed error on every fermionic input must act on a constant fraction of the registers in each interval. This gives a cubic lower bound at unit time. Even with the same number of outputs, clustering the output times can lower the gate count (Appendix~\ref{sec:spacing}). When only the final state is required, the circuit can keep the state encoded until the end. Can we exploit this freedom to simulate Coulomb dynamics at fixed time with a gate count subcubic in $n$ and polylogarithmic in the basis size?

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}
\paragraph{Data and code.}
Appendices~\ref{appendix:nodes} and~\ref{appendix:tests} give the methods and parameters for the finite-size calculations. The accompanying code covers the $Q=16$ schedules in Table~\ref{tab:schedules}, the four-electron comparison in Appendix~\ref{sec:triples} and the $z=1/64$ control in Appendix~\ref{appendix:triples}. Run \texttt{anc/finite\_checks.py} with Python 3.10 or later, NumPy and SciPy.

\paragraph{Lean formalization.}
The Lean~4 development covers final-time simulation (Theorem~\ref{thm:main}), prescribed returns (Theorem~\ref{thm:cuts}) and unequally spaced outputs (Corollary~\ref{cor:irregular}) in the finite plane-wave model. The molecular applications in Corollary~\ref{cor:whole} and the numerical tables are outside its scope. The Lean sources are available at \url{https://github.com/QuAIR/CoulombDynamicSimulation-Codes}. The file \href{https://github.com/QuAIR/CoulombDynamicSimulation-Codes/blob/2e52ab86b48d53413c972b120992e0e1715c36b5/Results.lean}{\texttt{Results.lean} at commit~\texttt{2e52ab8}} imports the proofs.

\paragraph{AI statement.}
We used OpenAI Codex and DeepSeek Harness to draft and revise the manuscript, organize the proofs and prepare figures. The models we used included OpenAI's GPT-6.3 Astra. AI tools also helped us review the literature, develop and check mathematical arguments, and write and test the numerical code. For example, we enumerated colorings of small systems and tested the error identity in Lemma~\ref{prop:three} on noncommuting matrices.

The authors take responsibility for the accuracy and originality of this work and for the correspondence between the Lean statements and the claims in the paper.

\clearpage
\appendix
\section{Proof overview and circuit operations}\label{appendix:circuits}

\subsection{Proof overview}\label{appendix:overview}

We first trace the two factors in \eqref{eq:gate-factors} through the proofs. Appendix~\ref{appendix:energy} constructs the change of frame. Appendix~\ref{appendix:groups} proves the grouping theorem, and Appendix~\ref{appendix:workspace} combines the two constructions and accounts for workspace and precision. The proof of Theorem~\ref{thm:cuts} in Appendix~\ref{sec:lower} uses the algorithm only for the upper bound.

We split each charge into parts of weight at most one at the same position. This leaves $O(n)$ source labels since both the total charge and the number of sources are $O(n)$. For integer charges the former bound implies the latter. Let $N$ count the electrons and split sources.

We take $J=\lceil\log_2(4+nM(1+T)/\eps)\rceil$ with a fixed minimum. Tildes suppress fixed powers of $J$ and unsubscripted logarithms are natural. Each scalar parameter is supplied or computable to the required precision in $\poly(J)$ bits and operations (Appendix~\ref{sec:precision}). A classical algorithm generates the gates in $\poly(J)$ time per gate and $\poly(J)$ space beyond the source list.

Let $Q=\Theta(J)$ be the expansion order. For Theorem~\ref{thm:main}, let $K(z)$ generate the rotation and let $C$ be the retained interaction. Write $D_0$ for the polynomial in $J$ from Lemma~\ref{lem:path}. To bound the duration, consider a degree-$k$ term supported on $v$ records. Connectedness requires $k\ge v-1$. Summing Lemma~\ref{lem:path} over these degrees gives a normalization of at most $\sum_{k\ge v-1}(D_0/D)^k$ on this support for both $K(z)$ and $C/D^2$. Taking $D$ of order $N D_0$ with a sufficiently large constant gives \eqref{eq:dense}. Dividing the interaction by $D^2$ stretches the central evolution to duration $TD^2$. We use this frame for $\Lambda>n$ and the bare interaction picture for $\Lambda\le n$, giving \eqref{eq:tau}.

To bound the gate count per unit, partition the records into $b$ colors. A support of size $v$ survives with probability $b^{1-v}$. Its compensating factor $b^{v-1}$ replaces $s$ by $s/b$ in \eqref{eq:dense}, so the same estimate holds inside each group. Lemma~\ref{lem:color} corrects the bias from repeated interactions while allowing recovery amplitude $Q/(Q+1)$. Below the first three levels, Lemmas~\ref{prop:three} and~\ref{lem:capacity} bound the sum of the three reserved widths by $(1+6/Q)S$ for parent width $S$. Since the tree has depth $O(J)$ and $Q=\Theta(J)$, the total width at each level stays $O(N)$. Theorem~\ref{thm:tree} converts this width into $\wt(n)$ gates per normalized unit.

To save workspace, Appendix~\ref{sec:routing} processes the outer colors in sequence. For $N'$ packed records we cap each of $b$ colors at $u=\lfloor2N'/b\rfloor$. In each outer call the inner simulations therefore use at most $2bu\le4N'$ slots in total. Locating the records still takes $b$ full scans. Table~\ref{tab:operation-costs} separates these costs, which enter the proof of Theorem~\ref{thm:main} in Appendix~\ref{sec:main-proof}.

\begin{table}[htbp]
\centering
\caption{\textbf{Costs of the simulation operations.} Durations and step lengths are in normalized time. In the outer partition $b$ denotes the number of colors. The total number of active slots bounds the work of the inner solvers. Routing requires a full scan for each color.}
\label{tab:operation-costs}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.178\linewidth}>{\raggedright\arraybackslash}p{.171\linewidth}>{\raggedright\arraybackslash}p{.438\linewidth}>{\raggedright\arraybackslash}p{.164\linewidth}@{}}
\toprule
Operation & Unit & Calls and cost & Derivation\\
\midrule
Change of frame & Full evolution & At $\Lambda>n$ the two rotations take one unit each and the central evolution takes $TD^2$. At $\Lambda\le n$ we use $\wt(Tn\Lambda)$ units directly. & Appendix~\ref{sec:leaf}, Eq.~\eqref{eq:tau}\\
\addlinespace
Coloring & One site in a partition & Evaluating the seed polynomial and undoing the evaluation take $\poly(J)$ gates. The same seed serves all sites in the partition. & Appendix~\ref{appendix:couple}\\
\addlinespace
Local evolution & One leaf per step & A leaf has $O(Q^5)$ slots. Each ordered product reuses one signal register. Three calls at $a=1/2$ give a cost of $\poly(J)$ gates. & Appendix~\ref{sec:leaf}, Appendices \ref{appendix:counter} and~\ref{appendix:tiles}\\
\addlinespace
Recovery in the tree & One batch at one level & At $a=Q/(Q+1)$ the three child batches run in sequence. For $S$ parent slots, the work outside these calls takes $S\poly(J)$ gates. & Appendix~\ref{sec:tree}, Eq.~\eqref{eq:cost}\\
\addlinespace
Outer partition & One outer step & Recovery makes three calls at $a=1/2$. Each call allocates $2u$ slots per color, for a total width $2bu\le4N'$. & Appendix~\ref{sec:routing}, Lemma~\ref{prop:three}\\
\addlinespace
Routing & One color per outer call & Partitioning the array, loading the sources and undoing both operations cost $\wt(n)$ gates per color, or $O(bN\poly(J))$ gates over all colors. & Appendix~\ref{sec:routing}, Appendix~\ref{appendix:permutation}\\
\addlinespace
Direct scan & One call on the entire array & Each scan takes $N\poly(J)$ gates. There are $O(N\poly(J))$ calls per unit of time. & Appendix~\ref{sec:leaf}\\
\bottomrule
\end{tabular}
\end{table}

Let $b_{*,{\rm in}}$ and $b_{*,{\rm out}}$ be the largest inner and outer color counts. The inner tree alone permits a step of order $Q^{-3/2}$. When we process the outer colors in sequence, the inner and outer partitions advance together. We use the smaller of their two step bounds,
\[
 \frac{1}{3072}\min\left\{\sqrt{Q/b_{*,{\rm out}}},\sqrt{Q/b_{*,{\rm in}}}\right\}.
\]
Both color counts are polynomial in $J$, so this choice still takes only $\poly(J)$ steps per unit of normalized time.

\subsection{One signal register per product}\label{appendix:counter}
We use a version of the compression gadget of Low and Wiebe \cite{low2018hamiltonian} and Fang, Lin and Tong \cite{fang2023time}. Let $V_1,\dots,V_p$ have zero-signal blocks $K_j=\langle0|V_j|0\rangle$, padding their signals to a common width $m_s$. Apply the $V_j$ in order on the same signal. Between successive calls increment a zero-initialized counter modulo $2^{\lceil\log_2 p\rceil}$ when the signal is nonzero. The counter never controls a call. Figure~\ref{fig:counter} shows the three-factor case.
\begin{equation}
 \langle 0,0|V_p D_{\rm inc} V_{p-1}\cdots D_{\rm inc}V_1|0,0\rangle
 =K_p\cdots K_1 .
 \label{eq:counter}
\end{equation}
Here $D_{\rm inc}$ increments the counter if the signal is nonzero. Inserting the zero and nonzero signal projectors at each boundary gives histories with at most $p-1$ increments. The counter cannot wrap, so only the all-zero history can end at counter zero. Taking the final zero-signal block completes the product without measurement. For $p=1$ we omit the counter. In total we need $m_s+\lceil\log_2 p\rceil$ qubits for the signal and counter, excluding the time list and arithmetic scratch. For a superposition of orders we fill unused positions with identities. All product controls remain external, and inversion reverses the whole circuit.

\begin{figure}[htbp]
\centering
\includegraphics{figs/code_counter.pdf}
\caption{\textbf{Reusing one signal register.} A two-qubit counter cannot wrap in two increments. The final zero block contains $K_3K_2K_1$ even if $V_2$ maps earlier leakage back to zero signal. The data calls need no control from the counter.}
\label{fig:counter}
\end{figure}

\subsection{A common coloring circuit for both partitions}\label{appendix:couple}
Lemma~\ref{lem:color} needs the ideal color law on at most $k_0=2QP_*$ sites at once. For $s$ sites choose the smallest power of two $d$ with $2^d\ge s b_*2^{2Q}$, so $d=O(Q)$. Hadamards on $k_0d=O(Q^3)$ bits prepare the coefficients of a uniform polynomial of degree below $k_0$ over $\mathbb F_{2^d}$. By Vandermonde interpolation, evaluations $X_i$ at distinct site indices give $k_0$-wise independent uniform words. Read these as integers and set $C_i=\lfloor bX_i/2^d\rfloor$.

For the analysis, let $U_i$ be independent uniform variables in $[0,1)$, independent of the seed. Then $C_i^*=\lfloor b(X_i+U_i)/2^d\rfloor$ are exactly uniform and $k_0$-wise independent. At most $b-1$ integer cells straddle a color boundary. For any contraction $F$ depending on the coloring,
\begin{equation}
 \|\EE F(C)-\EE F(C^*)\|
 \le 2\operatorname{Pr}(C\ne C^*)\le 2s(b-1)2^{-d}\le 2^{1-2Q}.
 \label{eq:seed}
\end{equation}
We apply \eqref{eq:seed} to the propagator with the overflow rule included. The estimate holds before amplification, and interpolation increases the error by at most the absolute weight sum in \eqref{eq:inter}.

For uniform field arithmetic start with $a_0=1$ in $\mathbb F_2$, adjoin $z$ satisfying $z^2+z+a_0=0$, and replace $a_0$ by $a_0z$ at each doubling. Absolute trace one implies irreducibility because $x^2+x$ has trace zero. The relative trace of $a_0z$ is $a_0$, preserving the invariant. Evaluation and uncomputation take $\poly(J)$ gates per site. The seed length counts the retained coefficients per partition. Parallel evaluation also uses temporary copies of computational basis controls.

\subsection{Scheduling leaves of unequal length}\label{appendix:tiles}
Let $W_{\max}\le S$ bound the leaf length in a batch of $S$ slots. Reserving a length-$W_{\max}$ window at every possible start would require $W_{\max}$ passes, one for each residue modulo $W_{\max}$. Grouping leaves by length reduces this to at most
\begin{equation}
 1+3\lceil\log_2 W_{\max}\rceil\quad\text{parallel passes per batch}.
 \label{eq:sweeps}
\end{equation}
Handle singleton leaves in one pass. For $c=1,2,4,\ldots<W_{\max}$, process lengths $c<w_{\rm leaf}\le2c$. Divide the array into cells of $c$ slots. At most one such leaf starts in a cell, since two starts would be less than $c$ apart. A leaf starting in cell $j$ lies entirely in cells $j,j+1,j+2$. Run windows with the same $j\bmod3$ simultaneously, padding the right boundary.

A reversible reduction of the headers gives the start offset and length, or disables the window if it contains no eligible start in its first cell. For the serial scan, add the offset to each local address and ignore slots beyond the leaf. No data rotation is needed. Equivalently, rotate the window to bring the start to the front, run the masked circuit and undo the rotation. Uncompute the metadata from unchanged headers. Both implementations restore all neighboring slots. Figure~\ref{fig:cells} shows a boundary case. The schedule is fixed across superposed layouts. Inversion reverses the passes.

\begin{figure}[htbp]
\centering
\includegraphics{figs/code_cells.pdf}
\caption{\textbf{Three passes at one length scale.} With $c=4$, the shaded first cell of each window selects starts for lengths five through eight. Leaf A starts at slot 3 and ends at slot 10, crossing two cell boundaries. The dots mark the selected starts. The other windows in the same passes are idle.}
\label{fig:cells}
\end{figure}

One scale uses $O(S)$ window slots counted with multiplicity and $O(S\poly(J))$ routing gates. The serial-scan solver of Appendix~\ref{sec:leaf} costs $O(c^2\poly(J))$ gates per window per normalized step. A scan touches at most $3c$ slots, and sampling a $v$-tuple from $2c$ candidate positions costs at most $(2c)^v w_{\rm leaf}^{1-v}\xi^{v-2}$ in normalization. Summing over $v\ge2$ gives $O(c)$ since $w_{\rm leaf}>c$ and $2\xi<1$. Summing over $O(S/c)$ windows at each scale gives $O(SW_{\max}\poly(J))$ gates, versus $O(SW_{\max}^2\poly(J))$ when provisioning the maximum width at every start. These bounds concern the leaf schedule alone. The sequential three-call recursion is unchanged.

\subsection{In-place permutation}\label{appendix:permutation}
Rescan original addresses using the seed to compute loads. Stably partition paired and single arrays separately, moving the chosen records to the front. Recursively partition the two halves and exchange the middle runs by three reversals. Recompute run lengths by scans over the original interval. To reverse $[i,j]$ in an array of length $m_{\rm arr}$, shift cyclically by $-\lfloor(i+j)/2\rfloor$, reflect the shifted interval by $x\mapsto((i+j)\bmod 2)-x\bmod m_{\rm arr}$ with the parity of the sum, and undo the shift. Use controlled fixed permutations for each binary shift digit and either of two disjoint swap lists for reflection. The scanned length per recursion level is $O(N)$ and the extra scratch is $\poly(J)$.

\subsection{Application to an extensive spin model}\label{appendix:spin}
To see how Theorem~\ref{thm:tree} applies beyond Coulomb dynamics, take $H_X=(2N)^{-1}\sum_{i<j}X_i Z_j$, whose terms can fail to commute when they share a site. A product state with $\langle X\rangle=\langle Z\rangle=1/\sqrt2$ has energy $(N-1)/8$, so $\|H_X\|=\Theta(N)$. We can multiply each term by a real coefficient $c_{ij}$ with $|c_{ij}|\le1$ and retain the gate bound $\wt(N(1+\tau))$. This requires that site labels travel with the spins and that evaluating $c_{ij}$ to $O(Q)$ bits cost $\poly(J)$. After splits of cumulative factor $f$, each weight is at most $f/(2N)$ and the leaf can enumerate its pairs.

For physical time $T$, the normalized duration is $\tau=T$ with the prefactor $1/(2N)$ and $\tau=2NT$ without it.
\Needspace{12\baselineskip}
\section{Energy denominators and normalized duration}\label{appendix:energy}

We prove the duration estimate used in Section~\ref{sec:physics}. The construction must also control the normalization on each set of records, since the partition in Section~\ref{sec:color} rescales interactions according to the number of records involved.

\subsection{Transfers in an energy window}\label{sec:window}

Let $N=\Theta(n)$ count the electrons and split sources, and allow $s=2N$ slots for these records and padding. Take $Q$ to be the least power of four above $C_{\rm err}J$ for a sufficiently large constant. A block encoding of $B$ with normalization $\alpha$ is a unitary whose matrix element between zero signal states is $B/\alpha$. We seek a normalized generator $G(t)=\sum_e G_e(t)$ in which each term acts on a set $e$ of $v$ records, $2\le v\le P_*=Q+1$. The block normalization $\alpha_e$ will satisfy
\begin{equation}
 \|G_e(t)\|\le\alpha_e\le s^{1-v}\xi^{v-2},\qquad 0<\xi\le1/256.
 \label{eq:dense}
\end{equation}
Since there are at most $s^v$ supports of size $v$, summing \eqref{eq:dense} gives total normalization $O(s)$. The same bound will hold within each group after the rescaling in Section~\ref{sec:color}. A source counts as a record even when only the electron changes, since the circuit must access the source data.

\paragraph{Counting transfers in an energy window.}

Here $v$ denotes the interaction matrix for two specified electrons or for one electron and a unit source. For momentum configurations $y,z$ restrict its entries to $\one_{|A_y-A_z|\le w_E^2}v_{yz}$, where $w_E\ge1$. We construct a two-sided block of normalization at most $C J^c w_E$ by enumerating the allowed transfers from either endpoint. Here $c$ is an absolute exponent that may increase in later bounds.

Since the kinetic energy is diagonal, completing the square in the transfer $\nu$ gives the integer-coordinate test
$\big||u+\nu|^2-|u|^2\big|\le \Delta_{\rm int}$, where the relative index $u$ is integral or half integral and $\Delta_{\rm int}=O(\ell^2 w_E^2)$. In a dyadic shell $R\le\|\nu\|_\infty<2R$ we use the shorter of two lists. The full cube needs $O(R^3)$ slots. For the second list, first consider output radius at least $R$. Choose the first axis of maximal absolute output and its sign, then the two transverse transfers from $O(R^2)$ slots. Along this sign the square is monotone, leaving $O(1+\Delta_{\rm int}/R)$ consecutive candidates found by rounded square roots.

For smaller radii use dyadic output shells of radius $\varrho$ down to $1/2$. The two transverse \emph{outputs} take $O(\varrho^2)$ slots and there are $O(1+\Delta_{\rm int}/\varrho)$ longitudinal candidates. Include the origin separately. Reject incorrect shells, signs, ties, boundary exits, zero transfer and failed tests. Each valid transfer has one padded address. Allowing polylogarithmic padding, the number of slots per shell is at most
\[
 C J^c\min\{R^3,R^2+\Delta_{\rm int}R\}.
\]
The inverse address is obtained from the transfer and the chosen endpoint by repeating the interval calculation. Reversal gives the same bounds for a fixed output. Multiplication by $1/(\pi\ell R^2)$ and summation over shells costs at most $C J^c w_E$, since $\min(R/\ell,1/\ell+\ell w_E^2/R)\le 2w_E$.

Use a uniform padded list for each dyadic choice, with a controlled success amplitude to reproduce the square root of the absolute coefficient divided by the common normalization. Both preparations write the same oriented initial and final records on success and remove their enumeration slots. One side supplies the phase, including the nuclear phase, and failure spaces are orthogonal by direction flags. Their overlap realizes the desired block. This construction uses $\poly(J)$ operations on specified registers and the corresponding source data. The plain unfiltered block instead costs $C J^c\Lambda$ by the full cube enumeration summed over shells.

\subsection{A rotation in the coupling strength}
We can now implement the small-gap entries directly. For larger gaps we use a unitary change of frame. As in Schrieffer--Wolff perturbation theory~\cite{bravyi2011schrieffer}, division by an energy difference inverts a commutator with the free Hamiltonian. Our cutoff acts on \emph{matrix entries} according to this difference. Both endpoints may have high kinetic energy, and the transformation retains the entire Hilbert space.

Set $p_0=Q$ and use a kinetic scale $D=N\poly(J)$ fixed below. For a matrix element with total kinetic energy difference $x$, use the multipliers
\[
 \mathcal L(x)=\one_{|x|\le D^2},\quad
 \mathcal R(x)=\one_{|x|> D^2}/x,\quad\mathcal R(0)=0.
\]
We construct the frame for a single rounded Hamiltonian $\widehat H$ and suppress the hats throughout the construction. The same kinetic prefactor enters every gap test and every phase. Appendix~\ref{sec:precision} accounts for rounding, including gaps that cross $D^2$. Spectator energies cancel, so neither map enlarges support. Introduce a real coupling $z$ and
\begin{align}
 F_1&=V,\quad K_j=\mathcal RF_j,\quad Y_j=\mathcal LF_j,\quad
 F_{j+1}=[K_j,V],\label{eq:chain}\\
 K(z)&=\sum_{j=1}^{p_0}z^{j-1}K_j,\qquad
 R'(z)=-K(z)R(z),\qquad R(0)=I .\nonumber
\end{align}
Each $F_j$ and $Y_j$ is Hermitian, each $K_j$ is anti-Hermitian, and $[A,K_j]=F_j-Y_j$. Differentiating the conjugated Hamiltonian gives $V+[K(z),A+zV]$ between the two rotations. At each order, $-[A,K_j]$ cancels all of $F_j$ except its small-gap part $Y_j$. Hence
\begin{equation}
 \partial_z(R(z)^\dagger(A+zV)R(z))=
 R(z)^\dagger\left(\sum_{j=1}^{p_0}z^{j-1}Y_j+z^{p_0}F_{p_0+1}\right)R(z).
 \label{eq:tel}
\end{equation}
Write $C(z)$ for the retained interaction after subtracting $A$. Its first two orders are
\[
 C(z)=zY_1+\frac{z^2}{2}\big(Y_2+[K_1,Y_1]\big)+O(z^3).
\]
For a return $i\to j\to i$ with $A_j-A_i=E>D^2$, the two entries of $Y_1$ on this edge vanish. The $j$ term in $[K_1,V]_{ii}/2$ is $-|V_{ij}|^2/E$. Evolution for time $h$ gives the second-order contribution $\ii h|V_{ij}|^2/E$, in agreement with the ordered integral in Section~\ref{sec:physics} at $Eh=2\pi$ after including the Dyson factor $(-\ii)^2$.

To control all retained orders, integrate \eqref{eq:tel} and expand the conjugation of each $Y_j$ by repeatedly substituting
$R(z)^\dagger X R(z)=X+\int_0^z R(v)^\dagger[K(v),X]R(v)\,\dd v$
for fixed $X$. Count degree by the number of elementary occurrences of $V$. At the first degree above $p_0$, keep the outer conjugation intact and assign the term to the error. At $z=1$ the retained part $C$ is a finite sum of degrees $1$ through $p_0$. The integration weights of ordered monomials are products of reciprocals of positive partial degree sums, obtained by integrating from the inside out. Each has absolute value at most one. A small final gap still allows a large intermediate gap. We next bound the cost of paths through those intermediate states.

\Needspace{12\baselineskip}
\subsection{Normalization along a collision path}

Section~\ref{sec:physics} shows how the two denominators on a three-collision path cancel the costs of neighboring windows. For the general estimate, the relevant gaps belong to successive subwords of a commutator. We also have to match the forward and reverse preparations for each path.

\Needspace{11\baselineskip}
\begin{lemma}[Normalization of a collision path on fixed records]\label{lem:path}
Count degree $k$ by occurrences of $V$ in the frame generator $K$ or the retained interaction $C$. For some $D_0=\poly(J)$, independent of $N$ except through $J$, each degree-$k$ coefficient on a fixed support has a block with normalization at most
\[
 (D_0/D)^k\quad\text{for }K,\qquad
 D^2(D_0/D)^k\quad\text{for }C .
\]
The same bounds apply to the unitarily enclosed expressions at the first crossing with $p_0<k\le2p_0$, before their enclosing conjugation. They have support at most $k+1$. A block on a list of $\poly(J)$ records is realizable in $\poly(J)$ gates to exponentially small error in $Q$.
\end{lemma}

\begin{proof}
\emph{A fixed path.} Split each inverse in a chain into dyadic bands $r<|x|\le2r$ starting at $D^2$. There are $O(J)$ choices, since a kinetic gap on the finite basis is $O(nm^2)$. Fix a bracket direction at each step. A subword occupies a contiguous interval in the resulting ordered word. On a contributing momentum path its gap is the signed sum of elementary kinetic changes on that interval. When a new leaf is appended at either end of a chain, its gap is the difference of two consecutive cumulative gaps. With $r_0=D^2$ and a terminal low pass assigned $D^2$, we can bound the kinetic energy change $\Delta A_i$ at the $i$th addition to the chain by
\[
 |\Delta A_i|\le w_{E,i}^2,\qquad
 w_{E,i}=2\sqrt{\max(r_{i-1},r_i)}
 \le 2D\sqrt{(r_{i-1}/D^2)(r_i/D^2)} .
\]
On band $i$ the inverse is $1/r_i$ times a signed attenuation of modulus at most one. Only windows $i$ and $i+1$ can contribute the factor $\sqrt{r_i/D^2}$. Multiplying the window bounds and the inverses thus gives at most $(C J^c)^kD^{-k}$ for a chain ending in an inverse. A terminal low pass leaves one fewer inverse and increases this bound by $D^2$.

We apply the estimate separately to each chain in the nested commutator. In $K$ all $k$ collisions carry inverses. In $C$ exactly one chain ends in the low-pass filter on $Y_j$, leaving $k-1$ inverses. This accounts for the extra factor $D^2$ even when the path returns to its initial energy.

\emph{Matching the two preparations.}
Fix the order of the leaves, the bracket directions and the bands, collectively denoted by $\sigma$. Each leaf keeps its assigned window when we put the leaves in their final order along the path. A path $\gamma:x_0\to\cdots\to x_k$ has a common label consisting of $\sigma$, the oriented initial data $x_0$ and the ordered transfers. For leaf $i$ use the same bound $\alpha_i$ in both directions. Write
\[
 t_\gamma=\prod_{i=1}^k
 \sqrt{|v_i(x_i,x_{i-1})|/\alpha_i}.
\]
To recover the path amplitude as an overlap, both preparations must write the same label on success. The forward preparation $P_{\rm f}$ starts at $x=x_0$ and the reverse preparation $P_{\rm r}$ at $y=x_k$. Their success components are
\[
 P_{\rm f}\ket{x}\big|_{\rm ok}=\sum_{\gamma:x\to\cdot}t_\gamma\ket{\gamma},
 \qquad
 P_{\rm r}\ket{y}\big|_{\rm ok}=\sum_{\gamma:\cdot\to y}
 t_\gamma\overline{\eta_\gamma}\ket{\gamma}.
\]
Here $|\eta_\gamma|\le1$ includes the band and low-pass tests, signed attenuations $r_i/x_{\rm gap}$ on accepted bands, commutator signs and phases. The factors $1/r_i$ have already entered the normalization. The row and column bounds at each leaf make both success components contractions. The reverse circuit writes the transfers in forward order. Its conjugated phase gives $\eta_\gamma$ when we take the adjoint. From the common label we can reconstruct every intermediate momentum and hence both directional addresses. Each preparation erases its own enumeration slots on success and keeps a direction-specific flag and transcript on failure. Consequently
\[
 \bra{y}P_{\rm r}^\dagger P_{\rm f}\ket{x}
 =\sum_{\gamma:x\to y}\eta_\gamma\,t_\gamma^2.
\]
Distinct paths to the same endpoint remain orthogonal until the overlap is taken. The circuit stores the path labels in superposition, using $\poly(J)$ bits and operations for $k\le 2Q$.

\emph{Summing on a fixed support.}
A nonzero commutator shares an electron between its arguments. Gap filters preserve commutation on disjoint electron supports. Thus each bracket gives a connected graph on all labels, including sources, before signs are expanded. In particular $v\le k+1\le2Q+1=O(J)$. On a fixed support, the $2k$ endpoints have at most $v^{2k}\le(CJ^2)^k$ assignments. Bands, bracket directions and ordered compositions together still cost only $(CJ^c)^k$ choices.

Use a canonical list of the $v$ labels and $O(\log J)$ bits per occurrence for local identifiers, bands and break flags encoding chain lengths and the outer commutator list. Sample a uniform binary string, rejecting missing labels, illegal edges, incorrect pair order, disconnected brackets and noncanonical padding. Compute the integral weights, coupling powers and signs from this string and attenuate relative to the padded bound. Absorb padding into $D_0$. Grouping complete brackets by support preserves adjoint parity.
\end{proof}

\subsection{From a fixed support to normalized time}\label{sec:leaf}

Choose $\xi=1/256$, $P_*=Q+1$, and $D\ge 64ND_0/\xi$ within a factor of two. Constants can be increased to cover the pairing step in Appendix~\ref{sec:radix}. For the sum over $k$ on $v\ge2$ labels, after dividing $C$ by $D^2$ the common normalization satisfies
\[
 \sum_{k\ge v-1}(D_0/D)^k\le 2(D_0/D)^{v-1}
 \le (2N)^{1-v}\xi^{v-2}.
\]
The same holds for $K(z)$. The factor $D_0^k$ already counts the ordered edge assignments \emph{within} a fixed support. At degree $k$ we need only sum over the supports themselves. For $N\ge2$ there are at most $\sum_{v=2}^{k+1}\binom Nv\le 2N^{k+1}$ such sets. With $\rho=ND_0/D<1/4$ we obtain
\[
 \|K_k\|\le 2N\rho^k,\qquad
 \|E_{\rm cross}\|\le 2ND^2\sum_{k=p_0+1}^{2p_0}\rho^k
 =O(ND^2\rho^{p_0}),
\]
where $E_{\rm cross}$ collects the first crossings in the conjugation expansion. Unitary conjugation leaves each norm unchanged. The last commutator in \eqref{eq:tel} has no terminal low pass. Instead we use
$\|F_{p_0+1}\|\le2\|K_{p_0}\|\|V\|\le C N^3\Lambda\rho^{p_0}$,
by absolute row sums of the bare potential. Increasing $D_0$ to absorb fixed combinatorial constants is harmless. We have proved
\[
 R(1)^\dagger H R(1)=A+C+E_{\rm rem},\qquad T\|E_{\rm rem}\|\le 2^{-\Omega(Q)} .
\]
The factor $T$ is permitted since $\log(2+TN^3(1+\Lambda)D^2)=O(J)$.

\paragraph{Duration in the two cutoff regimes.}
For $\Lambda>n$ we implement $R(1)e^{-\ii T(A+C)}R(1)^\dagger$. The forward rotation has anti-Hermitian generator $-K(z)$, or equivalently Hermitian generator $-\ii K(z)$. Each rotation takes one unit of coupling time $z$. In the central factor we simulate $e^{\ii tA}Ce^{-\ii tA}/D^2$ for normalized duration $TD^2$, where $t$ is physical time. The free conjugation uses only the gap on the records involved, and a final diagonal kinetic phase completes the central factor. Both the rotation and the rescaled interaction satisfy \eqref{eq:dense}.

For $\Lambda\le n$ we can work directly in the original interaction picture. The absolute shell weights sum to $O(\Lambda)$ per edge for an unpadded sampler. Dividing the generator by $C_0 N\Lambda$ for sufficiently large $C_0$ gives \eqref{eq:dense}. For a padded sampler we include its $\poly(J)$ overhead in the divisor. Combining the two regimes and counting both rotations when needed gives
\begin{equation}
 \tau=O\big([1+Tn\min(n,\Lambda)]\poly(J)\big).\label{eq:tau}
\end{equation}

\paragraph{Local simulation and direct scans.}
We use the same circuit for the whole array and for a small group at the end of the recursion, called a leaf. On $s$ physical slots, select $v$ and an ordered tuple of $v$ slots. Accept only strictly increasing valid tuples and apply the block of Lemma~\ref{lem:path} on the chosen support. With the inherited bound at this width, sampling each slot from a binary domain of size less than $2s$ contributes at most
$\sum_{v\ge2}(2s)^v s^{1-v}\xi^{v-2}=O(s)$
to the normalization. Padding the degree and $v$ costs a further polynomial in $J$. We compute the bound on each selected support to set the attenuation, avoiding enumeration of all $s^v$ lists. The classical data travel with their records, so a scan of the leaf locates each electron or source. Since $s=\poly(J)$ at a leaf, the gate and scan counts per normalized unit and the workspace are polynomial in $J$.

For block scale $\alpha=\poly(J)$ choose a subinterval length $\Delta\tau$ with $\alpha \Delta\tau\le 1/2$. On a grid with polynomial-bit indices, hold the generator fixed at its value at the left endpoint of each cell. At order $k$ we prepare independent uniform time indices and sort them coherently. With coefficient $(\Delta\tau)^k/k!$, this gives the exact ordered integral for the step function, including repeated indices. Each ordered product reuses one signal register (Appendix~\ref{appendix:counter}).

The absolute weights sum to at most $e^{\alpha \Delta\tau}<2$. We truncate at order $O(Q)$ and pad the sum to two, leaving a tail of size $2^{-\Omega(Q)}$. Lemma~\ref{prop:three} at $a=1/2$ and Lemma~\ref{lem:capacity} without a cap give a clean implementation to the same accuracy in three calls, as in truncated-series simulation~\cite{berry2015simulating,low2018hamiltonian}.

The grid error is at most the duration times the mesh size times the supremum of the derivative. Differentiating $z^{k-1}$ gives a bound of $k$. For a physical phase the bound is a gap $O(nm^2)$ times the conversion factor from normalized to physical time. These bounds have polylogarithmic bit length by Appendix~\ref{sec:precision}. The circuit never iterates over the grid.

For direct scans we treat the entire table as one leaf and keep its classical columns out of the quantum workspace. The padded sum has normalization $N\poly(J)$, and serial selection costs $N\poly(J)$ gates per call. Time labels, active data, arithmetic and path records use only $\poly(J)$ extra bits. The resulting gate count is $\wt(N^2(1+\tau))$.

This proves the direct-scan estimate used in Section~\ref{sec:color}. The same construction supplies the small-group solver required by Theorem~\ref{thm:tree}.
\Needspace{12\baselineskip}
\section{Coherent grouping and recovery}\label{appendix:groups}

We prove the cost per normalized time unit used in Section~\ref{sec:color}. Lemma~\ref{lem:color} controls the bias and the interpolation weights. Lemmas~\ref{prop:three} and~\ref{lem:capacity} then give the recovery circuit and its width. We combine them in Theorem~\ref{thm:tree}.

\subsection{Extrapolation in the number of colors}
We use the support bound \eqref{eq:dense} from Appendix~\ref{sec:window}. Color the $s$ slots independently and uniformly with $b$ colors. Terms in different colors commute at all times. To isolate the bias, subtract one from each random multiplier. For the two paths in Section~\ref{sec:color}, the expected products of these centered multipliers are $0$ for the distinct edges and $b-1$ for the repeated edge.

In Lemma~\ref{lem:color}, $h$ measures a step in normalized time. The output interval in Appendix~\ref{sec:lower} is measured in physical time.

\Needspace{13\baselineskip}
\begin{lemma}[Color extrapolation]\label{lem:color}
For a generator satisfying \eqref{eq:dense} on $s$ slots, let $U$ be its propagator over normalized time $h$ and $A_b$ the mean propagator after retaining monochromatic supports $e$ with multiplier $b^{|e|-1}$. Let $q\ge4$ be integral, $H_0\ge 8q$, $\lambda=H_0/(4q)$, $r_0=\lceil q\log(32)/\log\lambda\rceil$, and $K=\max(2,\lfloor(q-1)/2\rfloor+r_0)$. For integers $B\ge2$, $r\ge1$ take $A_0=64r^2$ and
\[
 b_0=B,\quad b_j=B A_0 j^2\quad(1\le j<K),\quad
 d_j=\prod_{i\ne j}\frac{1-b_i}{b_j-b_i},\quad b_*=\max_j b_j .
\]
Assume $q\le b_*\le s/H_0$ and $h\le\sqrt{q/b_*}/3072$. With $X=\sum_j d_j A_{b_j}$,
\begin{equation}
 \|X-U\|\le4\cdot16^{-q},\qquad \sum_j |d_j|\le1+\frac1{4r^2}.
 \label{eq:inter}
\end{equation}
Exact $2qP_*$-wise independence suffices. The compiler uses $H_0=64Q$, $q=Q$ and $P_*=Q+1$ as in \eqref{eq:dense}.
\end{lemma}

The first bound in \eqref{eq:inter} controls the error in the desired block. The second lets us encode $aX$ with $a$ close to one. We will see that increasing $a$ reduces the number of groups that must be active during the inverse call.

\begin{proof}
For each nonsingleton support write $D_e=b^{|e|-1}\one_{\rm mono}-1$. In the interaction picture of the uncolored evolution the perturbation is a sum of $D_e$ times conjugates of $G_e$ independent of the colors. We can therefore average the scalar coefficients of each ordered product without commuting any operators.

\emph{Which words survive?}
For an ordered word of $k$ supports, let $w=\sum_i|e_i|=2k+a$, $u=|\cup_i e_i|$ and $\ell_0=w-k-u$. Let $c$ count the connected components of the bipartite incidence graph on occurrences and records. Expand each monochromaticity constraint in characters of $\mathbb Z/b\mathbb Z$. The scaled indicator is the sum of $\exp(2\pi\ii\sum_{j\in e} f_j\,{\rm color}_j/b)$ over $\sum_{j\in e} f_j=0\bmod b$. Subtracting one excludes the all-zero assignment at that occurrence. Averaging enforces conservation at every record, so $\EE\prod_iD_{e_i}$ counts flows.

Without the exclusions we can freely assign values to the chords of a spanning forest and solve for the tree edges from the leaves. This gives $b^{\ell_0+c}$ choices even for composite $b$. Since deleting occurrences cannot increase the cycle rank, inclusion--exclusion gives a polynomial of degree at most $\ell_0+c$. At $b=1$ every nonempty word vanishes.

At least two records in each surviving occurrence must also appear elsewhere. Indeed, a record that appears only once carries zero flow, and conservation excludes a single nonzero flow at an occurrence. A record of multiplicity $j\ge2$ contributes at least $j/2$ repetitions. Counting within each component gives $w-u\ge k$ in its own parameters. Thus $\ell_0\ge0$ componentwise and $c\le k/2$.

\emph{How many such words matter?}
For $k\le2q$ sum the nonnegative moments times the envelopes \eqref{eq:dense} and an extra weight $\lambda^{\ell_0}$ over surviving words. Call this $M_k$. We claim
\begin{equation}
 M_k\le k![z^k]\mathcal F(z),\qquad
 \mathcal F(z)=\exp\left(b_*\sum_{t\ge2}(24z)^t\right).
 \label{eq:flowbound}
\end{equation}
Consider a component of $t$ ordered occurrences of sizes $v_i\ge2$, and put $a=\sum_i(v_i-2)$ and $u=t+a-\ell_0$. We choose the $u$ distinct records first and then a subset for each occurrence, without ordering the records within a support. This gives at most
\begin{equation}
 \binom{s}{u}\prod_i\binom{u}{v_i}
 \le s^u\frac{u^{2t+a}}{u!\prod_i v_i!}
 \le s^u(et)^t\,t^{\ell_0}(2e^3)^a .
 \label{eq:unordered}
\end{equation}
The factors $v_i!$ remove the overcount from ordering the records within a support. Keeping them lets us take $\xi$ independent of both $q$ and the largest support size. Appendix~\ref{appendix:counting} gives the last inequality in \eqref{eq:unordered}.

The envelopes and weighted flow count cancel $s^u$ up to the factor $b\xi^a(\lambda b/s)^{\ell_0}$. Summing over $\ell_0$ costs at most two since $t\lambda b/s\le1/2$. Summing excess sizes independently costs at most $(1-2e^3\xi)^{-t}\le(4/3)^t$. The component contributes at most $b(8t)^t\le b_*24^t t!$. Partition the $k$ labelled positions into unordered components, allowing independent choices of record labels between components for an upper bound. With $m_t$ components of size $t$ there are $k!/\prod_t((t!)^{m_t}m_t!)$ partitions, proving \eqref{eq:flowbound}.

\emph{Interpolation and the unexpanded remainder.}
Put $x=\sqrt{q/b_*}/48$, so $\log\mathcal F(x)\le q/2$ and $h\le x/64$. In orders below $q$ we retain only patterns with $\ell_0<r_0$. By the weight in $M_k$, the omitted terms at each node contribute at most $\lambda^{-r_0}\mathcal F(h)\le16^{-q}$. The retained moment polynomials have degree at most $r_0-1+\lfloor(q-1)/2\rfloor<K$. Interpolation therefore evaluates them exactly at $b=1$, where only the empty word survives.

At order $q$ we leave the perturbed propagator on the left unexpanded. Apply the remainder to a unit vector and use unitarity to remove this propagator inside the norm. Cauchy--Schwarz in the colors now gives a squared product of $2q$ factors with no random propagator. These factors involve at most $2qP_*$ records, which explains the independence requirement. Integration over the time simplex gives
\[
 \|R_b\|\le h^q\sqrt{M_{2q}}/q!
 \le (2h/x)^q\sqrt{\mathcal F(x)}\le16^{-q}.
\]
Once we control the interpolation weights, these two error estimates give \eqref{eq:inter}. The circuit itself never constructs the incidence graph.

To bound the interpolation weights, use $|d_0|\le\prod_{i\ge1}(1-1/(A_0 i^2))^{-1}\le e^{4/A_0}$. With $K'=K-1$ and $j>0$ use
\[
 \prod_{\substack{1\le i\le K'\\ i\ne j}}\frac{i^2}{|j^2-i^2|}
 =\frac{2(K'!)^2}{(K'-j)!(K'+j)!}\le2,\qquad
 |d_j|\le4/(A_0j^2).
\]
Thus $\sum_j|d_j|\le1+16/A_0=1+1/(4r^2)$, as required.
\end{proof}

The bound $a\sum_j|d_j|\le1$ lets us encode $aX$ as a block for any $1/2\le a\le (1+1/(4r^2))^{-1}$. Prepare index $j$ with probability $a|d_j|$, apply its sign, propagate conditional on the coloring and undo the preparation. Split the unused probability equally between two identity branches of opposite sign. The index and seed belong to the signal. An external label controls the entire unitary or its adjoint.

The actual circuit uses $O(Q^3)$ seed bits. The finite seed changes the mean block by at most $2^{1-2Q}$ per node before interpolation, even with the overflow test. Appendix~\ref{appendix:couple} gives the construction and the comparison with the exactly uniform color law.

\subsection{Recovering the state within a fixed width}\label{sec:repair}

Recovering each group with two forward calls and one inverse call would triple the cost at every level if each call scanned the full array. The weight bound in \eqref{eq:inter} lets us keep most groups idle during the inverse call. With $r=\sqrt Q$ we can take $a=Q/(Q+1)$. For an exact block, the probabilities that a group is active in the three calls sum to
\begin{equation}
 p_1+p_2+p_3=\frac{Q+1}{2Q}+\frac1Q+\frac{Q+1}{2Q}=1+\frac2Q .
 \label{eq:fractions}
\end{equation}
Only a fraction $1/Q$ of the array is active on average in the inverse call. In each of the three successive rounds we pack the active groups, run the child circuit and undo the permutation. The gate count therefore depends on the sum of the reserved widths. Lemma~\ref{prop:three} gives the activation probabilities in \eqref{eq:fractions}, and Lemma~\ref{lem:capacity} bounds the extra width needed for fluctuations.

\Needspace{11\baselineskip}
\begin{lemma}[Clean recovery and activation probabilities]\label{prop:three}\label{lem:stable}
Let $I_0\psi=\ket{0,\psi}$, $I_0^\dagger W I_0=aX$, $1/2\le a<1$, with $W$ unitary, $\|X-U\|\le e$ and $U$ unitary. Put $t^2=1/(2a)$ and $\sigma_0^2=1-t^2$. Three controlled calls in the order $W,W^\dagger,W$ give the clean block and active-label effects
\begin{align}
 P(X)&=X(3I-X^\dagger X)/2,\label{eq:cubic}\\
 E_1&=t^2I,\qquad E_2=t^2 I-\sigma_0^2X^\dagger X,\qquad
 E_3=t^2 I+\sigma_0^2X^\dagger X(I-X^\dagger X).\label{eq:effects}
\end{align}
The joint output isometry is within $e\sqrt{3+e}$ of the clean target. Moreover $E_j\preceq(p_j+e)I$, where $p_1=p_3=1/(2a)$ and $p_2=(1-a)/a$.
\end{lemma}

\begin{proof}
Figure~\ref{fig:recovery} shows the circuit for one group. We use three orthogonal labels $c,i,o$. The controlled call $\widehat W$ applies $W$ on label $c$ and acts as the identity on the other two. The input and target use different idle labels, so only the active parts contribute to their overlap. Write
\[
 I_{\rm in}=(t\ket c+\sigma_0\ket i)I_0,\qquad B=(t\ket c+\sigma_0\ket o)I_0,
 \qquad A_1=\widehat W I_{\rm in}.
\]
The first gate prepares the label of $I_{\rm in}$ and the last undoes that of $B$. Only $c$ contributes to $B^\dagger A_1=at^2X=X/2$. One step of oblivious amplitude amplification~\cite{berry2015simulating} yields
\[
 A_1\xrightarrow{I-2BB^\dagger} A_1-BX
 \xrightarrow{2A_1A_1^\dagger-I} A_1(I-X^\dagger X)+BX .
\]
The second reflection is implemented by the inverse call, an input reflection and the last forward call. Projecting with $B^\dagger$ after this sequence gives \eqref{eq:cubic}. For the active projector $\Pi$,
\[
 A_1^\dagger\Pi A_1=B^\dagger\Pi B=t^2 I,\qquad B^\dagger\Pi A_1=X/2 .
\]
Taking the active squared norm of each displayed map gives \eqref{eq:effects}, since $\widehat W$ preserves the label. Eigenvalues of $X^\dagger X$ have the form $x^2$ with $|x-1|\le e$. Excess activation is possible only for $x<1$, and is then at most $\sigma_0^2(1-x^2)\le e$.

Undo the output embedding. With $K=U^\dagger X-I$, the squared error including every signal is
\[
 2I-U^\dagger P(X)-P(X)^\dagger U
 =K^\dagger K+\tfrac12[K(X^\dagger X-I)+(X^\dagger X-I)K^\dagger].
\]
Since $\|K\|\le e$ and $\|X^\dagger X-I\|\le 2e+e^2$, the norm of this operator is at most $e^2(3+e)$. Taking a square root gives the joint error, which vanishes when $X=U$.
\end{proof}

At $a=1/2$ all three calls use the full width. This is affordable at a leaf and at the single outer partition. Repeating it at every level of a depth-$d$ tree would cost a factor $3^d$.

\paragraph{Packing disjoint calls.}
The circuit must reserve space for disjoint groups before it knows which groups are active. For groups with the same $a$, we compute the total active width coherently, bypass the entire call on overflow and undo the comparison before the next reflection. The groups may be entangled, so we need a bound that allows correlated activations. Here $h_i$ and $h$ denote error bounds.

\Needspace{11\baselineskip}
\begin{lemma}[Width needed for simultaneous recovery]\label{lem:capacity}
Apply Lemma~\ref{prop:three} on disjoint groups of widths $w_i$ with common amplitude $a$ and ideal activation fractions $p_j$. Allow entangled input and bypass a round if its active width exceeds capacity. Let $\sum_i w_i\le S$, $w_i\le w$ and $h_i=\|X_i-U_i\|\le h<\delta$. For the three rounds reserve
\begin{equation}
 S_j=\min\{S,\lceil(p_j+\delta)S\rceil\}.\label{eq:cap}
\end{equation}
The clean isometry error is at most
\begin{equation}
 6\exp[-(\delta-h)^2 S/w]+\sum_i h_i\sqrt{3+h_i}.
 \label{eq:stablebudget}
\end{equation}
\end{lemma}

\begin{proof}
First run the three-round circuits without packing or a cap on the active width. At round $j$ the exponential moment of the active width equals the expectation of
$\bigotimes_i[I+(\exp(\lambda w_i)-1)E_{ij}]$ on the original input. For $\lambda>0$ Lemma~\ref{prop:three} bounds each factor by a scalar multiple of the identity. The product bound is the moment for independent Bernoulli variables of mean $\min(1,p_j+h)$ with the same weights. This operator comparison holds for entangled inputs and requires no independence of the actual labels.

The log moment of each centered weighted Bernoulli variable has zero initial slope and second derivative at most $w_i^2/4$. Since $\sum w_i^2\le wS$, optimizing the exponential Markov bound gives an overflow probability at most $\exp[-2(\delta-h)^2 S/w]$. Bypassing the call changes the state only on that branch. Its amplitude is the square root of the probability, and the two unitaries differ in norm by at most two. Summing over the three rounds gives the first term in \eqref{eq:stablebudget}. Replacing the individual recovery circuits by their ideal isometries one at a time gives the second.
\end{proof}

\Needspace{18\baselineskip}
\subsection{Compiling the partition tree}\label{sec:tree}
The ratio $S/w$ in \eqref{eq:stablebudget} measures the array width in units of the largest group. Each split reduces the largest group by a greater factor than it reduces the smallest reserved width in \eqref{eq:cap}. We can therefore apply Lemma~\ref{lem:capacity} at successive levels. The construction now needs only a normalization bound on each support and a circuit for small groups. It applies to generators with no kinetic or Coulomb term.

\begin{theorem}[Gate count for recursively partitioned evolution]\label{thm:tree}
Consider a time-dependent generator on $N$ records in $s=2N$ slots. For each support of size $v$, suppose the sum of its terms is Hermitian and admits a block encoding with normalization at most $s^{1-v}\xi^{v-2}$ for $2\le v\le Q+1$ and $0<\xi\le1/256$ as in \eqref{eq:dense}. Suppose the data and constants for each local term travel with its records. Assume a uniform solver for each $\poly(J)$-size leaf, including inherited rescalings and time intervals, with clean controlled evolution in both directions to error $2^{-\Omega(Q)}$ in $\poly(J)$ gates and scratch bits. For $\log(2N+\tau)=O(J)$, normalized duration $\tau$ can be simulated to error $2^{-\Omega(Q)}$ with
\begin{equation}
 O(N(1+\tau)\poly(J))\text{ gates},\qquad O(N\poly(J))\text{ work bits}.
 \label{eq:tree}
\end{equation}
The depth is $O((1+\tau)3^{1+\log_B(2N)}\poly(J))$ for $B=32Q$.
\end{theorem}

\begin{proof}
We use a common time step throughout the partition tree. To bound the total gate count, we will show that the sum of the widths reserved at any one level stays linear in $N$.

\paragraph{Choice of parameters.}
We apply Lemma~\ref{lem:color} at each level with $q=Q$, $r=\sqrt Q$, $H_0=64Q$ and $B=32Q$. Then $K=\lfloor(Q-1)/2\rfloor+\lceil5Q/4\rceil$, $b_*=\Theta(Q^4)$, and a normalized step of order $Q^{-3/2}$ suffices. Every descendant evolves over the same step. We use amplitude $a=Q/(Q+1)$ for the recovery at every internal node.

\paragraph{Bounding the load of each color.}
Along one branch let $f$ be the product of the preceding color counts. A node has nominal load $R=N/f$ and $\lfloor2R\rfloor$ slots. A split into $b$ colors gives each child $\lfloor2R/b\rfloor$ slots, leaving the remainder idle. A support of size $v$ inherits factor $f^{v-1}$, so \eqref{eq:dense} holds with the new width. Stop at $R<64Qb_*$. Leaves have fewer than $128Qb_*=O(Q^5)$ slots and the depth is at most $1+\log_B(2N)$.

Reject a coloring if any child exceeds $R'+8\sqrt{QR'}$, with $R'=R/b\ge64Q$. This fits the child. Condition on the parent layout and use a fresh seed for each partition. Under the comparison law $C^*$ of Appendix~\ref{appendix:couple}, a child load $X$ has mean $\mu\le R'+8\sqrt{QR'/b}\le R'+\sqrt{QR'}$ since $b\ge64$. Its centered moment of order $2Q$ agrees with that of an independent binomial load $Y$ because each monomial uses at most $2Q$ sites. For $\theta=\sqrt{Q/R'}\le1/8$,
\[
 \EE e^{\pm\theta(Y-\mu)}\le e^{\mu\theta^2}\le e^{9Q/8},
 \qquad \Pr(X>R'+8\sqrt{QR'})
 \le \frac{2(2Q)!\,e^{9Q/8}}{(7Q)^{2Q}}
 \le 2(4e^{9/8}/49)^Q .
\]
The tail follows by bounding the even moment with the two exponential series and applying Markov's inequality. A union bound over $b\le b_*$ colors retains exponential decay. Replacing a rejected unitary by identity costs at most twice this rejection probability in the average. Equation~\eqref{eq:seed} transfers the capped block to the actual seed, giving error $2^{-\Omega(Q)}$ with exact children.

\paragraph{Allocating space to active groups.}
For the first three levels keep all $2N$ slots at each call, a factor of at most $27$. Below them, for an array of compiled width $S$, the largest possible internal item has width $w$ satisfying
\begin{equation}
 S/w\ge Q^3.\label{eq:invariant}
\end{equation}
Indeed, initially $w\le2N/B^3$. Handle leaves once and apply Lemma~\ref{lem:capacity} to internal nodes with $\delta=1/Q$. For a nonempty internal batch $S\ge Q^3$. Using \eqref{eq:fractions} and rounding in \eqref{eq:cap} gives
\[
 \sum_j S_j\le(1+5/Q)S+3\le(1+6/Q)S .
\]
Even the smallest array has $S_j\ge S/Q$. A child width is at most $w/B$, so $S_j/(w/B)\ge(B/Q)(S/w)$. This proves \eqref{eq:invariant} by induction. A batch with no internal groups ends at its leaves. The capacities include unused slots and are fixed across all coherent branches.

\paragraph{Implementing a call.}
Assign each interval a start address, capacity, scale and validity mask. Reversible sorting and segmented prefix sums compute ranks by interval and color, or by whole active interval for packing. Match unused destinations to unused sources by rank. Store the swap decisions, move the payload with its signals, call the circuit of the reserved size and scatter the records back.

The active label and the keys needed to undo the swaps stay outside the child circuit. An inverse call may receive an arbitrary interpolation index and color seed, so we recompute the layout on each call. Unused codes and rejected branches disable descendants. We uncompute the layout from the unchanged keys before rotating any labels. All calls in a stage run in the same direction.

A batch can contain leaves of different lengths. For each size class $c<w_{\rm leaf}\le2c$, a leaf fits into three consecutive cells of $c$ slots. Three passes suffice at that scale. Appendix~\ref{appendix:tiles} gives the reversible schedule, with $O(SW_{\max}\poly(J))$ gates for maximum leaf length $W_{\max}=O(Q^5)$. Thus leaves contribute $S\poly(J)$ gates per batch even in a superposition of layouts.

\paragraph{Total cost.}
A bitonic network uses $O(S\log^2(2S))$ comparators. Prefix operations and reversible distribution of computational basis controls have polylogarithmic depth. Thus the gate recurrence for remaining depth $d$ is
\begin{equation}
 G_d(S)\le S\poly(J)+\sum_{j=1}^3G_{d-1}(S_j),\qquad
 G_0(S)\le S\poly(J).\label{eq:cost}
\end{equation}
The first three levels increase the total width by at most $27$. Since $d=O(J)$ and $Q=\Theta(J)$, the total width at any subsequent level is at most $27(2N)(1+6/Q)^d=O(N)$. Summing \eqref{eq:cost} over levels costs $N\poly(J)$ gates per step. There are $O((1+\tau)\poly(J))$ steps, giving \eqref{eq:tree}. The calls reuse the same stack, so the workspace bound has no factor of $1+\tau$. The three calls run in sequence at each level, giving the factor $3^{1+\log_B(2N)}$ in the depth.

\paragraph{Error recurrence.}
Let $E_d$ be the worst joint vector error for a batch with $d$ levels remaining. Take the supremum over allowed layouts, both directions of evolution and inputs entangled with a reference. Only the scratch of this batch and its descendants must start in zero. The interpolation index, seed, active label and routing transcript of the parent can be in superposition.

Replace the child batches by their ideal actions in chronological order. Consider the replacement of the inverse call. The first forward call is already exact, so the inverse call receives clean scratch qubits even when the parent's signal is in superposition. The last forward call is still the actual circuit and preserves the norm of the error. During each query the routing keys $\lambda$ remain fixed until we undo the routing. On an input $\sum_\lambda\ket{\lambda}\psi_\lambda$ the squared replacement error is therefore at most
$\sum_\lambda E_{d-1}^2\|\psi_\lambda\|^2$. Both circuits bypass rejected keys. Undoing the routing and applying the remaining reflections preserves the vector bound even when the reflections mix labels. For a unitary target $V$ and its implementation $C$, the inverse call obeys the same bound since
\[
 \|C^\dagger\ket{0,\psi}-\ket{0,V^\dagger\psi}\|
 =\|\ket{0,\psi}-C\ket{0,V^\dagger\psi}\|.
\]

Now take all children to be ideal. Let $\eta=\poly(J)e^{-c_0Q}$ bound each local block or leaf error, including extrapolation, seed rounding and load rejection, for some $c_0>0$. For sufficiently large $Q$, $\eta\le1/(2Q)$. Below the first three levels \eqref{eq:invariant} gives $(1/Q-\eta)^2 S/w\ge Q/4$. Lemma~\ref{lem:capacity} compares the capped circuit with the uncapped prefix. Summing the local errors over at most $2N$ groups gives, for a constant $C_1$,
\begin{equation}
 E_0\le C_1N\eta,\qquad E_d\le 3E_{d-1}+C_1N\eta+6e^{-Q/4}.
 \label{eq:batch-error}
\end{equation}
The first three levels incur no capacity error. Since $E_{d-1}$ already covers the entire child batch, only the sum of local errors carries a factor of $N$. Iterating the recurrence and summing over all steps bounds the error by
$O((1+\tau)\poly(J)3^d(N\eta+e^{-Q/4}))$.
As $d\le1+\log_B(2N)$ and $\log(2N+\tau)=O(J)$, a sufficiently large constant in $Q=\Theta(J)$ gives $2^{-\Omega(Q)}$.
\end{proof}

For the Coulomb Hamiltonian, Appendix~\ref{sec:leaf} supplies both the support bound and the leaf circuit. Substituting \eqref{eq:tau} in \eqref{eq:tree} gives $\wt(n)$ gates and $\wt(n)$ work qubits when $\Lambda\ge n$ and $T=n^{-2}$. Appendix~\ref{appendix:spin} gives a second application of Theorem~\ref{thm:tree} to a spin model. Appendix~\ref{appendix:workspace} reduces the workspace by using exchange symmetry.
\Needspace{11\baselineskip}
\section{Workspace bounds and the proof of Theorem~\ref{thm:main}}\label{appendix:workspace}

Section~\ref{sec:space} gives the extraction circuit in Fig.~\ref{fig:borrow}. Here we show why a pair can be reused after participating in another group, count the qubits available for routing and complete the proof of Theorem~\ref{thm:main}.

\subsection{Extracting clean qubits from input registers}\label{sec:radix}

We keep each of the specified disjoint pairs together in the outer partition. Exchange of the two complete momentum and spin records commutes with the spin-independent Hamiltonian. We first quantify the effect of an imperfect input.

\Needspace{6\baselineskip}
For an imperfect input $\psi$ within vector distance $\delta$ of a promised unit vector $\phi$, the circuit $\mathcal C$ with ideal target $W$ obeys
\[
 \|\mathcal C\ket{0,\psi}-\ket{0,W\psi}\|
 \le \|\psi-\phi\|+\eps+\|W(\phi-\psi)\|\le\eps+2\delta .
\]
The entire circuit is unitary, including the steps that undo the extraction, so we count the preparation error only once.

\paragraph{Preservation of pair antisymmetry.}
A pair active in one color may supply a clean qubit for the next. We therefore need antisymmetry to survive each ideal color evolution. For an exchange $P$ within a packed pair, $PAP^\dagger=A$ and $Pv_eP^\dagger=v_{Pe}$, with the source index and charge fixed. The gap multiplier respects this exchange, and conjugation preserves the covariance of a commutator. Induction on the coupling degree gives the same identity for every retained family.

Now group the supports by their images after packing. The supports $e,Pe$ have the same image and hence the same color test and weight. Their sum commutes with $P$ even when the individual terms do not. Thus every exact outer color propagator and its inverse preserve the negative exchange eigenspace. The error analysis uses this property only after a complete ideal color evolution or its inverse.

Let $N'$ count the packed records including sources. A size-$v$ group has at most $3^v$ preimages of size at least $v$. Use $\xi/16$ in the original envelope and stretch normalized duration by $32$. Then
\[
 \frac{3^v}{32}(2N)^{1-v}(\xi/16)^{v-2}\le(4N')^{1-v}\xi^{v-2}
 \quad(v\ge2).
\]
Ternary choices on each pair can be sampled independently with padding.

\paragraph{Interactions within one packed pair.}
Packing places both electrons of a pair in one record. We must keep their mutual interaction, which now has singleton support. Before packing, \eqref{eq:dense} bounds its normalization by $O(1/N)$ because the support contains exactly two records. This bound also covers higher orders on the same support.

To extend Theorem~\ref{thm:tree} to these terms, allow a block of normalization at most $c_1'$ on each singleton, for a fixed constant $c_1'$. Every coloring retains it with multiplier $b^0=1$. Its centered coefficient in Lemma~\ref{lem:color} vanishes, so it stays in the uncolored propagator even if it fails to commute with other terms. No split increases its weight. At a leaf we include $v=1$ in the support sampler of Appendix~\ref{sec:leaf}. The normalization before polynomial padding is at most
\[
 2s c_1'+\sum_{v\ge2}(2s)^v s^{1-v}\xi^{v-2}
 \le 2s c_1'+\frac{4s}{1-2\xi}=O(s).
\]
The load and recovery estimates depend on group widths and block errors, so their bounds still apply.

\paragraph{Clean qubits from binary redundancy.}
Fix any constant $c>0$. If the binary redundancy per record satisfies $\sigma=3(\lceil\log_2(2m+1)\rceil-\log_2(2m+1))\ge J^{-c}$, we can attain the full-table gate bound of Theorem~\ref{thm:main} on all valid labelled inputs with only $\poly(J)$ work qubits.
With $d_m=2m+1$, $w=\lceil\log_2 d_m\rceil$, a group of $r$ valid records can supply one bit from the coordinates precisely when $d_m^{3r}\le2^{3rw-1}$. Necessity follows by dimension at fixed spin. Rank the shifted coordinates in radix $d_m$ into $3rw$ fresh bits. XOR the recovered digits into the original fields by repeated division and swap the registers, uncomputing arithmetic. The top rank bit is zero. Total XOR functions on invalid inputs complete the circuit to a unitary. The smallest $r$ is $\lceil1/\sigma\rceil$, found by integer comparison. With $\sigma\ge J^{-c}$ each group takes $\poly(J)$ operations. Here $N'=N$, no pairs are packed, and the same constant slack suffices. Validity follows from the killed shifts. At $m=2^j$, $j\ge1$, one record suffices. A prescribed cutoff cannot be changed to obtain this property.

\subsection{Routing a color without a second array}\label{sec:routing}
Both constructions supply $\Omega(n/J^c)$ clean bits from a fixed idle fraction, with $c=0$ for pairs. If a slot of the inner solver uses $O(J^{c_1})$ qubits, apply Lemma~\ref{lem:color} with $B_{\rm out}=\lceil J^{c_1+c+4}\rceil$, $r=1$, $q=Q$, $H_0=64Q$. Use $a=1/2$ for the outer block. Denote the largest color counts in the two applications of the lemma by $b_{*,{\rm out}}$ and $b_{*,{\rm in}}$. Choose a common normalized step no larger than
\[
 \frac{1}{3072}\min\{\sqrt{Q/b_{*,{\rm out}}},\sqrt{Q/b_{*,{\rm in}}}\}.
\]
Taking the step at this scale still costs only $\poly(J)$ steps per normalized unit. In the outer partition write $b_*=b_{*,{\rm out}}$. For $N'<64Qb_*$ use direct scans, since then $n=\poly(J)$. Otherwise cap a color at $u=\lfloor2N'/b\rfloor$. Its inner solver with $2u$ slots meets \eqref{eq:dense} because $2u\le4N'/b$ and rescaling multiplies each term by $b^{v-1}$.

Use the coloring circuit of Appendix~\ref{appendix:couple} with $s=4N'$. The same load estimate as in Theorem~\ref{thm:tree} applies with $R'=N'/b$ and $\mu=R'$. Since $R'+8\sqrt{QR'}\le 2R'$, the probability of exceeding $u$ is exponentially small in $Q$ under the comparison law. Reject the whole coloring on overflow and use \eqref{eq:seed} for the resulting block.

Process one color at a time. A stable in-place partition moves its records to the front of the paired and single arrays separately. It uses $O(N)$ scanned positions per recursion level and $\poly(J)$ scratch bits (Appendix~\ref{appendix:permutation}). We charge these scans anew for every color.

At most $u$ records of each type are active. The last half of the pair array, or of the labelled array for radix compression, supplies the $O(uJ^{c_1})=o(n/J^c)$ required bits. Swap the active prefix into the compact table. Stream classical sources in chunks of $u$, sorting each temporary chunk by selection status and XORing its selected entries at offsets computed from previous counts. Undo each temporary sort. Once the inner solver has finished, unload the sources and swap the active records back. Reverse the extraction circuit on the idle records before undoing the partition. The next color can now use the same work qubits.

Since the selection keys are independent of the evolving momenta, the outer call acts as a direct sum over layouts even for a superposition of signals. Every ideal color evolution and its inverse preserve the conditions for extracting clean qubits. We can therefore replace successive calls in order as in Theorem~\ref{thm:tree}. Both the number of colors and the number of source chunks are polynomial in $J$.

\Needspace{10\baselineskip}
\subsection{Proof of the main theorem}\label{sec:main-proof}\label{sec:precision}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first combine the duration estimate of Appendix~\ref{appendix:energy} with Theorem~\ref{thm:tree} for arbitrary labelled inputs. We use antisymmetry only to extract clean qubits from idle pairs.

\paragraph{Choice of parameters.}
Choose $Q$ as in Appendix~\ref{sec:window}, the least power of four above $C_{\rm err}J$. For $\Lambda\le n$ the interaction picture of $A$ gives a normalized duration of $\wt(Tn\Lambda)$. For $\Lambda>n$ take $D=N\poly(J)$ as in Appendix~\ref{sec:leaf}. Each change of frame takes one unit of normalized time, and the evolution between them takes $TD^2$ units. Both choices give \eqref{eq:tau} when $\Lambda$ is within a constant factor of $n$.

\paragraph{Error analysis.}
Rounding can move a transition across the threshold $D^2$, so the retained paths may change discontinuously. We construct the frame for a single rounded Hamiltonian $\widehat H$, with the same positive kinetic prefactor in every gap test and phase. This lets us compare the physical propagators directly. For rounded time $\widehat T$, Duhamel's inequality gives
\[
 \big\|e^{-\ii TH}-e^{-\ii\widehat T\widehat H}\big\|
 \le T\|H-\widehat H\|+|T-\widehat T|\,\|\widehat H\|.
\]
Write $\kappa=2\pi^2/\ell^2$ and $u_0=1/\ell$. The absolute row and column sums in \eqref{eq:H} bound the right-hand side by
\[
 CT\big[nm^2|\delta\kappa|+n^2m|\delta u_0|
       +n^2\Lambda(\delta_Z+m\delta_y)\big]
       +C(nm^2+n^2m)|\delta T|,
\]
where $\delta_Z$ and $\delta_y$ are the largest errors in a split charge and a fractional coordinate, respectively. If $\ell>C(1+T)(nm^2+n^2m)/\eps$, the same estimate lets us use the identity. Otherwise $O(J)$ bits suffice to keep the rounding error below $\eps/4$.

At high cutoff the frame truncation contributes at most $\widehat T\|E_{\rm rem}\|\le 2^{-\Omega(Q)}$ by Appendix~\ref{sec:leaf}. At low cutoff this error vanishes.

For the full table, summing \eqref{eq:batch-error} over the tree and all time steps gives a simulation error of $2^{-\Omega(Q)}$, including the leaves. When using idle registers for workspace, we process $\poly(J)$ colors per outer step and make three calls for recovery. Lemma~\ref{lem:color}, the load estimate in Appendix~\ref{sec:routing} and Lemma~\ref{prop:three} give the same bound per outer step. For direct scans it holds per subinterval by Appendix~\ref{sec:leaf}. Since $\log(2N+\tau)=O(J)$, taking $C_{\rm err}$ sufficiently large keeps the accumulated simulation error and the frame truncation error each below $\eps/4$.

To see why extracting clean qubits adds no further error term, consider a pair active in one color and idle in the next. When we replace the next call, all earlier color evolutions have already been replaced by their ideal actions. These preserve pair antisymmetry, or the validity of the momentum codes for radix compression, by Appendix~\ref{sec:radix}. The later gates are unitary and preserve the norm of the error.

We reserve the last $\eps/4$ for arithmetic and gate synthesis. All loops have bounds polynomial in $N$, $1+\tau$ and $J$, so $G=\exp(O(J))$ bounds the gate count before synthesis. With $b=\lceil\log_2(8G/\eps)\rceil=O(J)$ bits we allow $2^{-b}$ each for evaluating and synthesizing a rotation. We again bound each replacement on its ideal input. For a rotation with amplitudes $\sqrt p$ and $\sqrt{1-p}$, rounding $p$ to $2b+2$ fractional bits changes each amplitude by at most $2^{-b-1}$, since $|\sqrt p-\sqrt{p'}|\le\sqrt{|p-p'|}$. The rotation error is then below $2^{-b}$ in operator norm.

Before forming prefix ratios of interpolation weights, we clear denominators and test exactly for zero, using a fixed unitary completion on those branches. We take reciprocals only on accepted bands and reduce phases modulo $2\pi$. The implementation error is at most $2G2^{-b}\le\eps/4$. Adding the four contributions proves \eqref{eq:task} on the data, all work qubits and any reference system.

\paragraph{Gate complexity.}
Including the split sources, we have $N=\Theta(n)$ records. Appendix~\ref{sec:leaf} gives the support bound \eqref{eq:dense} from Lemma~\ref{lem:path} and constructs the leaf circuit required by Theorem~\ref{thm:tree}. Substituting the duration \eqref{eq:tau} into \eqref{eq:tree}, we obtain the full-table gate count
\[
 O\!\left(N(1+\tau)\poly(J)\right)
  =O\!\left([n+Tn^2\min\{n,\Lambda\}]\,\polylog\frac{nM(1+T)}{\eps}\right).
\]
Here $J=\Theta(\log(nM(1+T)/\eps))$ by Appendix~\ref{appendix:overview}. The count includes loading the sources and applying the final kinetic phase. Direct scans treat the entire array as one leaf. Each of the $O(N(1+\tau)\poly(J))$ calls scans all $N$ records at a cost of $O(N\poly(J))$ gates, giving the second gate bound in Theorem~\ref{thm:main}.

When processing the outer colors in sequence, we allocate $2u$ slots to each color. These widths sum to at most $4N'$ by the choice of $u$. Theorem~\ref{thm:tree}, with the singleton terms of Appendix~\ref{sec:radix}, thus gives $\wt(n)$ gates for the inner simulations in one step. Even a sparsely occupied color requires a scan of the entire array. Partitioning the records and moving the sources in and out cost $\wt(n)$ gates per color (Table~\ref{tab:operation-costs}). Since there are $\poly(J)$ colors and $\poly(J)$ steps per normalized unit even at the smaller common step size, the gate bound is unchanged.

\paragraph{Workspace and circuit depth.}
The full table uses $\wt(n)$ work qubits. For fermionic inputs the idle pairs supply the $O(uJ^{c_1})$ bits needed by one active color. We undo the extraction before processing the next color, so only $\poly(J)$ additional qubits are needed. The same argument works for $\Omega(n)$ specified disjoint antisymmetric pairs. On arbitrary valid inputs with $\sigma\ge J^{-c}$ we obtain the bits by radix compression. Direct scans also use $\poly(J)$ work qubits. We use them when $N'<64Qb_{*,{\rm out}}$, since then $n=\poly(J)$ and the additional gate factor of $n$ is polylogarithmic.

The three calls at each level run in sequence. Substituting $B=32Q$ and $Q=\Theta(J)$ in Theorem~\ref{thm:tree} gives the depth of the full-table circuit with parallel array operations,
\[
 \wt\!\left((1+\tau)3^{1+\log_B(2N)}\right)
 =\wt\!\left((1+Tn\min\{n,\Lambda\})
      \exp\left[O\!\left(\frac{\log(2n)}{\log J}\right)\right]\right).
\]
In all three implementations the serial depth is at most the gate count. The fixed networks and counters generate the circuit with $\poly(J)$ classical work per gate and $\poly(J)$ space beyond the source list. No memory oracle is required.
\end{proof}

\paragraph{Gate synthesis.}
We decompose each elementary gate into $O(1)$ CNOTs and one-qubit rotations, retaining relative phases on the controls and implementing global phases by a $Z$ rotation on a clean ancilla. Solovay--Kitaev synthesis~\cite{dawson2006solovay} uses $\poly(b)$ gates per rotation. With up to two reusable clean ancillas, Ref.~\cite{kliuchnikov2013asymptotically} gives $O(b)$ Clifford+$T$ gates per rotation and hence a $T$ count of $O(GJ)$. The same error estimate covers residual leakage.
\Needspace{12\baselineskip}
\section{Prescribed returns and unequal spacings}\label{sec:lower}

We first prove Theorem~\ref{thm:cuts} for a range of uniform spacings. Appendix~\ref{sec:spacing} then considers unequal spacings.

Suppose a single unitary circuit must return the state to the original $n$ records at physical times $t_j=jh$, $1\le j\le K_{\rm out}$, with spacing $h>0$ and $T=K_{\rm out}h$. Fix either the physical propagator $e^{-\ii tH}$ or the interaction-picture propagator $U(t)=e^{\ii tA}e^{-\ii tH}$ throughout. The circuit must work for every pure fermionic input without intermediate measurements or fresh inputs. At each return the reduced state on the original records must be within trace distance $\eps$ of the target state. We use half the trace norm of the difference and allow the work qubits to remain entangled with the records.

Two time scales determine where the bounds meet. An interval of length $h_{\rm det}$ suffices to detect a change in orbital coherence on a suitable input. For intervals of length at most $h_{\rm alg}$, Theorem~\ref{thm:main} gives a simulation with $\wt(n)$ gates. These scales are
\begin{equation}
 h_{\rm det}=\max\{ n^{-7/6}/\Lambda,\ n^{-8/3}\},
 \qquad h_{\rm alg}=\frac{1}{n\min\{n,\Lambda\}}.
 \label{eq:two-clocks}
\end{equation}
For the lower bound we assume at most half filling, $n\le gM/2$, so the test can use unoccupied orbitals. We take $n_0$ sufficiently large and restrict the spacing to $h\le c\ell/n$ for a sufficiently small constant $c>0$.

\begin{generalreturns}[General form]
Let $n_0\le n\le gM/2$, $0<h\le c\ell/n$ for sufficiently small $c$, and $T=K_{\rm out}h$. For $h_{\rm det}\le h\le h_{\rm alg}$ and sufficiently small fixed error, the gate complexity of prescribed returns is $\widetilde\Theta(nK_{\rm out})$.

More generally, for $h\ge h_{\rm det}$ each interval requires at least $n/4$ gates regardless of workspace, provided $\eps$ is below a positive constant depending only on the model. For all allowed $h$ and $0<\eps<1/2$, we can achieve the joint error guarantee of \eqref{eq:task} for the chosen propagator at every return with polylogarithmic workspace and
\begin{equation}
 \wt\!\left(n(K_{\rm out}+Tn\min\{n,\Lambda\})\right)
 \label{eq:phasecost}
\end{equation}
gates in total. The logarithmic factors may depend on $K_{\rm out}$.
\end{generalreturns}

The matching range is nonempty since $m=\Omega(n^{1/3})$ and $\ell\ge1$ imply $h_{\rm alg}=o(\ell/n)$ and $h_{\rm det}/h_{\rm alg}\le n^{-1/6}$. At $h=h_{\rm alg}$, substituting $K_{\rm out}=T/h_{\rm alg}$ gives $\widetilde\Theta(Tn^2\min\{n,\Lambda\})$ gates. For $\Lambda\ge n$ this spacing is $1/n^2$, giving Theorem~\ref{thm:cuts}.

\paragraph{Proof strategy.}
Consider one interval between returns. Records left untouched have the same joint reduced state at both ends, even if they are entangled with the work qubits. We seek a Slater determinant whose evolution is detectable on any subset of at least half the records. For each of a family of occupied momentum packets, we put an empty packet nearby. A small transfer creates coherence within each pair. Exchange between different pairs requires a much larger transfer, so its Coulomb weight is small.

Appendix~\ref{sec:subset} gives the test on a subset of records. Appendix~\ref{f-sec:cond} bounds the error of the first-order response, and Appendix~\ref{f-sec:pack} constructs the input for the test. Appendix~\ref{sec:spacing} proves the upper bound.

Sparse-oracle lower bounds count queries~\cite{berry2007efficient}. Haah et al.~\cite{haah2023quantum} bound the worst-case gate count over time-dependent local lattice Hamiltonians. Here we count gates for a fixed Coulomb Hamiltonian.

Throughout this appendix assume $h\le c\ell/n$ and $n_0\le n\le gM/2$. Write $a(p)=2\pi^2|p|^2/\ell^2$ for the one-electron kinetic energy and $\dG(o)=\sum_i o_i$ for the sum of a one-electron observable over all records. We choose the orbital observable so that the expectation of this sum changes by an amount of order
\begin{equation}
 \mathcal S=\min\{n,\ n^{5/3}h\Lambda,\ n^{11/6}\sqrt h\}.
 \label{f-eq:s}
\end{equation}
The three terms reflect occupation saturation, finite bandwidth and kinetic dephasing. The condition $\mathcal S\ge\sqrt n$ is equivalent to $h\ge h_{\rm det}$. This suffices for detection at fixed error. If the required error decreases with $n$, the same test can detect shorter intervals.

\subsection{A subsystem test}\label{sec:subset}
Suppose for now that we can find a Slater determinant $\Phi$ and a Hermitian one-particle contraction $o$ with the following properties. The observable $\mathcal O=\dG(o)$ has zero mean in every freely evolved copy of $\Phi$, and on the antisymmetric space
\begin{equation}
 \langle \mathcal O\rangle_{U(h)\Phi}\ge c_4\mathcal S,\qquad
 \|U(h)^\dagger \mathcal O U(h)-\mathcal O\|\le C \mathcal S .
 \label{eq:signed}
\end{equation}
The first bound separates the means at the two endpoints. To turn this separation into a distinguishability estimate, we use the second bound to control the spread of the outcomes.

For any one-body Hermitian contraction $o_0$ the variance of $\dG(o_0)$ in a Slater determinant with occupied projector $P$ is
$\tr(P o_0(I-P)o_0)\le n$, since acting on the determinant leaves only its mean and mutually orthogonal single substitutions. It follows that $\|\mathcal O U(h)\Phi\|\le \sqrt n+C\mathcal S$.

In the laboratory frame take $o'=e^{-\ii h a}o e^{\ii h a}$ at both ends. This reproduces the final statistics above. The free-rotation hypothesis gives zero initial mean, and the initial variance is at most $n$. For an interaction-picture interval starting at $t$, the propagator is $e^{\ii t A}U(h)e^{-\ii t A}$. Rotate both the determinant and $o$ by the corresponding free unitary.

For a set $\mathcal U$ of $k$ records put $\mathcal O'=\dG(o')$ and $\mathcal O'_{\mathcal U}=\sum_{i\in\mathcal U} o'_i$. At either ideal end the density operator is permutation invariant. Expanding the square into diagonal and off-diagonal terms gives exactly
\begin{align}
 \langle \mathcal O'_{\mathcal U}\rangle&=(k/n)\langle \mathcal O'\rangle,\nonumber\\
 \langle (\mathcal O'_{\mathcal U})^2\rangle &=
 \frac{k(k-1)}{n(n-1)}\langle (\mathcal O')^2\rangle+
 \frac{k(n-k)}{n(n-1)}\left\langle\sum_i(o'_i)^2\right\rangle .
 \label{eq:sample}
\end{align}
The last term is at most $k$, and $k(k-1)/(n(n-1))\le(k/n)^2$. Hence the means differ by at least $c_4 k \mathcal S/n$, while the second moments sum to at most $C'(k+k^2{\mathcal S}^2/n^2)$. For two outcome distributions $p,r$ on real values $z$, Cauchy--Schwarz relates these quantities to their total variation distance,
\[
 \left|\sum_z z(p_z-r_z)\right|^2
 \le 2\,{\rm TV}(p,r)\sum_z z^2(p_z+r_z).
\]
Measuring $\mathcal O'_{\mathcal U}$ on the $k$ labelled records thus gives outcome distributions whose total variation distance is at least $c^\prime k {\mathcal S}^2/(n^2+k {\mathcal S}^2)$.

\paragraph{Consequence for a circuit.}
The ideal evolution maps the fermionic sector onto itself. For each interval we can therefore choose a time-zero input that gives the testing determinant at its start, freely rotated if necessary. The gate sequence fixes which records are touched independently of this choice. Since the intervals share no gates, their lower bounds add.

If the circuit leaves $k$ records untouched, their actual marginal is unchanged. The two ideal measurement distributions must then lie within $2\eps$ of each other in total variation. Thus $c^\prime k {\mathcal S}^2/(n^2+k {\mathcal S}^2)\le2\eps$. For $\eps<c^\prime/4$ we obtain
\begin{equation}
 k\le C\eps n^2/{\mathcal S}^2,\qquad
 G_{\rm interval}\ge\tfrac12(n-C\eps n^2/{\mathcal S}^2)_+ .
 \label{eq:untouched}
\end{equation}
For $h\ge h_{\rm det}$ we have $\mathcal S^2\ge n$. At sufficiently small fixed error, at least half the records must be touched. A gate can touch at most two, so each interval requires at least $n/4$ gates. At $h=h_{\rm alg}$, \eqref{eq:two-clocks} gives $\mathcal S\ge n^{2/3}$. Thus at most $O(\eps n^{2/3})$ records can remain untouched, and the gate floor rises to $n/2-O(\eps n^{2/3})$.

\paragraph{Accuracy and shorter intervals.}
For $\eps<c^\prime/4$, \eqref{eq:untouched} gives the same $n/4$ bound whenever $\mathcal S^2\ge 2C\eps n$. If $2C\eps\le1$, substituting \eqref{f-eq:s} gives
\begin{equation}
 h\ge\max\left\{\sqrt{2C\eps}\,n^{-7/6}/\Lambda,\;2C\eps\,n^{-8/3}\right\}.
 \label{eq:accuracy-spacing}
\end{equation}
For example, let $T=1$, $\Lambda=n$, $\eps=1/n$ and $K_{\rm out}=\lceil n^{5/2}\rceil$. The threshold is $O(n^{-8/3})$, so $h=1/K_{\rm out}$ exceeds it for large $n$ even though $h<h_{\rm det}$. Equation~\eqref{eq:phasecost} then gives a matching total cost of $\widetilde\Theta(n^{7/2})$.

It remains to prove \eqref{eq:signed}. We first estimate how far the orbital response can depart from its first-order value. Appendix~\ref{f-sec:pack} then constructs the determinant and the observable.

\subsection{Controlling the response beyond first order}\label{f-sec:cond}
By the time we can detect the orbital response, the many-electron state may have little overlap with its initial determinant. Most electrons can nevertheless remain in the initially occupied subspace. We control the instantaneous response by tracking the fraction outside this subspace, known as the depletion in fermionic mean-field analysis~\cite{petrat2016new}.

Let $\Phi$ occupy a rank-$n$ projector $P$. For a normalized antisymmetric state $\psi$ write $\gamma_\psi$ for its one-body density of trace $n$ and
\[
 \beta(\psi)^2=\tr((I-P)\gamma_\psi)/n.
\]
For $N$ particles, testing the occupation of each normalized orbital gives $0\le\gamma\le I$. For any rank-$N$ projector $P'$ this implies the Hilbert--Schmidt estimate
\begin{equation}
 \norm{\gamma-P'}_{\Hs}^2\le 2\tr((I-P')\gamma).
 \label{f-eq:hs}
\end{equation}
Conditioning on one electron leaves $n-1$ particles. Comparing their density with the full rank-$n$ projector $P$ would count the missing particle as an error even in the initial determinant. Antisymmetry identifies the occupied orbital we should remove from $P$ before applying \eqref{f-eq:hs}.

\Needspace{11\baselineskip}
\begin{lemma}[Two-record response controlled by depletion]\label{f-lem:conditional}
Let $\psi$ be a normalized fermionic state and $\Phi$ a Slater determinant with occupied projector $P$. Write $\beta^2$ for the fraction of particles outside $P$ in $\psi$. Let $\{|y\rangle\}$ be a possibly continuous one-body frame with $\int |y\rangle\langle y|\,\dd y=I$. For a two-record test
\[
 X_{12}=\int X_y\otimes |y\rangle\langle y|\,\dd y,\qquad
 \sup_y\norm{X_y}_{\Hs}\le \sqrt n\, R ,
\]
and $n\ge2$,
\begin{equation}
 |\av{X_{12}}_\psi|\le\sqrt2 R,\qquad
 |\av{X_{12}}_\psi-\av{X_{12}}_\Phi|\le 8R\, \beta(\psi).
 \label{f-eq:conditional}
\end{equation}
For a one-record test with the same Hilbert--Schmidt bound the corresponding estimates are $R$ and $\sqrt2 R \beta(\psi)$.
\end{lemma}

\begin{proof}
Condition on the second register and write $\xi_y=\langle y|_2\psi$ for the resulting unnormalized antisymmetric vector on the other $n-1$ labels. In its quadratic form, antisymmetry lets us replace the action of $X_y$ on the first label by the average $\dG(X_y)/(n-1)$ over these labels. By the density bound and Cauchy--Schwarz, this average has numerical radius at most $\sqrt{n/(n-1)}R$.

We also need transition matrix elements between two antisymmetric vectors. In conjugate coordinates the annihilation matrix $L_\xi:f\mapsto a(f)\xi$ satisfies $\norm{L_\xi}\le\norm\xi$ and $\norm{L_\xi}_{\Hs}=\sqrt{n-1}\norm\xi$. Hence the transition density $L_\xi^\dagger L_\zeta$ has Hilbert--Schmidt norm at most $\sqrt{n-1}\norm\xi\norm\zeta$.

Now replace $\xi_y$ by $\eta_y=\langle Py|_2\psi$. The squared difference integrates to $\beta^2$, so the integrated quadratic form changes by at most $2\sqrt2 R \beta$. For $Py\ne0$ define
\[
 P_y=P-\frac{|Py\rangle\langle Py|}{\norm{Py}^2},\quad
 p_y=\norm{\eta_y}^2,\qquad p_y^0=\norm{Py}^2/n .
\]
The remaining electrons avoid $Py$ exactly by antisymmetry. For the initial determinant their conditional one-body density is precisely $P_y$. Let $\gamma_y$ be the density in $\eta_y/\sqrt{p_y}$ on nonzero branches. By the frame identity,
\[
 \int p_y\,\frac{\tr((I-P_y)\gamma_y)}{n-1}\,\dd y
 =\av{(I-P)_1 P_2}_\psi\le \beta^2 .
\]
By \eqref{f-eq:hs} and Cauchy--Schwarz, replacing $\gamma_y$ by $P_y$ changes the integrated quadratic form by at most $2 R \beta$. Finally $p_y=\langle Py|\gamma_\psi|Py\rangle/n\le p_y^0$ pointwise, so $\int|p_y-p_y^0|\,\dd y=\beta^2$. Replacing the weights costs at most $\sqrt2 R \beta^2$. The one-record statement follows directly from \eqref{f-eq:hs}.
\end{proof}

\paragraph{Why this applies to the singular potential.}
Let $P_{\rm test}$ denote either $P$ or a testing projector $q$ of rank at most $n$. Suppose its freely evolved position density in fractional coordinates, summed over spin, is bounded by $C n W_p^3$ for some $W_p\ge1$. The packets below satisfy this bound. For fixed $y$, let $v_y$ be multiplication by the finite Coulomb Fourier series centered at $y$, compressed to the retained one-electron space. Then, uniformly in $m$,
\begin{equation}
 \norm{v_y e^{-\ii ta}P_{\rm test}}_{\Hs}\lesssim \sqrt n\,W_p/\ell .
 \label{f-eq:one}
\end{equation}
The modes up to $W_p$ have absolute weight $O(W_p/\ell)$. By Parseval and the three-dimensional shell count, the remaining multiplier has squared integral $O(1/(\ell^2 W_p))$. Multiplying by the density bound controls this high-frequency part. The split is used only in the estimate, so the evolution still contains the full potential. For a pair interaction we take $|y\rangle$ to be the band-projected position and spin frame conjugated by free evolution. The first slot then carries $e^{\ii ta}v_y e^{-\ii ta}P_{\rm test}$. For fixed nuclei we use the one-record bound.

\Needspace{9\baselineskip}
\begin{corollary}[Quadratic error in the orbital response]\label{f-cor:response}
Let $\Phi$ occupy $P$ and $q$ be a testing projector of rank at most $n$. Assume the free position densities of both projectors in fractional coordinates are at most $CnW_p^3$ on $[0,h]$, $W_p\ge1$. Set $\mathcal N=\dG(q)$, $R=W_p/\ell$, $V(t)=e^{\ii tA}Ve^{-\ii tA}$ and $\psi_t=U(t)\Phi$. On the fermionic sector,
\begin{align}
 \beta(\psi_t)&\lesssim ntR,\qquad \norm{[V(t),\mathcal N]}\lesssim n^2 R,\label{f-eq:deplete}\\
 \left|\av{\mathcal N}_{\psi_h}-\av{\mathcal N}_\Phi-
 \int_0^h\av{\ii[V(t),\mathcal N]}_\Phi\,\dd t\right|&\lesssim n^3h^2R^2 .
 \label{f-eq:quadratic}
\end{align}
\end{corollary}

\begin{proof}
Apply Lemma~\ref{f-lem:conditional} to both orientations of each commutator and sum over the total edge weight $O(n^2)$. Testing the Hermitian operator $\ii[V(t),\mathcal N]$ on every state gives the norm bound in \eqref{f-eq:deplete}. For $\mathcal N=\dG(P)$ the commutator has zero expectation in $\Phi$ because $\Phi$ is an eigenstate of $\mathcal N$. Thus $|(\beta^2)'|\lesssim n R \beta$. Integrating first with $\sqrt{\beta^2+\delta^2}$ and then taking $\delta\downarrow0$ gives the depletion bound. For general $q$ the instantaneous responses differ by at most $C n^2 R \beta$. Integration now gives \eqref{f-eq:quadratic}.
\end{proof}
Thus a first-order signal of size $n^2hR$ survives if $nhR$ is small. The remaining task is to produce this signal while fitting $\Theta(n)$ orthogonal orbitals inside the momentum cube.

\subsection{An orbital coherence that detects collisions}\label{f-sec:pack}
Place an empty momentum packet next to each occupied packet used in the test. A small momentum transfer can create coherence between the two, whereas free evolution changes only the phases of the momentum amplitudes. By placing different pairs of packets much farther apart, we suppress the exchange term.

Three requirements determine the packet width. The packets must fit inside the momentum cube, the collision phases must vary little over the interval, and $nhR$ must be small enough to control the quadratic error in Corollary~\ref{f-cor:response}. Fix a large constant $K$. Activate $u=\lfloor\alpha n\rfloor$ orbitals for a sufficiently small constant $\alpha>0$, put $d=\lceil u^{1/3}\rceil$ and choose
\begin{equation}
 W_p=\left\lfloor\min\left\{\frac{m}{2Kd},
 \frac{a_0\ell}{\sqrt{Kdh}},\frac{a_0\ell}{nh}\right\}\right\rfloor,\qquad R=W_p/\ell .
 \label{f-eq:L}
\end{equation}
Since $gM\ge2n$, we can choose $\alpha$ so the first entry exceeds 32. With $K$ fixed first to control exchange, choose $a_0$ small after $\alpha$ to control the phase and feedback. Then choose $c$ small and $n_0$ large so that $W_p\ge16$ throughout the stated interval. Since $d=\Theta(n^{1/3})$, multiplying the three bounds in \eqref{f-eq:L} by $n^2 h/\ell$ gives, in the same order,
\[
 n^2hR=\Theta\!\left(\min\{n^{5/3}h\Lambda,\ n^{11/6}\sqrt h,\ n\}\right)=\Theta(\mathcal S) .
\]
The feedback constraint limits the response to order $n$, the largest possible order for a sum of $n$ one-particle contractions.

For distinct $\mathbf z_j\in\{0,\ldots,d-1\}^3$ take normalized constant momentum packets $\phi_j$ on $KW_p \mathbf z_j+\{0,\ldots,W_p-1\}^3$ with a common spin. Let $\chi_j$ be the corresponding packet on the adjacent cube shifted by $W_p e_1$. Translate all packets by the same fractional position $y$, giving momentum phases $e^{-2\pi\ii p\cdot y}$. Occupy the $\phi_j$ and another $n-u$ distinct plane waves outside all $2u$ packets. This is possible because the packets use at most $2u W_p^3\le m^3/(4K^3)$ modes. The test $q$ projects onto the span of $(\phi_j-\ii\chi_j)/\sqrt2$. The free density bound follows from the $\ell^1$ norms of the packets in momentum space, and each spectator has position density one.

\paragraph{Direct and exchange terms.}
Write $v_{12}(t)$ for one electronic edge in the interaction picture. The electronic contribution to $\langle\ii[V(t),\dG(q)]\rangle$ in the initial determinant is the sum over ordered active pairs $j\ne k$ of
\begin{equation}
 \operatorname{Re}\big(
 \langle\phi_j\phi_k|v_{12}(t)|\chi_j\phi_k\rangle-
 \langle\phi_j\phi_k|v_{12}(t)|\phi_k\chi_j\rangle\big).
 \label{f-eq:direct}
\end{equation}
A single orbital substitution gives this expression since $q\phi_j=(\phi_j-\ii\chi_j)/2$. If the second orbital is a spectator, conservation of pair momentum requires a common momentum in $\phi_j$ and $\chi_j$. Their supports are disjoint, so spectators drop out of this first-order expression. They remain in the exact dynamics.

In the direct term, $\chi_j$ and $\phi_j$ share a face. There are $\Omega(W_p^3)$ transfers of length $O(W_p)$ with constant overlap at both ends. Their weights are $\Omega(1/(\ell W_p^2))$, and every direct phase has magnitude at most $C h Kd R^2<1/4$. The real part of the direct term is therefore at least $c_2R$. An exchange must bridge the gap between different packet pairs, a distance of at least $(K-2)W_p$. The inverse-square weight then bounds the exchange term by $C R/(K-2)^2$ in magnitude. Appendix~\ref{appendix:packets} gives the two counts. Choosing $K$ large leaves at least $c_2R/2$ per ordered pair in \eqref{f-eq:direct}.

\paragraph{Removing the nuclear contribution to first order.}
Average the center over the $2W_p$ translations $y=r e_1/(2W_p)$, $0\le r<2W_p$. The electronic response is translation invariant. In the nuclear contribution to the first-order response, the terms within each occupied $\phi_j$ cancel in the commutator. Only the cross term between $\phi_j$ and $\chi_j$ remains, since $q$ vanishes on the spectators. Every cross transfer has longitudinal component of absolute value between $1$ and $2W_p-1$. Its phase therefore averages to zero on this one-dimensional grid. It follows that
$\EE_y\int_0^h\langle\ii[V(t),\dG(q)]\rangle_{\Phi_y}\dd t\ge c_3u^2hR$. Thus at least one center attains this lower bound.

\paragraph{Verifying \eqref{eq:signed}.}
To eliminate the free background, write $q_+=q$ and let $q_-$ use the opposite sign of $\ii$ with the same translation phases. Take
\[
 o=q_+-q_-=\ii\sum_j(|\phi_j\rangle\langle\chi_j|-|\chi_j\rangle\langle\phi_j|).
\]
On each pair of packets $o$ has eigenvalues $\pm1$ and it vanishes on the orthogonal complement. Its mean in the determinant stays zero under every free rotation because the packet supports are disjoint. The diagonal parts of $q_+$ and $q_-$ commute with the occupied projector, so taking their difference doubles the first-order signal.

Both projectors satisfy the density assumption of Corollary~\ref{f-cor:response}. By \eqref{f-eq:quadratic} the error is $O(n^3h^2R^2)$, a fraction $O(\alpha^{-2}nhR)$ of the signal $u^2hR$. Since $nhR\le a_0$, choosing $a_0$ sufficiently small after $\alpha$ leaves a mean of at least $c_4\mathcal S$ for some translation. This proves the first inequality in \eqref{eq:signed}. For the second, integrate the commutator bound in \eqref{f-eq:deplete} for each of $q_+$ and $q_-$. The resulting norm is $O(n^2hR)=O(\mathcal S)$. Summing the interval bounds in \eqref{eq:untouched} completes the lower bound.

\Needspace{7\baselineskip}
\subsection{Matching bounds and unequal spacings}\label{sec:spacing}

\paragraph{Upper bound for uniform spacing.}
Apply Theorem~\ref{thm:main} on each interval with error budget $\eps/K_{\rm out}$. In the interaction picture the step starting at $t$ is $e^{\ii(t+h)A}e^{-\ii hH}e^{-\ii tA}$. Give each of the three evolutions error $\eps/(3K_{\rm out})$. Each free rotation costs $\wt(n)$ gates.

Replace the first $j$ steps by their ideal evolutions in chronological order. Each ideal prefix leaves the work qubits clean for reuse. At return $j$ the joint vector error and hence the trace distance on the records are at most $j\eps/K_{\rm out}$. Summing the gate counts gives \eqref{eq:phasecost}.

For $h\le h_{\rm alg}$, $hn\min\{n,\Lambda\}\le1$ gives $\wt(n)$ gates per step. For $h\ge h_{\rm det}$, the subsystem test forces at least $n/4$ gates per step at sufficiently small fixed error. In Theorem~\ref{thm:cuts}, $K_{\rm out}=Tn^2\le n^2(1+T)$, so $\log(K_{\rm out}/\eps)=O(\log(n(1+T)))$ at fixed $\eps$. Over all $Tn^2$ steps, at least $Tn^3/4$ gates are necessary and $O\bigl(Tn^3\polylog(nM(1+T))\bigr)$ suffice.

\paragraph{Unequal spacings.}
If some outputs lie too close together for the subsystem test to distinguish them, we can apply it across several consecutive intervals.

\Needspace{10\baselineskip}
\begin{corollary}[Unequally spaced outputs]\label{cor:irregular}
Keep the model and decoded outputs of the general result above for sufficiently large $n$ and sufficiently small fixed error. Prescribe $0=t_0<t_1<\cdots<t_K=T$ with $h_j=t_j-t_{j-1}\le c\ell/(2n)$. Set
\[
 \mathcal K_{\rm eff}=\sum_{j=1}^K \min\{1,h_j/h_{\rm det}\}.
\]
Every such circuit uses at least $n(\mathcal K_{\rm eff}-1)/8$ gates. A clean implementation uses $\wt(n(K+T/h_{\rm alg}))$ gates and polylogarithmic extra space, including logarithms of $K$, given the times to the precision of Appendix~\ref{sec:precision}.
\end{corollary}

\begin{proof}
Starting at $t_0$, end each block at the first cut at least $h_{\rm det}$ after its start. Start the next block at that cut. A complete block contributes less than one to $\mathcal K_{\rm eff}$ before its last gap and at most one more from that gap. The unfinished tail contributes less than one. Thus $m_{\rm blk}$ complete blocks give $\mathcal K_{\rm eff}<2m_{\rm blk}+1$. Each lasts at most $h_{\rm det}+c\ell/(2n)\le c\ell/n$. By \eqref{eq:untouched} its endpoints force $n/4$ gates, even if the circuit also decodes inside the block. The blocks share no gates. For the upper bound sum Theorem~\ref{thm:main} at error $\eps/K$ over the actual gaps, with the same free rotations and scratch reuse as above.
\end{proof}

\paragraph{Equal output counts, different gate costs.}
Take $T=1$, $\ell=n^{1/3}$ and $\Lambda=n^{3/2}$, with $n$ a sixth power for integrality. Then $h_{\rm det}=n^{-8/3}$ and $h_{\rm alg}=n^{-2}$. In each of $n^2$ periods of length $h_{\rm alg}$ request $\sqrt n$ outputs, including the right endpoint. This gives $K=n^{5/2}$ outputs.

Uniform spacing gives gaps of $n^{-5/2}$, between the two scales. At sufficiently small fixed error the uniform-spacing bound gives $\widetilde\Theta(n^{7/2})$ gates.

Now space the $\sqrt n$ outputs uniformly over the last $n^{-5}$ time units of each period. The endpoints alone force $\Omega(n^3)$ gates. They also suffice up to logarithms. Indeed, in either picture the kinetic energies and absolute Coulomb row sums bound the speed by $\|A\|+\|V\|=O(n\Lambda^2+n^2\Lambda)=O(n^4)$. The ideal state varies by only $O(n^{-1})$ within a cluster. Simulate the endpoints to error $\eps/2$ and present each endpoint state at every cut in its cluster. The $O(n^{-1})$ error arises only when comparing states within a cluster and does not propagate to the next period. A phase flip on an idle zero qubit between returns gives distinct cuts for $O(K)$ extra gates.

Clustering thus reduces the cost to $\widetilde\Theta(n^3)$ gates. The effective count in Corollary~\ref{cor:irregular} reflects the same saving. In each period the first gap contributes one to $\mathcal K_{\rm eff}$ and all remaining gaps together contribute at most $n^{-5}/h_{\rm det}=n^{-7/3}$. Hence $\mathcal K_{\rm eff}$ drops from $n^{5/2}$ to $\Theta(n^2)$.

For sparser uniform returns with spacing $\Theta(n^{-3/2})$, a factor of $\sqrt n$ remains between the bounds. With only one final output the circuit need never expose intermediate marginals, and the test gives no comparable lower bound.

\Needspace{12\baselineskip}
\subsection{Momentum transfers between packets}\label{appendix:packets}

The direct and exchange terms in \eqref{f-eq:direct} of Appendix~\ref{f-sec:pack} involve transfers on different momentum scales. Each occupied packet $\phi_j$ and its empty neighbor $\chi_j$ have constant amplitude modulus $W_p^{-3/2}$ on adjacent cubes of side $W_p$. The origins of distinct pairs are separated by at least $KW_p$. Figure~\ref{fig:packets} shows the closest arrangement along the first axis.

\begin{figure}[htbp]
\centering
\includegraphics{figs/code_packets.pdf}
\caption{\textbf{Momentum support of two packet pairs.} The shift from $\phi_j$ to $\chi_j$ is $W_p e_1$. A transfer between pairs must cross a gap of at least $(K-2)W_p$.}
\label{fig:packets}
\end{figure}

In the direct matrix element the first electron moves from $\chi_j$ to $\phi_j$, while the second stays in $\phi_k$. Take $\nu_1<0$ with $W_p/2\le|\nu_1|\le3W_p/4$ and $|\nu_2|,|\nu_3|\le W_p/4$. In the first coordinate the translated supports overlap over at least $W_p/2$ sites for the first electron and $W_p/4$ for the second. In each transverse coordinate both overlaps have length at least $3W_p/4$. Hence each of $\Omega(W_p^3)$ transfers retains a constant fraction of both cubes. The common translation phases cancel by momentum conservation. With the phase bound in Appendix~\ref{f-sec:pack}, each such transfer contributes at least a constant times $1/(\ell W_p^2)$ to the real part, and the remaining transfers contribute nonnegatively.

For exchange, the first electron must move from $\phi_k$ to $\phi_j$. The origins differ by at least $KW_p$ in some coordinate. Even allowing for both adjacent cubes leaves a gap of at least $(K-2)W_p$. Momentum conservation fixes the fourth momentum once we choose the other three. There are at most $W_p^9$ choices, each with amplitude product $W_p^{-6}$. The exchange contribution is therefore bounded in magnitude by $C W_p^9 W_p^{-6}/(\ell (K-2)^2 W_p^2)=C R/(K-2)^2$. Since the direct contribution is at least $c_2R$, one fixed choice of $K$ suffices for every ordered pair in \eqref{f-eq:direct}.
\Needspace{11\baselineskip}
\section{Spatial errors and energy estimation}\label{appendix:molecules}

We give the assumptions and proofs for the two applications in Section~\ref{sec:whole}.

Let $H_\infty$ be the electronic Hamiltonian on $\RR^{3n}$ with fixed nuclei at $R_a$ and electron coordinates $x=(x_1,\ldots,x_n)$. We omit the nuclear repulsion and write $E_\infty=\inf\sigma(H_\infty)$ in the chosen sector. Both tasks use only final-time evolution and exclude input preparation from the gate count. Huggins et al.~\cite{huggins2025efficient} showed how to convert states in a Gaussian orbital basis to plane waves at a cost logarithmic in $M$.

\Needspace{17\baselineskip}
\begin{corollary}[Electronic dynamics and ground-state energy for fixed nuclei]\label{cor:whole}
Under the source and precision assumptions of Section~\ref{sec:use}, consider a neutral molecule with $Z=n$, $\max_a|R_a|=O(1)$ and $0<\eps<1/2$ in the spatially antisymmetric sector ($g=1$) of Fang and Zhang~\cite{fang2026spatial}.

\emph{Dynamics.} Let $T\ge1$, $\|\psi_0\|_{H^2}=O(1)$ and $\||x|\psi_0\|_2=O(n^{3/2})$. Given the normalized plane-wave projection of the localized input specified in Ref.~\cite[Corollary~17]{fang2026spatial}, we can approximate $e^{-\ii T H_\infty}\psi_0$ to $L^2$ error at most $\eps$ using $\wt(Tn^3)$ gates.

\emph{Ground-state energy.} Assume that the whole-space and periodic ground states in Ref.~\cite[Corollary~19]{fang2026spatial} satisfy $\||x|\phi\|_2=O(\sqrt n)$ uniformly at the chosen cell sizes. For each independent trial, supply a fresh fermionic state with weight at least a known constant $p_0>0$ in the discrete ground space. Then $\wt(n^3/\eps)$ gates suffice to estimate $E_\infty$ to additive error $\eps$ with probability at least $2/3$.

Both algorithms use polylogarithmic extra space. Direct scans achieve the same guarantees with the same order of extra space and an additional factor of $n$ in the gate bounds.
\end{corollary}

\subsection{Dynamics of a localized input}\label{sec:localized-dynamics}

\noindent\emph{Proof of Corollary~\ref{cor:whole}.}
We first identify the finite Hamiltonian used in both rows of Table~\ref{tab:molecular}. Set $y_a=R_a/\ell$ modulo one. The nonzero Fourier coefficients of the periodic kernel are $1/(\pi\ell|\nu|^2)$, so its Galerkin Hamiltonian is exactly \eqref{eq:H}. The physical cutoff in Ref.~\cite{fang2026spatial} is $2\pi(m+1)/\ell=\Theta(\Lambda)$. In the convention of its Eq.~(59), correct the cell offset by using
\[
 H_c=H-c_\ell I,\qquad c_\ell=\frac{c_{\rm cub}}{\ell}\left[\binom n2-nZ\right].
\]
We take the regular part $c_{\rm cub}$ of the unit-cell kernel at zero as an input of the precision specified in Section~\ref{sec:use}. The offset contributes a phase $e^{\ii t c_\ell}$ to controlled evolution. Equivalently, for the energy we can subtract $c_\ell$ from an unaliased estimate for $H$.

Let $v_0$ be the unnormalized projection of the localized initial state and $\mathcal E$ the zero extension of the plane-wave expansion from the cell. Corollary~17 of Ref.~\cite{fang2026spatial} gives a choice of cell and cutoff with
\[
 M=O(T^{9/2}n^{27/2}\eps^{-21/4}),\qquad
 \|\mathcal E e^{-\ii T H_c}v_0-e^{-\ii T H_\infty}\psi_0\|_2
 \le\eps/4.
\]
The target has unit norm and $\mathcal E$ is isometric on the finite basis, so $|1-\|v_0\||\le\eps/4$. Using the normalized circuit input $v_0/\|v_0\|$ therefore adds at most $\eps/4$ to the error.

We use the remaining $\eps/2$ to simulate $H_c$, including its scalar phase. Since $\log M=O(\log(nT/\eps))$ and $T\ge1$, Theorem~\ref{thm:main} gives $\wt(Tn^3)$ gates with coherent grouping and $\wt(Tn^4)$ with direct scans.

To measure the mean fraction of electrons in a region, choose an electron uniformly and test whether it lies in the region. The two joint pure states, actual and ideal, have vector distance at most $\eps$. Their trace distance is no larger and cannot increase when we discard the work qubits. The resulting probabilities therefore differ by at most $\eps$.

\subsection{Energy from controlled evolution}\label{sec:controlled-energy}

Under the position bounds on the whole-space and periodic ground states, Corollary~19 of Ref.~\cite{fang2026spatial} gives a grid with
\[
 M=O(n^{35/4}\eps^{-2}),\qquad
 |\min\sigma(H_c)-E_\infty|\le\eps/2.
\]
We use the remaining $\eps/2$ to estimate the discrete ground energy. Each run of phase estimation~\cite{cleve1998quantum} uses a fresh trial state with weight at least $p_0$ in the discrete ground space. The clock controls evolutions for times $T_j$ totaling $O(1/\eps)$ per run. The joint vector guarantee \eqref{eq:task} preserves the relative phase between idle and evolving branches, including the cell offset. Summing over logarithmically many powers gives the gate count per run,
\[
 \sum_j\wt(n+T_j n^2\min\{n,\Lambda\})=\wt(n^3/\eps).
\]
For direct scans the extra factor of $n$ gives $\wt(n^4/\eps)$. A constant number of runs suffices at fixed $p_0$. Appendix~\ref{appendix:qpe} bounds the probability of missing the ground space and the probability of an inaccurate minimum. This proves Corollary~\ref{cor:whole}.\hfill$\square$

For comparison with the cost of controlled evolution in Ref.~\cite[Table~2]{fang2026quantum}, see Table~\ref{tab:molecular}. Spectral amplification based on a sum of squares offers a different route to energy estimation~\cite{dutkiewicz2026spectral}.

\paragraph{Larger molecules and spin.}
Known polynomial bounds on the two input norms and nuclear radius, including radii of order $n^{1/3}$, still give polynomial grids by Ref.~\cite{fang2026spatial}, Eqs.~(199)--(201) and (210)--(211). The energy comparison with discrete overlap still uses $g=1$ and the hypotheses of Theorem~18 there, including control of both ground states at the relevant cell sizes.

For spin-independent interactions and fixed $g$, including $g=2$, Appendix~\ref{appendix:qpe} gives $\wt(Tn^3)$ gates for dynamics at $T\ge1$ and $\wt(n^3/\eps)$ for energy using fresh normalized projections of a regular, localized continuum trial with constant ground-space weight.

\Needspace{10\baselineskip}
\subsection{Phase estimation with two input promises}\label{appendix:qpe}

We assume a known constant lower bound $p_0>0$ on the trial state's weight in the ground space of $H_c$ (Corollary~\ref{cor:whole}) or $H_\infty$. Both cases use the same clock circuit without a spectral gap assumption. For $H_\infty$ we bound the spatial error over the entire clock superposition.

\paragraph{Common phase circuit.}
Run $r=\lceil\log(12)/p_0\rceil$ fresh trials and return the smallest estimate. Put $\delta=1/(24r)$. For an energy window $[-E_{\max},E_{\max}]$ with $E_{\max}\ge1$, use time step $\tau_0=\pi/(2E_{\max})$ and a uniform clock of length $P$, the smallest power of two above $C E_{\max}/(\delta\eps)$. For an eigenvalue $E$ the clock phases are $e^{-\ii j\tau_0 E}$. Decode the inverse Fourier outcome $k$ as $-4E_{\max}\,\mathrm{wrap}(k/P)$, where $\mathrm{wrap}$ takes values in $[-1/2,1/2)$. For $|E|\le E_{\max}$ the true frequency lies in $[-1/4,1/4]$. At circular distance $d>0$ in bins from the true peak, the geometric series bounds the probability by $1/(4d^2)$. Summing beyond $P\eps/(8E_{\max})$ bins gives failure at most $\delta$ for error $\eps/2$ with sufficiently large $C$. The spectral theorem averages this distribution over the trial's energy measure.

At each binary time $2^j\tau_0$, $0\le j<\log_2 P$, we control the entire circuit of Theorem~\ref{thm:main}. The zero branch stays idle, and the ideal evolution on the one branch preserves joint antisymmetry. Equation~\eqref{eq:task} fixes the relative phase and bounds the joint error after we reverse the extraction circuit, including on superpositions of clock states. Each controlled gate incurs constant overhead. Replacing the powers in order on ideal inputs with clean work qubits, we allow error $O(\delta/\log P)$ per power and keep the total below $\delta/2$ including synthesis. We pay the scan cost $\log_2 P$ times, and $\sum_j2^j\tau_0<P\tau_0=O(1/\eps)$ for fixed $p_0$.

\paragraph{Galerkin overlap.}
The kinetic energies and absolute Coulomb row sums give $\|H_c\|\le E_{\max}=1+|c_\ell|+C(n\Lambda^2+n^2\Lambda)$. All trials miss the ground space with probability at most $(1-p_0)^r\le1/12$. Otherwise, if all estimates are accurate, their minimum lies within $\eps/2$ of the Galerkin ground energy. Allowing $\eps/2$ for spatial error gives total failure probability at most $1/12+2r\delta$.

\paragraph{Continuum overlap.}
Let $\psi$ be a normalized antisymmetric trial for $H_\infty$ with ground-space weight at least $p_0$. Assume known polynomial bounds in $n$ on $\|\psi\|_{H^2}$ and $\||x|\psi\|_2$. Supply fresh copies of the normalized, localized projection $v$ specified below.

The clock phases repeat every $4E_{\max}$ in energy, so energies outside the window can alias below the ground energy. The Coulomb--Hardy bound in Ref.~\cite{fang2026spatial} gives $\|H_\infty\psi\|\le C(\|\psi\|_{H^2}+n^{3/2}\|\nabla\psi\|)$. Choose a polynomial $E_{\max}\ge1$ with $\|H_\infty\psi\|^2/E_{\max}^2\le\delta$. The spectral weight outside the window is at most $\delta$, so the ground energy is inside since $\delta<p_0$.

Use Theorem~16 of Ref.~\cite{fang2026spatial} at horizon $P\tau_0$ with spatial error at most $\delta/4$. The same grid works for every earlier time by the bounds in Theorems~6 and~11 there. Equations~(199)--(201) give $M=\operatorname{poly}(n,1/\eps)$. Here $v$ is the normalized Fourier projection of the periodized smooth cutoff $F_\rho\psi$ in that theorem. With $\mathcal E$ denoting zero extension of the plane-wave expansion, normalization gives
\[
 \left\|\frac1{\sqrt P}\sum_{j=0}^{P-1}\ket j
 \big(\mathcal E e^{-\ii j\tau_0 H_c}\,v\, -\, e^{-\ii j\tau_0H_\infty}\psi\big)\right\|^2
 \le \frac1P\sum_{j=0}^{P-1}(\delta/2)^2 .
\]
Because the clock labels are orthogonal, the joint spatial error is at most $\delta/2$ independently of $P$. The circuit adds at most $\delta/2$, so the clock distribution changes by at most $\delta$ per trial. The probability of missing the ground space is at most $1/12$. Spectral weight outside the window, phase tails and implementation error each contribute at most $r\delta$. The total failure probability is thus at most $1/12+3r\delta<1/3$, without any localization assumption on the periodic ground state.

\paragraph{Fixed spin multiplicity.}
Write the input as $\sum_\sigma\sqrt{p_\sigma}\,\psi_\sigma\ket{\sigma}$ with normalized spatial components for $p_\sigma>0$. For opposite spins $\psi_\sigma$ need not vanish at coalescence. Theorem~16 of Ref.~\cite{fang2026spatial} requires a normalized $H^2(\RR^{3n})$ input with finite position moment, without spatial antisymmetry or a node at coincidence.

Let $C_{H^2},C_x$ bound the full $H^2$ and position norms. Each squared norm is the $p_\sigma$-weighted mean of the corresponding squared component norms. For $0<\eta<1$, components exceeding $8C_{H^2}/\eta$ or $8C_x/\eta$ have total weight at most $\eta^2/32$. Use a common grid at these thresholds with periodization and projection errors at most $\eta/4$ each for every remaining component. Before normalization, contraction bounds each exceptional error by two. The squared error is at most $\eta^2/4+4\eta^2/32<\eta^2$ by spin orthogonality. Normalization adds at most $\eta$. The common cutoff and projection preserve joint antisymmetry. These bounds hold up to the clock horizon, and summing squares extends the Coulomb--Hardy estimate to spin.
\Needspace{11\baselineskip}
\section{Counting supports and choosing the number of colors}\label{appendix:nodes}

\subsection{The counting estimate in Lemma~\ref{lem:color}}\label{appendix:counting}

To prove the last inequality in \eqref{eq:unordered}, consider one connected component with $t$ ordered occurrences of sizes $v_i\ge2$. Together they use $u=t+a-\ell_0$ records, where $a=\sum_i(v_i-2)$. The factor to bound is $u^{2t+a}/(u!\prod_i v_i!)$.

First, $u^{2t+a}/u!\le e^u u^{t+\ell_0}$ and $e^u u^t\le(et)^t e^{2a}$. If $u\le t$ this is enough. Otherwise $\ell_0<a$ and $(u/t)^{\ell_0}\le(1+a/t)^a$. For $a\le t$ this costs at most $2^a$. For $a>t$, use $\prod_i v_i!\ge\prod_i(v_i-2)!\ge(a/(et))^a$, by the factorial bound and convexity of $x\log x$. The remaining factor is at most $(2e)^a$. This proves \eqref{eq:unordered} and completes the counting step of Lemma~\ref{lem:color}.

The quadratic nodes of Lemma~\ref{lem:color} suffice for Theorem~\ref{thm:tree}. Can we reduce the largest color count while keeping the same recovery circuit? A smaller maximum lowers the load threshold in Appendix~\ref{sec:thresholds} and the step count in Table~\ref{tab:schedules}.

\subsection{Which constraints does the circuit impose?}
Fix a power of four $Q\ge4$ and use the inner tree parameters
\[
 B=32Q,\qquad r_0=\lceil5Q/4\rceil,\qquad
 d=\lfloor(Q-1)/2\rfloor+r_0-1,\qquad a=Q/(Q+1).
\]
Write $U$ for the largest color count in this section. We seek integer nodes $B\le b_j\le U$ and weights $w_j$ satisfying
\begin{equation}
 \sum_j w_j p(b_j)=p(1)\quad(\deg p\le d),\qquad
 \sum_j |w_j|\le C .
 \label{eq:nodeconstraints}
\end{equation}
The quadratic nodes in Lemma~\ref{lem:color} have $U=64QBd^2$ and guarantee $C=1+1/(4Q)$. State preparation at amplitude $a$ requires only $aC\le1$, leaving room to increase the budget to $C=1+1/Q$.

With $b_*=U$, interpolation is exact on all retained terms in Lemma~\ref{lem:color}. The two discarded contributions cost at most $2C\,16^{-Q}<4\cdot16^{-Q}$ together. Split unused weight $1-a\sum_j|w_j|$ equally between the two padding signs. Since $B,a$ are unchanged, the width recursion still applies with load threshold $64QU$ and step bound $\sqrt{Q/U}/3072$.

\subsection{A lower bound and an integer construction}
We use the degree-$d$ Chebyshev polynomial $T_d$ to bound the range of admissible color counts. For a related use of interpolation nodes in quantum error mitigation see Ref.~\cite{krebsbach2022optimization}.

\Needspace{12\baselineskip}
\begin{proposition}[Range of color counts]\label{prop:nodes}
For $C>1$ and $U>B$, any rule satisfying \eqref{eq:nodeconstraints}, even with extra real nodes in $[B,U]$ and complex weights, obeys
\begin{equation}
 T_d\!\left(1+\frac{2(B-1)}{U-B}\right)\le C,
 \qquad
 U-B\ge\frac{2(B-1)}{\cosh(\operatorname{arcosh}(C)/d)-1}.
 \label{eq:nodebound}
\end{equation}
The bound is attained with real nodes. At $C=1+1/Q$, integer nodes suffice with $U-B=(2Q+1)(B-1)d^2$. In particular, the smallest possible $U$ is of order $Q^4$ under these constraints.
\end{proposition}

\begin{proof}
Test \eqref{eq:nodeconstraints} on $p(x)=T_d((U+B-2x)/(U-B))$. Since $T_d(\cos t)=\cos(dt)$, the polynomial has absolute value at most one on $[B,U]$. Its value at one yields the first inequality in \eqref{eq:nodebound}. The identity $T_d(\cosh t)=\cosh(dt)$ gives the second. At the nodes
\begin{equation}
 x_j=B+(U-B)\sin^2\!\frac{\pi j}{2d},\qquad 0\le j\le d,
 \label{eq:realnodes}
\end{equation}
$p(x_j)=(-1)^j$. The Lagrange weights $\prod_{i\ne j}(x_i-1)/(x_i-x_j)$ have precisely these signs. Hence their absolute sum equals $p(1)$, proving attainment. For $C=1+1/Q$ the lower bound on the span is asymptotic to $2Q(B-1)d^2$.

Set $\Delta=U-B=(2Q+1)(B-1)d^2$ and $\delta=d^2/\Delta\le1/1143$. Keep the endpoints fixed and round the internal nodes to the nearest integers. For $0\le j<i\le d$,
\[
 x_i-x_j=\Delta\sin\frac{(i+j)\pi}{2d}\sin\frac{(i-j)\pi}{2d}
 \ge \Delta(i-j)^2/d^2 .
\]
The first sine is at least the second, and the second is bounded below by its chord. Thus rounding preserves the ordering. For each weight the logarithmic increase of the numerator product is at most $\delta\sum_{i\ge1}i^{-2}<2\delta$, since $x_0$ is fixed. Each distance in the denominator shrinks by at most one. The logarithmic increase of the reciprocal product is at most
$2\delta\sum_{k\ge1}k^{-2}/(1-\delta)<4\delta$.
The total absolute weight therefore grows by a factor of at most $e^{6\delta}$.

Put $t=d\operatorname{arcosh}(1+2(B-1)/\Delta)$. Then $t^2\le4/(2Q+1)$. In the series for $\cosh t-1$ the ratio of successive terms is at most $t^2/12$, giving
\[
 \cosh t\le1+\frac{t^2/2}{1-t^2/12}
 \le1+\frac1{Q+1/3}.
\]
Using $e^{6\delta}\le1+12\delta$ increases this bound by at most $15\delta\le1/[Q(3Q+1)]$. This fits the budget $1+1/Q$.
\end{proof}

Approximating each internal node to within $1/8$ before rounding gives node and spacing errors at most $5/8$ and $5/4$. The logarithmic estimate still holds since
\[
 \left(\frac58+\frac{2(5/4)}{1-5\delta/4}\right)\frac{\pi^2}{6}<6 .
\]
Since $\Delta$ is polynomial in $Q$, evaluating the trigonometric functions takes only $O(\log Q)$ bits of fractional precision. The resulting rational weights have polynomial bit length.

\subsection{Exact finite certificates}
We certify each optimum in Table~\ref{tab:nodes} by integer arithmetic. Put $y=U+B-2$, $z=U-B$. Starting from $P_0=1,P_1=y$, the recurrence $P_{k+1}=2yP_k-z^2P_{k-1}$ gives $P_d=z^d T_d(y/z)$. Comparing with $Cz^d$ verifies \eqref{eq:nodebound} at $U$ and excludes $U-1$. We propose rounded extremal nodes in floating point and check their ordering, endpoints and absolute weight sum with exact rational arithmetic.

\begin{table}[htbp]
\centering
\caption{\textbf{Smallest maximum color count under \eqref{eq:nodeconstraints}.}
The two right columns give certified integer optima for the indicated budgets. The quadratic construction in the second column is the one used in Theorem~\ref{thm:tree}.}
\label{tab:nodes}
\small
\begin{tabular}{rrrr}
\toprule
$Q$ & Quadratic nodes & $C=1+1/(4Q)$ & $C=1+1/Q$\\
\midrule
4 & 819,200 & 102,738 & 26,520\\
16 & 354,418,688 & 44,331,116 & 11,168,731\\
64 & 101,502,156,800 & 12,689,828,778 & 3,178,638,348\\
256 & 26,698,053,582,848 & 3,337,392,377,310 & 834,755,229,972\\
\bottomrule
\end{tabular}
\end{table}

At $Q=16$, replacing the quadratic nodes and using the larger budget lowers the sufficient nominal load from $362{,}924{,}736{,}512$ to $11{,}436{,}780{,}544$ and increases the permitted normalized step length by a factor of about $5.63$. Nodes below the nominal load threshold use the leaf solver.

\paragraph{An exact certificate for one split.}
At degree $26$ take the nearest integers to $2+(U-2)\sin^2(\pi j/52)$ for $0\le j\le26$. Round ties upward. At $U=1563$ their Lagrange weights at one have absolute sum below $1.999876$. At $U=1562$ interpolate $(-1)^j$ on the corresponding nodes to obtain $p$. Exact rational evaluation gives $|p(b)|\le1$ for every integer $2\le b\le1562$ but $p(1)>2.00065$. Hence \eqref{eq:nodeconstraints} rules out every smaller maximum. This certifies the interpolation minimum for a single split. For the two intermediate rows in Table~\ref{tab:schedules}, the first integer passing \eqref{eq:nodebound} admits rounded extremal nodes with an exact rational weight sum within budget.

\subsection{Finite schedules for the partition tree}\label{appendix:schedules}
In Table~\ref{tab:schedules} the largest color count $U$ sets both the load threshold $R_0=64QU$ in Appendix~\ref{sec:thresholds} and the step count $\lceil3072\sqrt{U/Q}\rceil$ per normalized unit at the maximum step length.

\begin{table}[htbp]
\centering\small
\caption{\textbf{Load and step counts for $Q=16$.} The recursive cost bound applies to the first two rows. The next two relax one constraint each. The last uses three full-width calls for a single split.}
\label{tab:schedules}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Schedule ($Q=16$) & $B$ & Budget $C$ & $U$ & $R_0$ & Steps per unit\\
\midrule
Quadratic tree & 512 & $65/64$ & $354\,418\,688$ & $3.63\times10^{11}$ & $14\,458\,377$\\
Optimized tree & 512 & $17/16$ & $11\,168\,731$ & $1.14\times10^{10}$ & $2\,566\,630$\\
\midrule
Relax budget only & 512 & $2$ & $797\,022$ & $816\,150\,528$ & $685\,641$\\
Lower $B$ only & 2 & $17/16$ & $21\,858$ & $22\,382\,592$ & $113\,545$\\
Single split & 2 & $2$ & $1\,563$ & $1\,600\,512$ & $30\,363$\\
\bottomrule
\end{tabular}
\end{table}

Relative to the optimized tree, relaxing the weight budget alone reduces $U$ by a factor of about 14 and lowering $B$ alone by about 511. For a single split at parent load $R$, the mean child load is $R/b$ and three full-width calls at $a=1/2$ allow $C=2$.
\Needspace{10\baselineskip}
\section{Comparisons and finite-size analysis}\label{appendix:tests}\label{sec:checks}

We compare the gate bounds discussed in Section~\ref{sec:discussion}, then examine the error of a single split and the array sizes needed to pack recovery calls.

\subsection{Comparison with other propagation methods}\label{appendix:comparison}
Consider the plane-wave bounds in Table~\ref{tab:prior} for fixed nuclei at fixed density and $T=1$. The factor $\min\{n,\Lambda\}$ in Theorem~\ref{thm:main} stops growing at $\Lambda=n$. Equating the leading powers in the two earlier bounds, $\wt(n^3\Lambda)$ and $\wt(n^5)$, gives $\Lambda=n^2$. At this cutoff our bounds are $\wt(n^4)$ gates with direct scans and $\wt(n^3)$ with coherent grouping, including scans and access to nuclear data~\cite{su2021fault}.

For a diagonal grid potential the Trotter step count of Low et al.~\cite{low2023complexity} carries over to first quantization~\cite[Supplement, Sec.~V.B]{babbush2023quantum}. Fast multipoles~\cite{berry2026quantum} give $T(n^{4/3}G^{1/3}+n^{1/3}G^{2/3})(nGT/\eps)^{o(1)}$ gates on $G$ grid points at fixed density. For $G=\Theta(n)$ at fixed time and precision the exponent is $5/3+o(1)$. Equal grid and basis sizes need not give equal spatial errors.

One can simplify Trotter steps by temporarily enlarging the orbital space~\cite{luo2025efficient}. Kinetic oscillations offer another approach. An, Fang and Lin~\cite{an2022time} integrate the oscillating generator by quadrature. For Coulomb interactions, Fang and Yoon~\cite{fang2026tackling} randomize interaction times to obtain first-order convergence of the averaged channel. Fang's coherent construction preserves time ordering by subdivision and also treats moving nuclei~\cite{fang2026quantum}. For a short interval of length $h$ the electron-pair integral has normalization $O(n^2(\sqrt h+(h/\ell)\log(2M)))$~\cite[Eq.~(3)]{fang2026quantum}. Keeping it bounded gives $\wt(n^4)$ steps per unit time and a scan per step~\cite[Eqs.~(5)--(6)]{fang2026quantum}.

\Needspace{10\baselineskip}
\subsection{The weight of a three-record interaction}\label{sec:triples}

A commutator of two overlapping pair interactions can act on three records. Such terms first appear at second order in the change of frame. Since a coloring keeps all three records together with probability $b^{-2}$, the correct multiplier is $b^2$. To measure the effect of this choice, we repeated the calculation with the pair multiplier $b$ on those terms.

Take four labelled electrons with $m=1$, $\ell=2\pi$, $Z=0$ and total momentum $(2,4,4)$. The last two momentum components must equal one for each electron. The ten allowed assignments of the first component give a small matrix on which we can compare exact evolution with each approximation. We used $A+zV$, physical time $h=1/2$ and threshold $D^2=1/2$. We integrated the rotation with $K_1+zK_2$ and retained the central interaction through order $z^2$ as in Appendix~\ref{appendix:energy}. Grouping the commutators by the union of their edge supports gives a three-record term $z^2W$.

\Needspace{11\baselineskip}
We split the central evolution once, with $b_j=2,8,16,32$ and recovery amplitude $a=1/2$. We averaged the propagators over set partitions as in Appendix~\ref{appendix:four}. The frame error is the operator norm of the difference from exact evolution before grouping. The grouping column gives the joint error relative to the frame approximation with the correct weight $b^2$. The last two columns compare the entire recovered circuit with exact evolution, including every signal qubit. All comparisons use dense matrices outside the large-load regime of Lemma~\ref{lem:color}.

\begin{center}\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$z$ & Frame alone & Grouping alone & Total ($b^2$) & Total ($b$)\\
\midrule
$1$ & $1.46\times10^{-3}$ & $8.08\times10^{-5}$ & $1.48\times10^{-3}$ & $3.75\times10^{-3}$\\
$1/2$ & $1.75\times10^{-4}$ & $1.13\times10^{-6}$ & $1.75\times10^{-4}$ & $8.83\times10^{-4}$\\
$1/4$ & $2.14\times10^{-5}$ & $1.86\times10^{-8}$ & $2.14\times10^{-5}$ & $2.16\times10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}

At full coupling ($z=1$) the frame error is about 18 times the isolated grouping error with the correct weight. Assigning the pair weight to triples leaves a second-order error. Halving $z$ reduces the total error in that column by factors of $4.24$ and $4.08$, compared with $8.35$ and $8.18$ for the frame alone.

With the correct weight, the isolated grouping error falls by factors of $71.6$ and $60.6$. Appendix~\ref{appendix:triples} derives the leading $z^5$ term and checks it at smaller $z$.

\Needspace{10\baselineskip}
\subsection{When does the recursion pack calls?}\label{sec:thresholds}

In Theorem~\ref{thm:tree} we reserve the full array for the first three levels. Packing recovery calls requires a fourth split. Each split divides the nominal load by at least $B=32Q$, and a node can split only if its load reaches $R_0=64QU$, where $U$ is the largest color count. The root therefore needs at least $B^3 R_0$ records.

For $Q=16$, the optimized tree in Appendix~\ref{appendix:schedules} reaches this threshold at about $1.54\times10^{18}$ records. Under the relaxed constraints in Table~\ref{tab:schedules}, a single split with three full-width calls requires $1{,}600{,}512$ records.

\subsection{Extrapolation for pair interactions}\label{appendix:four}

For the four labelled electrons in Appendix~\ref{sec:triples}, each set partition into $r$ blocks has probability $(b)_r/b^4$ under $b$ colors, where $(b)_r=b(b-1)\cdots(b-r+1)$. For each partition we retain the kinetic energy and the interactions within each block, with the prescribed multipliers on the interactions. Averaging the resulting propagators with these probabilities gives $A_b$.

\paragraph{Cancellation through fourth order.}
Before the change of frame, write $H=A+\sum_e V_e$ with $V_e$ acting on pair $e$. Let $U=e^{-\ii hH}$ and $X=\sum_j d_j A_{b_j}$ for four distinct color counts and their Lagrange weights. A word with $r>0$ pair factors has mean multiplier $b^{r-v+c}$, where its graph has $v$ incident vertices and $c$ connected components. Each component must be monochromatic, and kinetic factors impose no constraints. Since $v-c\ge1$, four nodes reproduce every word through order four at $b=1$. At order five, degree four requires $r=5$ and $v-c=1$, hence five copies of a single edge. The interpolation remainder for $b^4$ gives
\begin{equation}
 X-U=-\frac{(-\ii h)^5}{5!}\prod_j(1-b_j)\sum_e V_e^5+O(h^6).
 \label{eq:fifth}
\end{equation}
The leading coefficient is anti-Hermitian because each $V_e$ is Hermitian. Thus $K=U^\dagger X-I=O(h^5)$ and $X^\dagger X-I=O(h^6)$. The squared joint error operator in Lemma~\ref{prop:three} is $K^\dagger K+O(h^{11})$, so the leading joint error coefficient is the spectral norm of the coefficient in \eqref{eq:fifth}.

For color counts $2,128,512,1152$ and recovery amplitude $a=0.9$, this coefficient is $3.85529598$. The joint error divided by $h^5$ was $4.0756$ at $h=0.01$ and $3.8769$ at $h=0.003$.

\Needspace{8\baselineskip}
\subsection{Grouping after the change of frame}\label{appendix:triples}

We now fix $h=1/2$ and vary the coupling $z$ for the central interaction in Appendix~\ref{sec:triples}, using the four nodes $2,8,16,32$.

\paragraph{Fifth-order grouping error.}
The factors of $71.6$ and $60.6$ observed when halving $z$ are close to $2^6$. To determine the leading power, expand the central propagator in the interaction picture of $A$. A term on $v$ records has coupling degree at least $v-1$, so a word of degree $k$ acquires at most $k$ powers of $b$. If it touches $u$ records in $c$ connected components, monochromaticity contributes $b^{c-u}$. The resulting exponent is nonnegative since $\sum_e(|e|-1)\ge u-c$, counting occurrences. Four nodes therefore cancel the bias through degree four.

At degree five, a fourth power of $b$ requires $u-c=1$ and five linear pair terms on the same edge. In this sector the kinetic gaps are integers, so the low-gap pair terms $Y_{1,e}$ commute with $A$. As in \eqref{eq:fifth}, the joint grouping error is $c_5z^5+O(z^6)$ with
\[
 c_5=\frac{h^5}{5!}\prod_j(b_j-1)\left\|\sum_e Y_{1,e}^5\right\|
      \simeq 1.13144\times10^{-6}.
\]
The fifth-order coefficient relative to the target is anti-Hermitian, so Lemma~\ref{prop:three} preserves its norm to leading order. The exterior rotations cancel from the comparison. To resolve the small fifth-order coefficient we evaluated the joint error identity at 85-digit precision and decreased $z$.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$z$ & $2^{-2}$ & $2^{-8}$ & $2^{-12}$ & $2^{-16}$\\
\midrule
Grouping error divided by $z^5$ ($10^{-6}$) & $19.0860$ & $1.34256$ & $1.14211$ & $1.13209$\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{A control with the wrong multiplier.} A triple survives with probability $b^{-2}$. Giving it weight $b$ leaves mean multiplier $1/b$. Interpolating $1/b$ at one misses $\rho=\prod_j(1-1/b_j)$, as follows by multiplying the interpolation polynomial by $b$ and subtracting one. All pair words through second order still interpolate exactly. Thus the wrong multiplier changes the leading block by $-\rho z^2 L$, where $L=\partial_u e^{-\ii h(A+uW)}|_{u=0}$. Since $e^{\ii hA}L$ is anti-Hermitian, the mean central block $X$ satisfies $X^\dagger X-I=O(z^3)$. The squared error identity in Lemma~\ref{prop:three} gives joint error $\rho\|L\|z^2+O(z^3)$, including the $O(z^3)$ frame truncation. The exterior rotations preserve the norm. The predicted coefficient is $0.0034111$. At $z=1/64$ the observed joint error divided by $z^2$ is $0.0034136$.

\subsection{Momentum cutoff and recovery capacity}\label{appendix:finite}

\paragraph{Cutoff scan.}
For two electrons set $\ell=T=1$, $Z=0$ and restrict to momenta $(p,-p)$ with a spin singlet. The kinetic diagonal is $4\pi^2|p|^2$, and the potential between distinct $p,q$ is $1/(\pi|p-q|^2)$. Signed coordinate permutations preserve both matrices. Use normalized orbit sums in the invariant sector. For a representative $p$ of orbit $i$, the reduced entry is $\sqrt{|i|/|j|}\sum_{q\in j}V_{pq}$. The bare row sum at $p=0$ before reduction is $\sum_{0<\|\nu\|_\infty\le m}1/(\pi|\nu|^2)=\Theta(m)$ by shell counting.

We set $D^2=4\pi^2$, retained $C,K$ through degree four and expanded $R$ through degree eighteen by matching powers of $z$ in $R'(z)=-K(z)R(z)$ (Appendix~\ref{appendix:energy}). We measured the spectral norm of the difference between $R(1)e^{-\ii T(A+C)}R(1)^\dagger$ and the exact propagator on this sector.

\begin{figure}[htbp]
\centering
\includegraphics[width=148mm]{figs/finite.pdf}
\caption{\textbf{Frame error and recovery capacity.} (a) The bare Coulomb row sum grows over the scan. The frame error peaks at $m=3$ in this sector. (b) For $L$ groups of unit width, the bars give the sum of the three reserved widths divided by $L$. They count group slots, excluding arithmetic and routing.}
\label{fig:finite}
\end{figure}

\noindent For a transfer from zero to $p$ in Fig.~\ref{fig:finite}(a), the kinetic gap is $4\pi^2|p|^2$. Above the threshold, division by this gap changes the $|p|^{-2}$ dependence of the bare weight to $|p|^{-4}$ in $K_1$. Over the scan from $m=3$ to $8$, the frame error decreases as the bare row sum grows.

\Needspace{12\baselineskip}
\paragraph{Recovery capacity.}
To choose the widths in Fig.~\ref{fig:finite}(b), we compute the largest overflow probability for each round of recovery.

\begin{lemma}[Exact overflow probability]\label{lem:overflow}
Fix a round $j$ of the uncapped circuit in Lemma~\ref{lem:capacity} on disjoint groups of widths $w_i$ with initially clean work qubits. Let $E_i$ be the activation effect of group $i$ in this round and $\lambda_i=\|E_i\|$. For capacity $s_0$, the worst-case overflow probability over joint input states $\rho$ is a tail probability for Bernoulli variables $B_i$,
\begin{equation}
 \sup_{\rho}\Pr_\rho\{\text{active width}>s_0\}
 =\Pr\left\{\sum_i w_i B_i>s_0\right\},
 \qquad B_i\ \text{independent},\quad \Pr(B_i=1)=\lambda_i .
 \label{eq:exactcap}
\end{equation}
\end{lemma}

\begin{proof}
The overflow effect is the sum of tensor products of $E_i$ and $I-E_i$ over activation strings exceeding capacity. In a product eigenbasis, each diagonal entry is the tail probability for independent Bernoulli variables with the corresponding local eigenvalues as success probabilities. Conditioning on all but one bit shows that the tail is nondecreasing in each probability. A product of top eigenvectors therefore attains the supremum.
\end{proof}

The maximizing input may depend on the round, and activations on a given input may be correlated. For $X_i=U_i$, \eqref{eq:effects} gives scalar effects $p_j I$. For $L$ groups of unit width, choose the smallest integer $s_j$ such that
$\Pr\{\mathrm{Bin}(L,p_j)>s_j\}\le(10^{-6}/6)^2$.
Equation~\eqref{eq:exactcap} and the hybrid bound in Lemma~\ref{lem:capacity} give joint error at most $2\sum_j(10^{-6}/6)=10^{-6}$ per batch.

At $a=16/17$ the probabilities are $17/32,1/16,17/32$. Clearing denominators gives integer comparisons at each threshold and its predecessor. At $L=4096$ the three capacities sum to $2415+380+2415=5210$ slots. Equation~\eqref{eq:cap} with $\delta=\sqrt{\log(6\cdot10^6)/L}$ gives 5367 slots, and three full-width calls use $12288$.

\begin{thebibliography}{10}

\bibitem{cederbaum1999ultrafast}
L.~S. Cederbaum and J.~Zobeley.
\newblock {Ultrafast charge migration by electron correlation}.
\newblock {\em \href{https://doi.org/10.1016/S0009-2614(99)00508-4}{Chem. Phys.
  Lett.}}, 307:205, 1999.

\bibitem{kuleff2014ultrafast}
A.~I. Kuleff and L.~S. Cederbaum.
\newblock {Ultrafast correlation-driven electron dynamics}.
\newblock {\em \href{https://doi.org/10.1088/0953-4075/47/12/124002}{J. Phys.
  B}}, 47:124002, 2014.

\bibitem{babbush2023quantum}
R.~Babbush, W.~J. Huggins, D.~W. Berry, S.~F. Ung, A.~Zhao, D.~R. Reichman,
  H.~Neven, A.~D. Baczewski, and J.~Lee.
\newblock {Quantum simulation of exact electron dynamics can be more efficient
  than classical mean-field methods}.
\newblock {\em \href{https://doi.org/10.1038/s41467-023-39024-0}{Nat.
  Commun.}}, 14:4058, 2023.

\bibitem{cleve1998quantum}
R.~Cleve, A.~Ekert, C.~Macchiavello, and M.~Mosca.
\newblock {Quantum algorithms revisited}.
\newblock {\em \href{https://doi.org/10.1098/rspa.1998.0164}{Proc. R. Soc. A}},
  454:339, 1998.

\bibitem{aspuruguzik2005simulated}
A.~Aspuru-Guzik, A.~D. Dutoi, P.~J. Love, and M.~Head-Gordon.
\newblock {Simulated quantum computation of molecular energies}.
\newblock {\em \href{https://doi.org/10.1126/science.1113479}{Science}},
  309:1704, 2005.

\bibitem{abrams1997simulation}
D.~S. Abrams and S.~Lloyd.
\newblock {Simulation of many-body Fermi systems on a universal quantum
  computer}.
\newblock {\em \href{https://doi.org/10.1103/PhysRevLett.79.2586}{Phys. Rev.
  Lett.}}, 79:2586, 1997.

\bibitem{berry2019qubitization}
D.~W. Berry, C.~Gidney, M.~Motta, J.~R. McClean, and R.~Babbush.
\newblock {Qubitization of arbitrary basis quantum chemistry leveraging
  sparsity and low rank factorization}.
\newblock {\em \href{https://doi.org/10.22331/q-2019-12-02-208}{Quantum}},
  3:208, 2019.

\bibitem{lee2021even}
J.~Lee, D.~W. Berry, C.~Gidney, W.~J. Huggins, J.~R. McClean, N.~Wiebe, and
  R.~Babbush.
\newblock {Even more efficient quantum computations of chemistry through tensor
  hypercontraction}.
\newblock {\em \href{https://doi.org/10.1103/PRXQuantum.2.030305}{PRX
  Quantum}}, 2:030305, 2021.

\bibitem{kassal2008polynomial}
I.~Kassal, S.~P. Jordan, P.~J. Love, M.~Mohseni, and A.~Aspuru-Guzik.
\newblock {Polynomial-time quantum algorithm for the simulation of chemical
  dynamics}.
\newblock {\em \href{https://doi.org/10.1073/pnas.0808245105}{Proc. Natl. Acad.
  Sci. USA}}, 105:18681, 2008.

\bibitem{eklund2026end}
E.~C. Eklund, A.~Tikku, P.~Sinnott, W.~J. Huggins, G.~H. Low, D.~W. Berry, and
  I.~Kassal.
\newblock {End-to-end simulation of chemical dynamics on a quantum computer}.
\newblock \href{https://arxiv.org/abs/2603.19007}{arXiv:2603.19007}, 2026.

\bibitem{low2018hamiltonian}
G.~H. Low and N.~Wiebe.
\newblock {Hamiltonian simulation in the interaction picture}.
\newblock \href{https://arxiv.org/abs/1805.00675}{arXiv:1805.00675}, 2018.

\bibitem{babbush2019quantum}
R.~Babbush, D.~W. Berry, J.~R. McClean, and H.~Neven.
\newblock {Quantum simulation of chemistry with sublinear scaling in basis
  size}.
\newblock {\em \href{https://doi.org/10.1038/s41534-019-0199-y}{npj Quantum
  Inf.}}, 5:92, 2019.

\bibitem{su2021fault}
Y.~Su, D.~W. Berry, N.~Wiebe, N.~Rubin, and R.~Babbush.
\newblock {Fault-tolerant quantum simulations of chemistry in first
  quantization}.
\newblock {\em \href{https://doi.org/10.1103/PRXQuantum.2.040332}{PRX
  Quantum}}, 2:040332, 2021.

\bibitem{fang2026quantum}
D.~Fang.
\newblock {Quantum simulation of chemistry with polylogarithmic scaling in
  basis size}.
\newblock \href{https://arxiv.org/abs/2612.23667v1}{arXiv:2612.23667v1}, 2026.
\newblock Theorem~1, Eqs.~(4)--(6) and Table~2.

\bibitem{fang2026tackling}
D.~Fang and W.~Yoon.
\newblock {Tackling many-body Coulomb singularity by randomization}.
\newblock \href{https://arxiv.org/abs/2611.27851v1}{arXiv:2611.27851v1}, 2026.

\bibitem{bravyi2011schrieffer}
S.~Bravyi, D.~P. DiVincenzo, and D.~Loss.
\newblock {Schrieffer--Wolff transformation for quantum many-body systems}.
\newblock {\em \href{https://doi.org/10.1016/j.aop.2011.06.004}{Ann. Phys.}},
  326:2793, 2011.

\bibitem{golse2021random}
F.~Golse, S.~Jin, and T.~Paul.
\newblock {The random batch method for $N$-body quantum dynamics}.
\newblock {\em \href{https://doi.org/10.4208/jcm.2107-m2020-0306}{J. Comput.
  Math.}}, 39:897, 2021.

\bibitem{low2019well}
G.~H. Low, V.~Kliuchnikov, and N.~Wiebe.
\newblock {Well-conditioned multiproduct Hamiltonian simulation}.
\newblock \href{https://arxiv.org/abs/1907.11679}{arXiv:1907.11679}, 2019.

\bibitem{berry2018improved}
D.~W. Berry, M.~Kieferov{\'a}, A.~Scherer, Y.~R. Sanders, G.~H. Low, N.~Wiebe,
  C.~Gidney, and R.~Babbush.
\newblock {Improved techniques for preparing eigenstates of fermionic
  Hamiltonians}.
\newblock {\em \href{https://doi.org/10.1038/s41534-018-0071-5}{npj Quantum
  Inf.}}, 4:22, 2018.

\bibitem{dupuy2019discretization}
M.-S. Dupuy.
\newblock {Discretization error cancellation in the plane-wave approximation of
  periodic Hamiltonians with Coulomb singularities}.
\newblock {\em \href{https://doi.org/10.1007/s10915-019-00959-6}{J. Sci.
  Comput.}}, 80:859, 2019.

\bibitem{berry2026basis}
D.~W. Berry, A.~Tikku, S.~Simon, and R.~Babbush.
\newblock {Basis-set error bounds for first-quantised quantum simulation of
  chemistry}.
\newblock \href{https://arxiv.org/abs/2610.35205}{arXiv:2610.35205}, 2026.

\bibitem{fang2026spatial}
D.~Fang and J.~Zhang.
\newblock {Spatial discretization error for quantum chemistry simulation}.
\newblock \href{https://arxiv.org/abs/2610.25260v1}{arXiv:2610.25260v1}, 2026.
\newblock Theorems~16 and~18 and Corollaries~17 and~19.

\bibitem{campbell2019random}
E.~Campbell.
\newblock {Random compiler for fast Hamiltonian simulation}.
\newblock {\em \href{https://doi.org/10.1103/PhysRevLett.123.070503}{Phys. Rev.
  Lett.}}, 123:070503, 2019.

\bibitem{watson2024randomly}
J.~D. Watson.
\newblock {Randomly compiled quantum simulation with exponentially reduced
  circuit depths}.
\newblock \href{https://arxiv.org/abs/2411.04240}{arXiv:2411.04240}, 2024.

\bibitem{watson2025exponentially}
J.~D. Watson and J.~Watkins.
\newblock {Exponentially reduced circuit depths using Trotter error
  mitigation}.
\newblock {\em \href{https://doi.org/10.1103/kw39-yxq5}{PRX Quantum}},
  6:030325, 2025.

\bibitem{berry2015simulating}
D.~W. Berry, A.~M. Childs, R.~Cleve, R.~Kothari, and R.~D. Somma.
\newblock {Simulating Hamiltonian dynamics with a truncated Taylor series}.
\newblock {\em \href{https://doi.org/10.1103/PhysRevLett.114.090502}{Phys. Rev.
  Lett.}}, 114:090502, 2015.

\bibitem{fang2026how}
D.~Fang and Y.~Tong.
\newblock {How continuum analysis guides circuit design for quantum chemistry}.
\newblock \href{https://arxiv.org/abs/2612.38061v1}{arXiv:2612.38061v1}, 2026.

\bibitem{fang2023time}
D.~Fang, L.~Lin, and Y.~Tong.
\newblock {Time-marching based quantum solvers for time-dependent linear
  differential equations}.
\newblock {\em \href{https://doi.org/10.22331/q-2023-03-20-955}{Quantum}},
  7:955, 2023.
\newblock Lemma~3.

\bibitem{dawson2006solovay}
C.~M. Dawson and M.~A. Nielsen.
\newblock {The Solovay--Kitaev algorithm}.
\newblock {\em \href{https://arxiv.org/abs/quant-ph/0505030}{Quantum Inf.
  Comput.}}, 6:81, 2006.

\bibitem{kliuchnikov2013asymptotically}
V.~Kliuchnikov, D.~Maslov, and M.~Mosca.
\newblock {Asymptotically optimal approximation of single qubit unitaries by
  Clifford and T circuits using a constant number of ancillary qubits}.
\newblock {\em \href{https://doi.org/10.1103/PhysRevLett.110.190502}{Phys. Rev.
  Lett.}}, 110:190502, 2013.

\bibitem{berry2007efficient}
D.~W. Berry, G.~Ahokas, R.~Cleve, and R.~B. Sanders.
\newblock {Efficient quantum algorithms for simulating sparse Hamiltonians}.
\newblock {\em \href{https://doi.org/10.1007/s00220-006-0150-x}{Commun. Math.
  Phys.}}, 270:359, 2007.

\bibitem{haah2023quantum}
J.~Haah, M.~B. Hastings, R.~Kothari, and G.~H. Low.
\newblock {Quantum algorithm for simulating real time evolution of lattice
  Hamiltonians}.
\newblock {\em \href{https://doi.org/10.1137/18M1231511}{SIAM J. Comput.}},
  52:FOCS18--250, 2023.

\bibitem{petrat2016new}
S.~Petrat and P.~Pickl.
\newblock {A New Method and a New Scaling For Deriving Fermionic Mean-field
  Dynamics}.
\newblock {\em \href{https://doi.org/10.1007/s11040-016-9204-2}{Math. Phys.
  Anal. Geom.}}, 19:3, 2016.

\bibitem{huggins2025efficient}
W.~J. Huggins, O.~Leimkuhler, T.~F. Stetina, and K.~B. Whaley.
\newblock {Efficient state preparation for the quantum simulation of molecules
  in first quantization}.
\newblock {\em \href{https://doi.org/10.1103/PRXQuantum.6.020319}{PRX
  Quantum}}, 6:020319, 2025.

\bibitem{dutkiewicz2026spectral}
A.~Dutkiewicz, A.~F. White, G.~H. Low, A.~E. {DePrince III}, M.~P. Harrigan,
  M.~Kieferov{\'a}, R.~Babbush, D.~W. Berry, and N.~C. Rubin.
\newblock {Spectral amplification for ground-state energy estimation of
  electronic structure in first quantization}.
\newblock \href{https://arxiv.org/abs/2607.15358}{\mbox{arXiv:2607.15358}},
  2026.

\bibitem{krebsbach2022optimization}
M.~Krebsbach, B.~Trauzettel, and A.~Calzona.
\newblock {Optimization of Richardson extrapolation for quantum error
  mitigation}.
\newblock {\em \href{https://doi.org/10.1103/PhysRevA.106.062436}{Phys. Rev.
  A}}, 106:062436, 2022.

\bibitem{low2023complexity}
G.~H. Low, Y.~Su, Y.~Tong, and M.~C. Tran.
\newblock {Complexity of implementing Trotter steps}.
\newblock {\em \href{https://doi.org/10.1103/PRXQuantum.4.020323}{PRX
  Quantum}}, 4:020323, 2023.

\bibitem{berry2026quantum}
D.~W. Berry, K.~Wan, A.~D. Baczewski, E.~C. Eklund, A.~Tikku, and R.~Babbush.
\newblock {Quantum simulation of electronic structure via quantum fast
  multipole method}.
\newblock {\em \href{https://doi.org/10.1103/b2vn-zf6c}{PRX Quantum}},
  7:033025, 2026.

\bibitem{luo2025efficient}
M.~Luo and J.~I. Cirac.
\newblock {Efficient simulation of quantum chemistry problems in an enlarged
  basis set}.
\newblock {\em \href{https://doi.org/10.1103/PRXQuantum.6.010355}{PRX
  Quantum}}, 6:010355, 2025.

\bibitem{an2022time}
D.~An, D.~Fang, and L.~Lin.
\newblock {Time-dependent Hamiltonian simulation of highly oscillatory dynamics
  and superconvergence for Schr{\"o}dinger equation}.
\newblock {\em \href{https://doi.org/10.22331/q-2022-04-15-690}{Quantum}},
  6:690, 2022.

\end{thebibliography}
\end{document}